\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\usepackage{textcomp}
\makeatletter
\g@addto@macro\UrlSpecials{\do\'{\mbox{\textquotesingle}}}
\makeatother

\newcommand{\rev}{2947782bb17ba4d1da7791f758910f412df0fe37a42177cc3e990f043b327604}
\newcommand{\revB}{ef7e649d4e9f09163e7adfef1fc422137b171234d1f0dcfb23862730886a8947}
\newcommand{\revC}{2e1860aae53ec502225e58004f199bd8aadd9ac740aa76c981f79515889d65dc}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Ft}{\mathbb F_2}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\flp}[1]{\lfloor #1\rfloor_+}
\newcommand{\clp}[1]{\lceil #1\rceil_+}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ind}[1]{\mathbf 1[#1]}
\newcommand{\cmp}[1]{#1^{c}}
\newcommand{\sd}{\mathbin{\triangle}}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\capa}{cap}
\DeclareMathOperator{\consE}{cons}
\DeclareMathOperator{\appE}{app}
\DeclareMathOperator{\wrd}{w}

\newcommand{\Tri}{\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}}
\newcommand{\Kt}{\begin{psmallmatrix}1&0\\1&1\end{psmallmatrix}}
\newcommand{\Wk}[1]{W_{#1}}
\newcommand{\Bk}[1]{B_{#1}}
\newcommand{\sr}[1]{r_{#1}}
\newcommand{\mnr}[1]{\Delta_{#1}}
\newcommand{\mc}{\mathsf m}
\newcommand{\mcs}[1]{\mathsf m_{#1}}
\newcommand{\nm}{m}
\newcommand{\Mset}{\mathcal M}
\newcommand{\Pf}[1]{A^{\otimes #1}}
\newcommand{\UD}[2]{U_{#1}(#2)}

\newcommand{\Imin}{I_*}
\newcommand{\Phimin}[1]{\underline{\Phi}_{#1}}
\newcommand{\GD}[1]{G_{#1}}
\newcommand{\Crate}[1]{C_{#1}}
\newcommand{\aD}[1]{\alpha_{#1}}

\newcommand{\bern}[2]{E^{#2}_{#1}}
\newcommand{\Bern}[1]{E_{#1}}
\newcommand{\bw}[1]{w_{#1}}
\newcommand{\Eab}[2]{\mathbb E_{#1,#2}}
\newcommand{\Uab}[2]{U_{#1,#2}}

\newcommand{\gr}[1]{D_{#1}}
\newcommand{\Blk}[1]{\mathsf B(#1)}
\newcommand{\jmp}[1]{j_{#1}}
\newcommand{\dfc}[1]{d_{#1}}

\newcommand{\cfg}[1]{R_{#1}}
\newcommand{\er}[1]{F_{#1}}
\newcommand{\ner}[1]{\rho_{#1}}
\newcommand{\mg}[1]{X_{#1}}
\newcommand{\avg}[2]{\langle #1\rangle_{#2}}
\newcommand{\mgain}[1]{b_{#1}}
\newcommand{\bvar}[1]{V_{#1}}
\newcommand{\gvar}[1]{V'_{#1}}
\newcommand{\Ik}[1]{I_{#1}}
\newcommand{\Jk}[1]{J_{#1}}

\newcommand{\nml}{\ell}
\newcommand{\Lnat}{L}
\newcommand{\Hb}[1]{H_{#1}}
\newcommand{\lw}[2]{#1_{#2}}
\newcommand{\Xv}{\mathbf X}
\newcommand{\Yv}{\mathbf Y}
\newcommand{\Ycal}{\mathcal Y}
\newcommand{\side}[1]{\lambda_{#1}}
\newcommand{\fQ}[1]{f_{#1}}
\newcommand{\Mk}[1]{M_{#1}}
\newcommand{\bk}[1]{b_{#1}}
\newcommand{\Mf}[1]{M_{#1}}
\newcommand{\bfm}[1]{b_{#1}}
\newcommand{\Tf}[1]{T_{#1}}
\newcommand{\Vf}[1]{V_{#1}}
\newcommand{\Ient}[1]{I^{\mathrm{ent}}_{#1}}
\newcommand{\Jent}[1]{J^{\mathrm{ent}}_{#1}}

\newcommand{\IC}[1]{I_{#1}}
\newcommand{\Code}[1]{\mathcal C_{#1}}
\newcommand{\WN}{W^{N}}
\newcommand{\err}[2]{e_{#1}(#2)}
\newcommand{\aerr}[1]{\bar e(#1)}

\title{Random Restrictions of Kronecker Products: Entropy Polarization, Bit-MAP Decoding and Rank}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Random restrictions of Kronecker products}

\hypersetup{
  pdftitle={Random Restrictions of Kronecker Products: Entropy Polarization, Bit-MAP Decoding and Rank},
  pdfauthor={Yifeng Li},
  pdfsubject={Let A be an invertible matrix over a prime field F\_p that is not monomial and becomes upper triangular under separate permutations of its rows and columns. We determine the limit of the normalised mean conditional entropy of a random set of outputs of A\textasciicircum(tensor k) applied to a memoryless source (X,Y) with X in F\_p and finite side information Y. With N the order of A\textasciicircum(tensor k), H = H\_p(X|Y) and each output observed independently with probability s, the mean entropy of the observed outputs given the side information, divided by N, tends to min(s,H) uniformly in s in [0,1], and the mean over all positions of the entropy of one output given the other observed outputs and the side information tends to 1 for s < H and to 0 for s > H. Consequently, for a binary-input memoryless symmetric channel with finitely many outputs and capacity C, 1-C < s < 1 and epsilon > 0, the average bit-MAP error of the unfrozen transformed bits of the binary polar transform of length 2\textasciicircum k exceeds epsilon for a fraction of the frozen sets of size ceil(s 2\textasciicircum k) that tends to 0, for every choice of the frozen values. Over an arbitrary field, let B be a Kronecker product of invertible factors of orders between 1 and D, m of which are not monomial, and let N be its order. For random sets of rows and columns containing each index independently with probabilities a and b, the mean rank of the submatrix of B is (min(a,b)-delta)N with 0 <= delta <= 13(D+1)\textasciicircum 2 2\textasciicircum D/sqrt(log(2+m)), and for fixed D the normalised mean rank tends to min(a,b), uniformly in a, b in [0,1] or at every pair, exactly when m tends to infinity. For the powers of the 2 x 2 matrix with rows (1,1) and (0,1), k >= 1 and both densities equal to a in [0,1], the normalised mean rank falls short of a by at least a(1-a)/(2 sqrt(ceil(k/2))). For A invertible and not monomial over any field, the rank of the submatrix of A\textasciicircum(tensor k) is (min(a,b)+o(1))N in mean absolute error, uniformly in a and b, also for uniform sets of sizes floor(aN) and floor(bN), and the number of nonzero minors of order L of A\textasciicircum(tensor k) is 2\textasciicircum((2h\_2(L/N)+o(1))N) uniformly in L, with h\_2 the binary entropy function. Every numbered statement of this paper is formalised in Lean 4.},
  pdfkeywords={Kronecker product, polar codes, random frozen sets, bit-MAP decoding, conditional entropy, random submatrices, rank, nonzero minors, formal verification}
}

\setlist[enumerate]{align=left,label=(\arabic*)}
\setlist[enumerate,2]{label=(\alph*)}

\begin{document}
\maketitle

\begin{abstract}
Let $A$ be an invertible matrix over a prime field $\Fp$ that is not monomial and becomes upper
triangular under separate permutations of its rows and columns. We determine the limit of the
normalised mean conditional entropy of a random set of outputs of $A^{\otimes k}$ applied to a memoryless source $(X,Y)$ with
$X\in\Fp$ and finite side information $Y$. With $N$ the order of $A^{\otimes k}$, $H=H_p(X\mid Y)$
and each output observed independently with probability $s$, the mean entropy of the observed
outputs given the side information, divided by $N$, tends to $\min(s,H)$ uniformly in $s\in[0,1]$,
and the mean over all positions of the entropy of one output given the other observed outputs and
the side information tends to $1$ for $s<H$ and to $0$ for $s>H$. Consequently, for a binary-input
memoryless symmetric channel with finitely many outputs and capacity $C$, $1-C<s<1$ and
$\varepsilon>0$, the average bit-MAP error of the unfrozen transformed bits of the binary polar
transform of length $2^k$ exceeds $\varepsilon$ for a fraction of the frozen sets of size
$\lceil s2^k\rceil$ that tends to $0$, for every choice of the frozen values.

Over an arbitrary field, let $B$ be a Kronecker product of invertible factors of orders between $1$
and $D$, $m$ of which are not monomial, and let $N$ be its order. For random sets of rows and
columns containing each index independently with probabilities $a$ and $b$, the mean rank of the
submatrix of $B$ is $(\min(a,b)-\delta)N$ with $0\le\delta\le13(D+1)^22^D/\sqrt{\log(2+m)}$, and
for fixed $D$ the normalised mean rank tends to $\min(a,b)$, uniformly in $a,b\in[0,1]$ or at every
pair, exactly when $m$ tends to infinity. For the powers of the $2\times2$ matrix with rows $(1,1)$
and $(0,1)$, $k\ge1$ and both densities equal to $a\in[0,1]$, the normalised mean rank falls short
of $a$ by at least $a(1-a)/(2\sqrt{\lceil k/2\rceil})$. For $A$ invertible and not monomial over any
field, the rank of the submatrix of $A^{\otimes k}$ is $(\min(a,b)+o(1))N$ in mean absolute error,
uniformly in $a$ and $b$, also for uniform sets of sizes $\lfloor aN\rfloor$ and $\lfloor bN\rfloor$,
and the number of nonzero minors of order $L$ of $A^{\otimes k}$ is $2^{(2h_2(L/N)+o(1))N}$ uniformly
in $L$, with $h_2$ the binary entropy function. Every numbered statement of this paper is
formalised in Lean~4.
\end{abstract}

\keywords{Kronecker product, polar codes, random frozen sets, bit-MAP decoding, conditional entropy,
random submatrices, rank, nonzero minors, formal verification}

\section{Problem, results and prior work}\label{sec:intro}

\subsection{Random restrictions of Kronecker products}

Let $A$ be a $d\times d$ matrix over a field and $\Bk k=A^{\otimes k}$ its $k$-th Kronecker power, a
matrix of order $N=d^k$ (\cref{def:kronpow}). More generally, for square matrices
$A_0,\dots,A_{k-1}$ over a field the Kronecker product $A_{k-1}\otimes\dots\otimes A_0$ is a matrix
of order $\prod_{i<k}d_i$, where $d_i$ is the order of $A_i$ (\cref{def:mixed}). This paper studies
these products through random sets of their coordinates. On the side of linear algebra, the
coordinates are a random set $I$ of rows and a random set $J$ of columns, and the quantities are the
rank $\sr B(I,J)$ of the submatrix of a product $B$ on $I$ and $J$ (\cref{def:subrank}) and the
number of nonzero minors of $\Bk k$ (\cref{def:minors}). On
the side of information theory, $A$ is a matrix over a prime field $\Fp$, the input of $\Bk k$ is a
vector $\Xv=(X_x)_{x<N}$ of independent copies of a symbol $X\in\Fp$ that come with side
information $\Yv=(Y_x)_{x<N}$, and the coordinates are a random set $S$ of outputs
$Z=\Bk k\Xv$; the quantity is the conditional entropy $\Hb p(Z_S\mid\Yv)$ of the observed outputs
(\cref{def:outputmeans}). For the binary matrix $\Kt$, the power $\Bk k$ is the binary polar
transform, and a set $F$ of its outputs frozen to zero defines a code $\Code F$
(\cref{def:biterror}).

The two sides are connected. If $\Xv$ is uniform and each coordinate is erased independently with
probability $b$, independently of the input, and is otherwise revealed, then the inputs that remain
unknown form a random set $J$, and the entropy of the outputs on $S$ given $\Yv$ is the mean of the
rank $\sr{\Bk k}(S,J)$ (\cref{cor:c10}). The common question of the theorems on ranks, minors and
output entropies is how close these quantities come to $\min(\card I,\card J)$ for the rank, to
$N\min(s,H)$ for the mean entropy of a set $S$ sampled at $s$, where $H=\Hb p(X\mid Y)$, and to
$\binom NL^2$ for the number of nonzero minors of order $L$. For a monomial matrix $A$, with exactly
one nonzero entry in every row and every column (\cref{def:monomial}), the normalised mean rank is
$ab$ (\cref{thm:rank}(2)), the entropy profile is $sH$ (the remark after \cref{thm:outputs}), and the number of
nonzero minors of order $L$ is $\binom NL$ (\cref{cor:c3}(3)(a)). For a unit $A$ that is not monomial, and for the entropy under the further
hypotheses of \cref{thm:outputs}, the rank and entropy deficits are $o(N)$
(\cref{cor:mixed-abs}(1)(b), \cref{thm:outputs}(1)), and the logarithmic deficit of the number of
nonzero minors of order $L$ is $o(N)$ uniformly in $L$ (\cref{cor:c3}(2)). For the mean rank of a product of units of
bounded orders, the parameter that decides this is the number of factors that are not monomial
(\cref{thm:mixed-rank}).

\subsection{Main results}

The first theorem concerns a matrix over $\Fp$ that becomes upper triangular after a permutation of
its rows and a permutation of its columns. Its first clause gives the entropy of a random set of
outputs, uniformly in the sampling parameter. Its second and third clauses give, on each side of
the threshold $H$, the average entropy of a position chosen uniformly from all positions,
conditioned on an independent sample of the other outputs and on the side information. These are
the means $\Mk k$ and $\bk k$ of \cref{def:outputmeans}.

\begin{theorem}\label{thm:outputs}
Let $p$ be a prime, $d\in\N$ and $A$ a $d\times d$ matrix over $\Fp$ that is a unit and is not
monomial, and suppose that there are permutations $\sigma$ and $\tau$ of $\nset d$ with
$A_{\sigma(i),\tau(j)}=0$ for all $i,j\in\nset d$ with $j<i$. Let $\Ycal$ be a finite set, $\mu$ a
probability on $\Fp\times\Ycal$, and $H=\Hb p(X\mid Y)$ for the two coordinates $X$ and $Y$ on
$\Fp\times\Ycal$ under $\mu$. Then:
\begin{enumerate}
\item for every $\varepsilon>0$ there is $k_0\in\N$ such that
$\abs{\Mk k(s)-\min(s,H)}\le\varepsilon$ for all $k\ge k_0$ and all $s$ with $0\le s\le1$;
\item for every $s$ with $0\le s<H$, $\bk k(s)\to1$ as $k\to\infty$;
\item for every $s$ with $H<s\le1$, $\bk k(s)\to0$ as $k\to\infty$.
\end{enumerate}
\end{theorem}

For a unit $A$ over $\Fp$ of order $d>0$, every $\Ycal$ and $\mu$ as above, all $k\in\N$ and all
$s\in\R$, we have $\Mk k(s)=\bk k(s)=0$ if $H=0$, $\Mk k(s)=s$ and $\bk k(s)=1$ if $H=1$, and
$\Mk0(s)=sH$, $\bk0(s)=H$. If $A$ is monomial and $d>0$, then for
every $k\in\N$ the entropy of the outputs on every set $S\subseteq\nset N$ given $\Yv$ is $\card SH$,
and $\Mk k(s)=sH$ and $\bk k(s)=H$ for every $s\in\R$.

Mori and Tanaka \cite[Theorem~14]{MoriTanaka2014} characterise the invertible kernels over
$\mathbb F_q$ that polarize every $q$-ary source, for the synthetic pairs in which each transformed
symbol is conditioned on the preceding transformed symbols and on the side information, in the
order of the transform. In \cref{thm:outputs} the conditioning set is a random set of outputs.

The coding theorem applies the third clause to the binary polar transform. For a binary-input
symmetric channel $C$ (\cref{def:channel}), $N=2^k$, $\Bk k$ the $k$-th Kronecker power of $\Kt$
over $\Ft$ and a frozen set $F\subseteq\nset N$, the codeword $x$ is uniform on
$\Code F=\{x\in\Ft^N:(\Bk kx)_l=0\text{ for }l\in F\}$, it is sent through $N$ independent uses of
the channel, $\err iF$ is the error probability of the maximum a posteriori estimate of the
transformed bit $(\Bk kx)_i$ from the output, and $\aerr F$ is the average of $\err iF$ over the
positions $i\notin F$ (\cref{def:biterror}).

\begin{theorem}\label{thm:frozen}
Let $C$ be a binary-input symmetric channel with a finite output set.
\begin{enumerate}
\item Let $s,\varepsilon\in\R$ with $1-\capa(C)<s<1$ and $\varepsilon>0$. For $k\in\N$ and $N=2^k$
let $P_k$ be the number of sets $F\subseteq\nset N$ with $\card F=\clp{sN}$ and
$\varepsilon<\aerr F$, divided by $\binom N{\clp{sN}}$. Then $P_k\to0$ as $k\to\infty$.
\item Let $1-\capa(C)<s<1$. For $k\in\N$ let $m_k=\clp{s2^k}$, and let $\mathbb E_k$ denote the
average over the $\binom{2^k}{m_k}$ sets $F\subseteq\nset{2^k}$ with $\card F=m_k$. For $\tau\in\R$
and $F\subseteq\nset{2^k}$ let $\beta_\tau(F)$ be the number of $i\in\cmp F$ with $\tau<\err iF$,
divided by $\card{\cmp F}$.
\begin{enumerate}
\item $\mathbb E_k\aerr F\to0$ as $k\to\infty$.
\item If $\tau>0$, then $\mathbb E_k\beta_\tau(F)\to0$ as $k\to\infty$.
\item If $\tau>0$ and $\eta>0$, then the number of sets $F\subseteq\nset{2^k}$ with $\card F=m_k$
and $\eta<\beta_\tau(F)$, divided by $\binom{2^k}{m_k}$, tends to $0$ as $k\to\infty$.
\end{enumerate}
\item For $N\in\N$, an $N\times N$ matrix $B$ over $\Ft$, $F\subseteq\nset N$ and $z\in\Ft^N$ let
$\Code{F,z}=\{x\in\Ft^N:(Bx)_l=z_l\text{ for every }l\in F\}$, and let $\err i{F,z}$ be defined as
$\err iF$ in \cref{def:biterror} for the matrix $B$, with $\Code{F,z}$ in place of $\Code F$.
\begin{enumerate}
\item If $B$ is a unit, then $\err i{F,z}=\err iF$ for all $F\subseteq\nset N$, $z\in\Ft^N$ and
$i\in\nset N$.
\item Let $1-\capa(C)<s<1$ and $\varepsilon>0$, and let $z_k(F)\in\Ft^{2^k}$ be given for every
$k\in\N$ and every $F\subseteq\nset{2^k}$. Let $B=\Bk k$ be the $k$-th Kronecker power of $\Kt$.
Then the number of sets $F\subseteq\nset{2^k}$ with $\card F=\clp{s2^k}$ and
$\varepsilon<\sum_{i\in\cmp F}\err i{F,z_k(F)}/\card{\cmp F}$, divided by
$\binom{2^k}{\clp{s2^k}}$, tends to $0$ as $k\to\infty$.
\end{enumerate}
\end{enumerate}
\end{theorem}

Thus, for a uniformly random set of $\clp{sN}$ frozen positions, with $s$ strictly between
$1-\capa(C)$ and $1$, the average bit-MAP error over the unfrozen transformed bits exceeds a fixed
$\varepsilon>0$ with probability tending to zero, also for arbitrary frozen values; the frozen
positions are not selected by the reliability of the synthetic channels. The proof is in
\cref{sec:proof-frozen}.

The third theorem concerns the mean rank of random submatrices of Kronecker products over an
arbitrary field. Let $K$ be a field, $k\in\N$, $d\colon\nset k\to\N$, and for $i<k$ let $A_i$ be a
$d_i\times d_i$ matrix over $K$. Let $B=A_{k-1}\otimes\dots\otimes A_0$ be their Kronecker product
(\cref{def:mixed}), a matrix of order $N=\prod_{i<k}d_i$, and let $\nm$ be the number of $i<k$ for
which $A_i$ is not monomial. We write $\Eab ab$ and $\Uab pq$ for the averages of
\cref{def:pairavg} over pairs of subsets of $\nset N$ and $r=\sr B$, so that $\Eab abr$ is the mean
of $\sr B(I,J)$ for independent sets $I$ and $J$ sampled at $a$ and at $b$. The logarithm is the
natural one.

\begin{theorem}\label{thm:mixed-rank}
Let $D\in\N$.
\begin{enumerate}
\item For every field $K$, every $k\in\N$, every $d\colon\nset k\to\N$ with $1\le d_i\le D$ for all
$i<k$, all $d_i\times d_i$ matrices $A_i$ over $K$ $(i<k)$ that are units, and all $a,b\in\R$ with
$0\le a\le1$ and $0\le b\le1$,
\[
0\le\min(a,b)-\frac{\Eab abr}N\le\frac{13\,(D+1)^2\,2^D}{\sqrt{\log(2+\nm)}} .
\]
\item Let $D\ge1$ and $m_0\in\N$. For every field $K$, every $k\in\N$, every $d\colon\nset k\to\N$
with $1\le d_i\le D$ for all $i<k$ and all $d_i\times d_i$ matrices $A_i$ over $K$ $(i<k)$ with
$\nm\le m_0$,
\[
\Bigl(\frac12\Bigr)^{1+D^{m_0}}\le\frac12-\frac{\Eab{1/2}{1/2}r}N .
\]
\item For every $\varepsilon>0$ there is $m_*\in\N$ such that for every field $K$, every $k\in\N$,
every $d\colon\nset k\to\N$ with $1\le d_i\le D$ for all $i<k$, all $d_i\times d_i$ matrices $A_i$
over $K$ $(i<k)$ that are units and satisfy $m_*\le\nm$, and all $a,b\in\R$ with $0\le a\le1$ and
$0\le b\le1$,
\[
\Bigl|\frac{\Eab abr}N-\min(a,b)\Bigr|\le\varepsilon .
\]
\item For every $j\in\N$ let $K_j$ be a field, $k_j\in\N$, $d_{j,i}\in\N$ with
$1\le d_{j,i}\le D$ and $A_{j,i}$ a $d_{j,i}\times d_{j,i}$ matrix over $K_j$ $(i<k_j)$, and let
$N_j$, $\nm_j$ and $r_j$ be formed from $(A_{j,i})_{i<k_j}$ as $N$, $\nm$ and $r$ above, and
$f_j(a,b)=\Eab ab r_j/N_j$.
\begin{enumerate}
\item If every $A_{j,i}$ is a unit, then the following are equivalent: for every $\varepsilon>0$
there is $j_0\in\N$ such that $\abs{f_j(a,b)-\min(a,b)}\le\varepsilon$ for all $j\ge j_0$ and all
$a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$; and $\nm_j\to\infty$ as $j\to\infty$.
\item If every $A_{j,i}$ is a unit, then the following are equivalent: $f_j(a,b)\to\min(a,b)$ as
$j\to\infty$ for all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$; and $\nm_j\to\infty$ as
$j\to\infty$.
\item If $f_j(1/2,1/2)\to1/2$ as $j\to\infty$, then $\nm_j\to\infty$ as $j\to\infty$.
\end{enumerate}
\end{enumerate}
\end{theorem}

The factors need not be units in (2) and in (4)(c). The number $m_*$ of (3) is one threshold
chosen before the field, the length, the sizes, the factors and the densities; in (4)(a) one index
$j_0$ serves all densities at once, (4)(b) is convergence at every fixed pair, and (4)(c) uses only
the pair $(1/2,1/2)$. The theorem concerns the mean $\Eab abr$. The mean absolute errors under
independent and under fixed-size sampling are bounded through \cref{prop:abs-err} in
\cref{cor:mixed-abs}(4). When all factors are equal to one unit $A$ of order $d$ that is not monomial,
$\nm=k$, and \cref{prop:uniform-profile}(1) gives
$0\le\min(a,b)-\Eab ab\sr{\Bk k}/d^k\le13(d+1)^22^d/\sqrt{\log(2+k)}$ for the power
$\Bk k=A^{\otimes k}$ and all $a,b\in[0,1]$.

The next proposition bounds the deficit in (1) from below for the powers of $\Tri$, which over
every field is a unit and is not monomial, when both densities are equal.

\begin{proposition}\label{prop:triangular-deficit}
Let $K$ be a field, $A=\Tri$ over $K$, $\Bk k=A^{\otimes k}$ and $r=\sr{\Bk k}$ for $k\in\N$, and
$a\in\R$ with $0\le a\le1$.
\begin{enumerate}
\item For every $k\in\N$,
\[
a(1-a)\binom k{\fl{k/2}}\le a2^k-\Eab aar ,
\]
and if $k\ge1$, then
\[
\frac{a(1-a)}{2\sqrt{\lceil k/2\rceil}}\le a-\frac{\Eab aar}{2^k} .
\]
\item
\begin{enumerate}
\item For every $k\in\N$,
\[
\frac{a(1-a)}{\sqrt{2k+2}}\le a-\frac{\Eab aar}{2^k}.
\]
\item For every $k\in\N$ with $k\ge1$,
\[
\frac{a(1-a)}2\le\sqrt k\,\Bigl(a-\frac{\Eab aar}{2^k}\Bigr),\qquad
\frac{a(1-a)}2\le\sqrt k\,\Eab aa\Bigl|\frac r{2^k}-a\Bigr| .
\]
\item Let $0<a<1$. Then $\sqrt k\,(a-\Eab aar/2^k)$ does not tend to $0$ as $k\to\infty$, and for
every function $\varepsilon\colon\N\to\R$ with $\abs{\Eab aar/2^k-a}\le\varepsilon(k)$ for all
$k\in\N$, $\sqrt k\,\varepsilon(k)$ does not tend to $0$ as $k\to\infty$.
\item For every $k\in\N$,
\[
\sqrt{\frac2\pi}\,a(1-a)\,\frac k{k+1}\le\sqrt k\,\Bigl(a-\frac{\Eab aar}{2^k}\Bigr),
\]
and for every $c<\sqrt{2/\pi}\,a(1-a)$ there is $k_0\in\N$ with
$c\le\sqrt k\,(a-\Eab aar/2^k)$ for all $k\ge k_0$.
\end{enumerate}
\end{enumerate}
\end{proposition}

The proposition is proved in \cref{sec:proof-triangular}, and \cref{cor:triangular-fixed} gives the
analogue for two sets of one fixed size.

The following corollary concerns powers. Its first clause, which follows from
\cref{prop:uniform-profile}(1) and \cref{prop:abs-err}, controls the mean, the mean absolute error under
independent sampling of the coordinates and the mean absolute error under uniform sampling of sets
of fixed sizes, with one threshold $k_0$ for all densities. Its second clause gives the mean rank
exactly for monomial matrices, and its third bounds the probability of full rank for the matrix $\Tri$
from above. The proof is in
\cref{sec:proof-rank}. Here $\Bk k=A^{\otimes k}$, $N=d^k$, $r=\sr{\Bk k}$ and
$p_a=\flp{aN}$.

\begin{corollary}\label{thm:rank}
Let $K$ be a field.
\begin{enumerate}
\item Let $d\in\N$ and let $A$ be a $d\times d$ matrix over $K$ that is a unit and is not monomial.
For every $\varepsilon>0$ there is $k_0\in\N$ such that for all $k\ge k_0$ and all $a,b\in\R$ with
$0\le a\le1$ and $0\le b\le1$,
\[
\Bigl|\frac{\Eab ab r}N-\min(a,b)\Bigr|\le\varepsilon,\qquad
\Eab ab\Bigl|\frac rN-\min(a,b)\Bigr|\le\varepsilon,\qquad
\Uab{p_a}{p_b}\Bigl|\frac rN-\min(a,b)\Bigr|\le\varepsilon .
\]
\item Let $d\in\N$ and let $A$ be a monomial $d\times d$ matrix over $K$. Then $\Eab ab r=abN$ for
all $k\in\N$ and all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$.
\item Let $A=\Tri$ over $K$. For all $k\in\N$ and all $a,b\in\R$ with $0<a<b<1$,
\[
\Eab ab\,\ind{r=\min(\card I,\card J)}\le1-a(1-b)+\frac1{(b-a)^2\,2^{k+1}}.
\]
\end{enumerate}
\end{corollary}

Over every field the matrix $\Tri$ of the third clause is a unit and is not monomial, so the first
clause applies to it.

The last theorem counts nonzero minors. With $\mc(B)$ the number of pairs $(I,J)$ of sets of rows
and columns with $\mnr B(I,J)\ne0$, including the empty pair, and $\mcs L(B)$ the number of those with
$\card I=L$ (\cref{def:minors}), it says that $\Bk k$ has $2^{(2+o(1))N}$ nonzero minors for a unit
$A$ that is not monomial, against $2^N$ for a monomial $A$.

\begin{theorem}\label{thm:minors}
Let $K$ be a field, $d\in\N$ and $A$ a $d\times d$ matrix over $K$.
\begin{enumerate}
\item If $A$ is a unit and is not monomial, then $\log_2\mc(\Bk k)/N\to2$ as $k\to\infty$, and for
every $a\in\R$ with $0<a<1$,
\[
\lim_{k\to\infty}\frac{\log_2\mcs{\flp{aN}}(\Bk k)}N=2\bigl(-a\log_2a-(1-a)\log_2(1-a)\bigr).
\]
\item If $A$ is monomial, then $\mc(\Bk k)=2^{N}$ for every $k\in\N$.
\end{enumerate}
\end{theorem}

The limit in the first clause is $2h_2(a)$ (\cref{cor:c3}(4)(c)). For $d\le1$ every unit
$d\times d$ matrix over a field is monomial, so \cref{thm:outputs}, the first clause of
\cref{thm:rank} and the first clause of \cref{thm:minors} concern only $d\ge2$.

\subsection{Earlier work}

\paragraph{Random restrictions of Hadamard and unitary matrices.} Anderson and Farrell call an
$N\times N$ complex matrix $\mathcal H_N$ a complex Hadamard matrix if all its entries have modulus $1$ and
$\mathcal H_N/\sqrt N$ is unitary, with the Kronecker powers of the real $2\times2$ Hadamard matrix as an
example \cite[Section~3.1, p.~6]{AndersonFarrell2014}. For such a sequence and diagonal matrices
$X_N$ and $Y_N$ whose diagonal entries are independent Bernoulli variables of fixed parameters
$\alpha$ and $\beta$ \cite[Section~3.6, p.~8]{AndersonFarrell2014}, they prove that the expected
empirical spectral distribution of $X_N\mathcal H_NY_N\mathcal H_N^*X_N/N$ converges in moments to an explicit law,
which has an atom of mass $1-\min(\alpha,\beta)$ at $0$ \cite[Corollary~3.9, p.~11]{AndersonFarrell2014}.
Jiang \cite[Theorem~1.1]{JiangFlat2026} proves, for unitary matrices of every order $N$ all of whose
entries have modulus $N^{-1/2}$ and rows and columns retained at limiting densities $\alpha\ne\beta$
in $(0,1)$, independently or as uniform sets of prescribed sizes, that the restriction to the
retained rows $R$ and columns $S$ has full rank $\min(\card R,\card S)$ eventually almost surely.
Jiang and Xu prove, for a deterministic orthogonal projection $Q$ on $\mathbb C^N$ whose entries
differ from those of $b_N$ times the identity by at most $CN^{-1/2+1/32768}$ with
$b_N\to\gamma\in(0,1)$, and for a coordinate projection $P$ with independent entries of equal
probability, or uniform among coordinate projections of prescribed rank, with limiting proportion
$p\in(0,1)$, that $\rk(PQP)=\min(\rk P,\rk Q)$ eventually almost surely when $p\ne\gamma$
\cite[Section~4, Theorem~4.1]{JiangXuSampled2026}. They apply this to unitary matrices whose largest
entry modulus is $N^{-1/2+o(1)}$ and two independent coordinate samples, with the limits of the
largest and the smallest squared singular values of the restriction, and in particular to
$V_\ell^{\otimes d_\ell}$ for a Haar unitary $V_\ell$ of order $\ell\to\infty$, with masks
independent of the Haar matrix \cite[Section~7.2]{JiangXuSampled2026}; the growing base order belongs
to this Haar application. \Cref{thm:mixed-rank,thm:rank} hold over every field, for factors that
are units and need not be unitary.

\paragraph{Singular submatrices and minors.} For a square sign matrix of order $n$ and $1<m\le n$,
Brent and Osborn bound the mean squared determinant of the submatrices of order $m$ by
$n^m/\binom nm$, with equality exactly for Hadamard matrices \cite[Theorem~2.2, p.~281]{BrentOsborn2013}.
\Cref{thm:minors}
concerns the exponential order of the number of nonsingular pairs at orders proportional to $N$.
KEW asks for upper bounds on the probability that a random $d\times d$ submatrix of the
Walsh--Fourier Hadamard matrix of order $N$, a power of two, is singular, in a range such as
$\log N\le d\le N^{0.001}$, and whether it tends to zero \cite[paragraphs ``Question'' and ``Other stuff'' of the question]{KEW2014}. \Cref{thm:rank,thm:minors}
concern sets of size proportional to $N$ and the rank to first order in $N$.

\paragraph{The kernel condition.} The hypothesis that $A$ is a unit and is not monomial also occurs
in circuit complexity. For binary linear circuits over a field $K$, whose gates form $au+bv$ from
two inputs or earlier gates, counting gates \cite[Section~1.2]{Tomar2026}, Tomar proves that every
such circuit computing $A^{\otimes k}$ has at least $\kappa_qN\sqrt{\log N}$ gates for an invertible
nonmonomial $q\times q$ matrix $A$, $N=q^k$ \cite[Theorem~E(b), p.~5]{Tomar2026}, and the same order
of lower bound for products of $k$ possibly different invertible nonmonomial factors of the same size
\cite[Corollary~5.22, p.~61]{Tomar2026}. The observables there are circuit sizes, here ranks,
counts of minors and entropies.

\paragraph{The source library.} The elementary facts on ranks of submatrices and on minors used in
\cref{sec:minor-counts} and \cref{lem:weighted-perm}, among them the criterion for a nonzero
minor, the existence of a nonzero minor of the order of the rank inside given sets of rows and
columns, and the description of monomial matrices by weighted permutations, are proved in batch
\texttt{B0034} of \cite{clarelab2026math}, whose files are copied unchanged into batches
\texttt{B0061}, \texttt{B0139} and \texttt{B0157}.

\paragraph{Polar codes and bit-MAP decoding.} Arıkan proves that for a binary-input memoryless
channel of positive symmetric capacity $I(W)$ and a rate $R<I(W)$ there are sets of at least $NR$
indices whose synthetic channels have Bhattacharyya parameters $O(N^{-5/4})$
\cite[Theorem~2, p.~3]{ArikanPolarization}, and that the polar codes have block error probability
$O(N^{-1/4})$ under successive cancellation decoding, on average over the frozen values, and for
every choice of the frozen values when the channel is symmetric
\cite[Theorems~3 and~4, p.~5]{ArikanPolarization}, for the information set of $\fl{NR}$ indices
chosen by the polar coding rule (indices of smallest Bhattacharyya parameters)
\cite[Section~I-C]{ArikanPolarization}. In \cref{thm:frozen} the frozen positions are not selected:
they form a uniformly random set of fixed size, the frozen values are arbitrary, and the criterion
is the average bit-MAP error over the unfrozen transformed bits, in probability over the frozen set.
Reeves and Pfister prove that on a binary memoryless symmetric channel of capacity in $(0,1)$, for
every sequence of Reed--Muller codes with strictly increasing blocklength and rate converging below
capacity, the bit-MAP error probability of the codeword symbols tends to zero
\cite[Theorem~1, p.~1]{ReevesPfisterBitMAP}; \cref{thm:frozen} concerns the transformed
(information) coordinates. Abbe and Sandon prove that the block error probability of Reed--Muller
codes on these channels tends to zero for rates whose limit superior is below capacity
\cite[Section~2, Theorem~1, p.~8]{AbbeSandonBlock}. On the side of finite-length design,
Miloslavskaya studies frozen sets that are Pareto optimal with respect to an estimate of the
maximum-likelihood error by a union bound with the ensemble-averaged weight distribution and a bound
on the list size of successive cancellation list decoding
\cite[Sections~II and~III]{MiloslavskayaFrozen}, and proves an inclusion of the score sets of representative paths that underlies their recursive
construction \cite[Proposition~1, p.~5]{MiloslavskayaFrozen}; \cref{thm:frozen} is an asymptotic
statement for the bitwise MAP decoder.

\paragraph{What is new.} \Cref{thm:outputs} determines, for a unit kernel over $\Fp$ that is not
monomial and is triangular up to permutations of its rows and columns, the limit of the mean entropy per
symbol of a random set of outputs of $A^{\otimes k}$ applied to an arbitrary memoryless source with finite side
information, uniformly in the sampling parameter, together with the limits of $\bk k$ on both sides
of $H$. Its direct predecessor is \cref{thm:rank}: for the erasure source the first mean is a
normalised expected rank and the second is a normalised sum of expected rank increments
(\cref{cor:c10}(2)), and \cref{thm:outputs} extends this case to arbitrary sources, with a prime
field and a triangular kernel in place of an arbitrary field and kernel. \Cref{thm:frozen} gives,
below capacity and for the binary polar transform, a vanishing average bit-MAP error for most frozen
sets of a fixed size, chosen without regard to reliability. \Cref{thm:mixed-rank} gives, over every
field and for products of unit factors of orders at most $D$, an upper bound for the deficit of the
normalised mean rank from $\min(a,b)$, uniform in the densities, in terms of the number $\nm$ of
factors that are not monomial, a lower bound for this deficit at $a=b=1/2$ that depends only on $D$ and on an upper bound
$m_0$ for $\nm$, and for fixed $D$ the
criterion that uniform convergence and convergence at every pair are each equivalent to
$\nm\to\infty$. Its direct predecessor is the first clause of \cref{thm:rank}, part of the result
\texttt{R0129} of batch \texttt{B0061} of \cite{clarelab2026math}, which concerns powers and gives
no rate; here that clause is deduced from \cref{thm:mixed-rank}, with the rate of
\cref{prop:uniform-profile}(1) for the mean. \Cref{prop:triangular-deficit} shows that for the
powers of $\Tri$ at equal interior densities the deficit is at least of order $k^{-1/2}$.

\subsection{Outline of the proof}

\paragraph{Ranks.} For a matrix $C$, the configuration rank $\cfg C(S,T)$ is the dimension of the
span of the coordinate vectors on $S$ and the columns of $C$ on $T$; its average $\ner C(s,t)$ has
derivative $\mgain C(s,t)$ in $s$, the mean probability that one more coordinate is useful, and
$\mgain C(1-\mgain C)$ is the sum of two variance terms (\cref{prop:cfg-rank}(2)(h) and (i)). The term $\bvar C$ is
large when the second random set decides whether a coordinate is useful, and $\gvar C$ is large when
the answer is nearly determined but varies with the coordinate and the first set. The first term is
controlled by a successor comparison: for a unit $A$ that is not monomial, the supports of $A^{-1}$
give a strict gain of $A\otimes Q$ over $Q$ that bounds the integral of $\bvar Q$
(\cref{prop:strict-gain,prop:first-var}). The second is controlled by a square comparison: the
gradient of one coordinate on $Q\otimes Q$ is compared with a row gradient and, by symmetry, with a
column gradient, through the integrated comparison of discrete derivatives under pointwise
domination (\cref{prop:int-compare}); this bounds the integral of $\gvar Q$ by the gain of
$Q\otimes Q$ over $Q$, and for two factors by the gains of $P\otimes Q$ over $Q$ and over $P$
(\cref{prop:second-var}). For $Q=\Wk k$ both gains are increments of one bounded increasing
sequence (\cref{lem:succ-double}), and a rounding lemma that uses only the area under a decreasing
function turns the small integral of $\mgain Q(1-\mgain Q)$ into the profile $\min(s+t,1)$
(\cref{lem:rounding}). For mixed products, one common subproduct of factors that are not monomial,
with the least integrated rank, and a recursion over the scales $3^i$ give the rate of
\cref{thm:mixed-rank}(1) (\cref{prop:common-subproduct,lem:recursion}).

\paragraph{Entropies.} The output entropy $\fQ C(S)=\Hb p((C\Xv)_S\mid\Yv)$
of a unit $C$ is a polymatroid whose discrete derivatives are the conditional entropies of single
outputs (\cref{prop:source-polymatroid}(3)), and for a polymatroid $f$ the integral of
$\bfm f(1-\bfm f)$ is bounded by the integrals of $\Tf f$ and $\Vf f$ (\cref{lem:mean-deriv}). The
successor comparison becomes a gain cubic in the conditional entropy of a coordinate, obtained by
mixing two independent conditional laws through a nonzero off-diagonal entry of the triangular
kernel (\cref{prop:cond-gain,prop:successor}); the square comparison is the same integrated
comparison of discrete derivatives (\cref{prop:square}). Along a Kronecker family of polymatroids
both increments vanish, which gives \cref{thm:outputs} (\cref{prop:abstract-family}(1), (2)).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\revB/batches/B0139}{\texttt{B0139}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}),
\href{https://github.com/clareLab/math/tree/\revC/batches/B0157}{\texttt{B0157}} (commit
\href{https://github.com/clareLab/math/tree/\revC}{\texttt{\StrLeft{\revC}{8}}}) and
\href{https://github.com/clareLab/math/tree/\rev/batches/B0061}{\texttt{B0061}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:outputs} and \cref{thm:frozen}(1)
are the results \texttt{R0338} and \texttt{R0339} of \texttt{B0139}, \cref{thm:mixed-rank}(1),(2)
and \cref{prop:triangular-deficit}(1) are the results \texttt{R0383} and \texttt{R0384} of \texttt{B0157},
and \cref{thm:rank,thm:minors} are the results \texttt{R0129} and \texttt{R0130} of \texttt{B0061},
the constants in \cref{thm:mixed-rank}(1) and \cref{thm:rank}(3) being sharper than in the batches,
and in the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0024/lean}{\texttt{papers/P0024/lean}},
\href{https://github.com/yifen9/math/tree/main/papers/P0024/lean-polar}{\texttt{papers/P0024/lean-polar}}
and
\href{https://github.com/yifen9/math/tree/main/papers/P0024/lean-mixed}{\texttt{papers/P0024/lean-mixed}}
of \cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\subsection{Conventions}\label{sec:conventions}\label{sec:defs}

The natural numbers $\N$ contain $0$. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; indices,
positions and coordinates are numbered from $0$. For $a,b\in\N$, $a\tm b=\max(a-b,0)$ is truncated
subtraction, and where a difference of natural numbers occurs as an exponent or as a size it is
truncated subtraction; where $b\le a$ is evident we write $a-b$. For a real number $x$,
$\flp x$ is the greatest natural number at most $x$ if $x\ge0$ and $0$ if $x<0$, and $\clp x$ is the
least natural number at least $x$ if $x\ge0$ and $0$ if $x<0$. We use $0^0=1$. Real division by zero
gives zero: $x/0=0$ for every real $x$. The natural logarithm is $\log$, with $\log0=0$ and
$\log x=\log\abs x$ for $x<0$, and $\log_b x=\log x/\log b$. We write
\[
h(x)=-x\log x-(1-x)\log(1-x)\qquad(x\in\R)
\]
for the binary entropy in natural units and $h_2=h/\log2$. The cardinality of a finite set $D$ is
$\card D$, and for $S$ contained in a fixed finite ground set $D$ we write $\cmp S=D\setminus S$. For
sets $S$ and an element $x$ we write $S+x=S\cup\{x\}$ and $S-x=S\setminus\{x\}$, and $I\sd I'$ is the
symmetric difference. For a statement $\Phi$, $\ind\Phi$ is $1$ if $\Phi$ holds and $0$ otherwise,
and $\pos v=\max(v,0)$ for real $v$. An integral $\int_a^b$ with $b<a$ is $-\int_b^a$.
Increasing and decreasing are meant in the weak sense, for real functions, for sequences and for set
functions.

Fields are commutative. Matrices are indexed by finite sets; a matrix on a finite set $\iota$ has
rows and columns indexed by $\iota$, and matrices on $\nset n$ are $n\times n$ matrices. Vectors are
columns, $M_y$ is the column of $M$ at $y$, and $e_x$ is the coordinate vector with entry $1$ at $x$
and $0$ elsewhere. A matrix $M$ is a \emph{unit} if there is $M'$ with $MM'=M'M=1$. We write
$\Fp=\Zm p$ for a prime $p$ and $\Ft=\Zm2$, and
\[
\Tri=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad \Kt=\begin{pmatrix}1&0\\1&1\end{pmatrix}
\]
for the $2\times2$ matrices with these rows over the field in question.

\subsection{Kronecker powers, ranks and minors}\label{sec:defs-matrices}

\begin{definition}\label{def:kronpow}
Let $d,k\in\N$. A \emph{word} of length $k$ is a map $x\colon\nset k\to\nset d$, with letters
$x_0,\dots,x_{k-1}$. The map sending a word $x$ to $\sum_{l\in\nset k}x_l\,d^{\,l}$ is a bijection
from the words of length $k$ onto $\nset{d^k}$; we write $\wrd(x')$ for the word of an element
$x'\in\nset{d^k}$, so that $\wrd(x')_l=\fl{x'/d^{\,l}}\bmod d$. For a $d\times d$ matrix $A$ over a
field, $\Wk k$ is the matrix on the set of words of length $k$ with the entries
\[
(\Wk k)_{x,y}=\prod_{l\in\nset k}A_{x_l,y_l}.
\]
For a $d\times d$ matrix $A$ over any commutative ring, $\Bk k=A^{\otimes k}$ is the
$d^k\times d^k$ matrix with the entries given by the same formula,
\[
(\Bk k)_{x',y'}=\prod_{l\in\nset k}A_{\wrd(x')_l,\wrd(y')_l}.
\]
We write $N=d^k$, both for the natural number and for its image in $\R$.
\end{definition}

\begin{definition}\label{def:monomial}
An $n\times n$ matrix $P$ over a ring is \emph{monomial} if every row of $P$ has exactly one nonzero
entry and every column of $P$ has exactly one nonzero entry.
\end{definition}

\begin{definition}\label{def:mixed}
Let $\tau$ be a finite set, $d\colon\tau\to\N$, and let $A_i$ be a $d_i\times d_i$ matrix over a
field for $i\in\tau$. A \emph{word} on $\tau$ is an element $x$ of $\prod_{i\in\tau}\nset{d_i}$. The
matrix $\Pf\tau$ on the set of words on $\tau$ has the entries
\[
(\Pf\tau)_{x,y}=\prod_{i\in\tau}(A_i)_{x_i,y_i},
\]
and for $S\subseteq\tau$ we write $\Pf S$ for the matrix of the family $(A_i)_{i\in S}$. Let
$k\in\N$, $d\colon\nset k\to\N$, let $A_i$ be a $d_i\times d_i$ matrix over any commutative ring for $i\in\nset k$, and let
$N=\prod_{i\in\nset k}d_i$. The map $\nu$ sending a word $x$ on $\nset k$ to
$\sum_{i\in\nset k}x_i\prod_{j<i}d_j$ is a bijection onto $\nset N$, and
$B=A_{k-1}\otimes\cdots\otimes A_0$ is the $N\times N$ matrix with the entries given by the same
formula,
\[
B_{x',y'}=\prod_{i\in\nset k}(A_i)_{\nu^{-1}(x')_i,\,\nu^{-1}(y')_i}.
\]
We write $\Mset$ for the set of $i\in\nset k$ for which $A_i$ is not monomial
(\cref{def:monomial}) and $\nm=\card\Mset$.
\end{definition}

\begin{definition}\label{def:subrank}
Let $B$ be an $n\times n$ matrix over a field $K$ and $I,J\subseteq\nset n$. The \emph{rank on $I$
and $J$} is
\[
\sr B(I,J)=\rk\,(B_{ij})_{i\in I,\,j\in J},
\]
the rank over $K$ of the submatrix with rows in $I$ and columns in $J$, indexed by the elements of
$I$ and $J$ themselves. For a matrix $M$ with rows and columns indexed by finite sets and
subsets $I$ and $J$ of these sets we write $\rk M[I,J]$ for the rank of the submatrix on $I$ and $J$
in the same sense.
\end{definition}

\begin{definition}\label{def:minors}
Let $B$ be an $n\times n$ matrix over a commutative ring and $I,J\subseteq\nset n$. Let
$i_0<\dots<i_{p-1}$ be the elements of $I$ and $j_0<\dots<j_{q-1}$ those of $J$. The \emph{minor}
of $B$ on $I$ and $J$ is
\[
\mnr B(I,J)=\begin{cases}\det\,(B_{i_a,j_b})_{a,b\in\nset p}&\text{if }q=p,\\ 0&\text{if }q\ne p,\end{cases}
\]
where the determinant of the $0\times0$ matrix is $1$. For $B$ over a field, $\mc(B)$ is the number of pairs
$(I,J)$ of subsets of $\nset n$ with $\mnr B(I,J)\ne0$, and for $p\in\N$, $\mcs p(B)$ is the number
of these pairs with $\card I=p$. Distinct pairs are counted separately also when their minors are
equal.
\end{definition}

\subsection{Averages over random subsets}\label{sec:defs-averages}

\begin{definition}\label{def:bern}
Let $D$ be a finite set of elements of a set $\Omega$, let $f$ be a real function on the finite
subsets of $\Omega$ and $s\in\R$. The \emph{subset average} of $f$ on $D$ at $s$ is
\[
\bern sD f=\sum_{S\subseteq D}s^{\card S}(1-s)^{\card D-\card S}f(S).
\]
If $\Omega$ is finite we write $\Bern s f=\bern s\Omega f$. For $N\in\N$, $s\in\R$ and
$S\subseteq\nset N$ we put $\bw s(S)=s^{\card S}(1-s)^{N-\card S}$.
\end{definition}

For $0\le s\le1$ we read $\bern sD f$ as the mean of $f(S)$ for a random subset $S$ of $D$ that
contains each element of $D$ independently with probability $s$, and we then say that $S$ is
\emph{sampled at $s$} on $D$. Where a subset average is written with an expression in the place of
$f$, the subset over which it averages is named in the text.

\begin{definition}\label{def:pairavg}
Let $n\in\N$, let $f$ be a real function on pairs $(I,J)$ of subsets of $\nset n$, let $a,b\in\R$
and $p,q\in\N$. The \emph{Bernoulli average} and the \emph{uniform average} of $f$ are
\begin{align*}
\Eab ab f&=\sum_{I\subseteq\nset n}\sum_{J\subseteq\nset n}
a^{\card I}(1-a)^{n-\card I}\,b^{\card J}(1-b)^{n-\card J}f(I,J),\\
\Uab pq f&=\frac{\sum_{I\subseteq\nset n,\ \card I=p}\ \sum_{J\subseteq\nset n,\ \card J=q}f(I,J)}
{\binom np\binom nq}.
\end{align*}
\end{definition}

For $0\le a,b\le1$ we read $\Eab ab f$ as the mean of $f(I,J)$ for independent random subsets $I$
and $J$ of $\nset n$ sampled at $a$ and at $b$, and for $p,q\le n$ we read $\Uab pq f$ as the mean
of $f(I,J)$ for independent uniform random subsets of sizes $p$ and $q$.

\section{The common subset argument}\label{sec:subsets}

This section collects the calculus of subset averages that the rest of the paper uses: the algebra
of the averages $\bern sD$ of \cref{def:bern} (\cref{sec:subsets-calculus}), the configuration rank
and its averages (\cref{sec:subsets-config}), a comparison, for a submodular function on the subsets
of a product $D\times E$, of the average over whole blocks $D\times T$ with the average over
independent coordinates (\cref{sec:subsets-interp}), and a comparison of the discrete derivatives of
two submodular functions together with a rounding lemma (\cref{sec:variance-compare}). The last two
enter both variance estimates of \cref{sec:variance} and the entropy estimates of
\cref{sec:profile}.

\begin{definition}\label{def:setfun}
Let $f$ be a real function on the finite subsets of a set $\Omega$. For $x\in\Omega$ and a finite
$S\subseteq\Omega$, the \emph{discrete derivative} of $f$ at $x$ is
\[
\gr x f(S)=f(S+x)-f(S-x).
\]
The function $f$ is \emph{submodular} if $f(S\cap T)+f(S\cup T)\le f(S)+f(T)$ for all finite
$S,T\subseteq\Omega$, and \emph{increasing} if $f(S)\le f(T)$ whenever $S\subseteq T$. For finite sets
$D$ and $E$ and $S\subseteq D\times E$, the \emph{row} of $S$ at $i\in D$ and the \emph{column} of $S$
at $y\in E$ are
\[
S_i=\{y\in E:(i,y)\in S\},\qquad S^y=\{i\in D:(i,y)\in S\}.
\]
\end{definition}

\subsection{Calculus on subsets}\label{sec:subsets-calculus}

In this subsection $\Omega$ is a set, $D$, $D_1$, $D_2$, $P$, $Q$ and $B$ are finite subsets of
$\Omega$, and $f$ and $g$ are real functions on the finite subsets of $\Omega$. For $0\le s\le1$
part (2)(a) says that a sample on a disjoint union is the union of independent samples on the two
parts, (2)(j) that replacing the part of a sample inside $B$ by the part inside $B$ of a fresh
independent sample does not change the average, (4)(a) that the union of independent samples at
$p$ and at $q$ is a sample at $p+q-pq$, and (4)(b), (c) that if a set $M$ is sampled at $\delta$ and
then $S$ is sampled at $s$ on $D\setminus M$, the sets $S$ and $S\cup M$ are samples on $D$ at
$(1-\delta)s$ and at $(1-\delta)s+\delta$.

\begin{lemma}[Product sampling]\label{lem:bern-split}
Let $s,c,p,q,\delta\in\R$.
\begin{enumerate}
\item Algebra.
\begin{enumerate}
\item $\bern s\varnothing f=f(\varnothing)$.
\item If $f(S)=g(S)$ for every $S\subseteq D$, then $\bern sDf=\bern sDg$.
\item $\bern sD(f+g)=\bern sDf+\bern sDg$, $\bern sD(f-g)=\bern sDf-\bern sDg$,
$\bern sD(-f)=-\bern sDf$, $\bern sD[S\mapsto cf(S)]=c\,\bern sDf$,
$\bern sD[S\mapsto f(S)c]=(\bern sDf)\,c$ and $\bern sD[S\mapsto f(S)/c]=(\bern sDf)/c$.
\item For a finite set $I$ and real functions $f_i$, $i\in I$, on the finite subsets of $\Omega$,
$\bern sD\bigl[S\mapsto\sum_{i\in I}f_i(S)\bigr]=\sum_{i\in I}\bern sDf_i$.
\item For a further set $\Omega'$, a finite $D'\subseteq\Omega'$ and a real function
$\phi$ of a finite $S\subseteq\Omega$ and a finite $T\subseteq\Omega'$,
$\bern sD\bigl[S\mapsto\bern q{D'}[T\mapsto\phi(S,T)]\bigr]
=\bern q{D'}\bigl[T\mapsto\bern sD[S\mapsto\phi(S,T)]\bigr]$.
\item Let $0\le s\le1$. If $f(S)\ge0$ for every $S\subseteq D$, then $\bern sDf\ge0$; if
$f(S)\le g(S)$ for every $S\subseteq D$, then $\bern sDf\le\bern sDg$.
\item If $x\in\Omega\setminus D$, then
$\bern s{D+x}f=s\,\bern sD[S\mapsto f(S+x)]+(1-s)\,\bern sDf$.
\item $\bern sD[S\mapsto c]=c$, $\bern 1Df=f(D)$ and $\bern 0Df=f(\varnothing)$.
\end{enumerate}
\item Restriction and resampling.
\begin{enumerate}
\item If $D_1\cap D_2=\varnothing$, then
$\bern s{D_1\cup D_2}f=\bern s{D_1}\bigl[S_1\mapsto\bern s{D_2}[S_2\mapsto f(S_1\cup S_2)]\bigr]$.
\item If $D_1\subseteq D$, then $\bern sD[S\mapsto f(S\cap D_1)]=\bern s{D_1}f$.
\item If $P,Q\subseteq D$ and $P\cap Q=\varnothing$, then
$\bern sD[S\mapsto f(S\cap P)\,g(S\cap Q)]=\bern sD[S\mapsto f(S\cap P)]\cdot\bern sD[S\mapsto g(S\cap Q)]$.
\item Let $x\in D$ and suppose that $f(S-x)=f(S)$ for every finite $S\subseteq\Omega$. Then
$\bern sDf=\bern s{D-x}f$, $\bern sD\bigl[S\mapsto\ind{x\notin S}f(S)\bigr]=(1-s)\,\bern sDf$ and
$\bern sD\bigl[S\mapsto\ind{x\in S}f(S)\bigr]=s\,\bern sDf$.
\item For a set $\Omega'$, an injective map $e\colon\Omega\to\Omega'$ and a real function $f'$ on
the finite subsets of $\Omega'$, $\bern s{e(D)}f'=\bern sD[S\mapsto f'(e(S))]$.
\item For finite sets $\Omega$ and $\Omega'$, a bijection $e\colon\Omega\to\Omega'$ and a real
function $f'$ on the subsets of $\Omega'$, $\bern s{\Omega'}f'=\bern s{\Omega}[S\mapsto f'(e(S))]$.
\item If $\Omega$ is finite, then $\Bern s[S\mapsto f(\cmp S)]=\Bern{1-s}f$, with
$\cmp S=\Omega\setminus S$.
\item If $x\in D$, then $\bern sDf=s\,\bern sD[S\mapsto f(S+x)]+(1-s)\,\bern sD[S\mapsto f(S-x)]$.
\item If $x\in D$, then $\bern sD\bigl[S\mapsto\ind{x\in S}f(S)\bigr]=s\,\bern s{D-x}[S\mapsto f(S+x)]$.
\item If $B\subseteq D$, then
$\bern sD\bigl[S\mapsto\bern sD[U\mapsto f((S\setminus B)\cup(U\cap B))]\bigr]=\bern sDf$.
\end{enumerate}
\item Moments and slices.
\begin{enumerate}
\item If $x\in D$, then $\bern sD\bigl[S\mapsto\ind{x\in S}\bigr]=s$.
\item $\bern sD\bigl[S\mapsto\card S\bigr]=s\card D$.
\item If $x\in D$, then $\bern sD\bigl[S\mapsto\ind{S=\{x\}}\bigr]=s(1-s)^{\card D-1}$.
\item $\bern sD\bigl[S\mapsto(\card S-s\card D)^2\bigr]=s(1-s)\card D$.
\item Let $D$ be a set and $E$ a finite set, and for a finite $S\subseteq D\times E$ and $i\in D$
let $S_i=\{y\in E:(i,y)\in S\}$. For finite $S,T\subseteq D\times E$, $i\in D$, a finite
$J\subseteq D$ and $U\subseteq E$: $y\in S_i$ if and only if $(i,y)\in S$; $(S\cup T)_i=S_i\cup T_i$
and $(S\cap T)_i=S_i\cap T_i$; if $T\subseteq J\times E$ and $i\notin J$, then $T_i=\varnothing$;
$(\{i\}\times U)_i=U$ and $(S\cap(\{i\}\times E))_i=S_i$.
\item In the setting of (e), for $i\in D$ and a real function $g$ on the subsets of $E$,
$\bern s{\{i\}\times E}[T\mapsto g(T_i)]=\bern sEg$; if $D$ is finite, then also
$\bern s{D\times E}[T\mapsto g(T_i)]=\bern sEg$.
\item In the setting of (e), for a finite $J\subseteq D$ and real functions $g_i$, $i\in D$, on the
subsets of $E$,
$\bern s{J\times E}\bigl[T\mapsto\prod_{i\in J}g_i(T_i)\bigr]=\prod_{i\in J}\bern sEg_i$;
if $D$ is finite, then $\bern s{D\times E}\bigl[T\mapsto\prod_{i\in D}g_i(T_i)\bigr]=\prod_{i\in
D}\bern sEg_i$ and $\bern s{D\times E}\bigl[T\mapsto\sum_{i\in D}g_i(T_i)\bigr]=\sum_{i\in
D}\bern sEg_i$.
\item Let $D$ be a finite set and $E$ a set, and for a finite $S\subseteq D\times E$ and $y\in E$
let $S^y=\{i\in D:(i,y)\in S\}$. For such $S$, $y\in E$ and $U\subseteq D$: $i\in S^y$ if and only
if $(i,y)\in S$; $(U\times\{y\})^y=U$ and $(S\cap(D\times\{y\}))^y=S^y$.
\item In the setting of (h), for $y\in E$ and a real function $g$ on the subsets of $D$,
$\bern s{D\times\{y\}}[T\mapsto g(T^y)]=\bern sDg$; if $E$ is finite, then also
$\bern s{D\times E}[T\mapsto g(T^y)]=\bern sDg$.
\end{enumerate}
\item Change of parameter.
\begin{enumerate}
\item $\bern pD\bigl[S\mapsto\bern qD[U\mapsto f(S\cup U)]\bigr]=\bern{p+q-pq}Df$.
\item $\bern\delta D\bigl[M\mapsto\bern s{D\setminus M}f\bigr]=\bern{(1-\delta)s}Df$.
\item $\bern\delta D\bigl[M\mapsto\bern s{D\setminus M}[S\mapsto f(S\cup M)]\bigr]=\bern{(1-\delta)s+\delta}Df$.
\item If $f(S)\le f(T)$ whenever $S\subseteq T\subseteq D$, then $p'\mapsto\bern{p'}Df$ is increasing
on $[0,1]$; if $f(T)\le f(S)$ whenever $S\subseteq T\subseteq D$, then $p'\mapsto\bern{p'}Df$ is
decreasing on $[0,1]$.
\end{enumerate}
\item Derivative in the parameter.
\begin{enumerate}
\item For $x\in\Omega$ and a finite $S\subseteq\Omega$, $\gr xf(S-x)=\gr xf(S)$.
\item The function $p'\mapsto\bern{p'}Df$ is differentiable at $s$ with derivative
$\sum_{x\in D}\bern sD\gr xf$.
\item The function $p'\mapsto\bern{p'}Df$ is continuous on $\R$.
\item For all $a,b\in\R$,
$\int_a^b\sum_{x\in D}\bern {p'}D\gr xf\,dp'=\bern bDf-\bern aDf$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
Every induction on a finite set below adds one element $x$ at a time to a set not containing it,
splits the averages at $x$ by (1)(g), and is carried out for all functions at once, so that the
induction hypothesis applies both to $f$ and to $S\mapsto f(S+x)$.

(1) Parts (a) to (f) follow from \cref{def:bern}: the only subset of $\varnothing$ is
$\varnothing$, with weight $1$; finite sums distribute over the operations of (c), with division by
$c$ read as multiplication by $c^{-1}$ (also for $c=0$); (d) and (e) exchange two finite sums; and
for $0\le s\le1$ every weight $s^m(1-s)^l$ is nonnegative. (g) The subsets of $D+x$ are the sets
$S$ and $S+x$ with $S\subseteq D$, each obtained once, and the weight on $D+x$ of $S+x$ is $s$ times,
that of $S$ is $1-s$ times, the weight of $S$ on $D$. (h) By induction from (a) and (g): $sc+(1-s)c=c$,
$\bern 1{D+x}f=\bern 1D[S\mapsto f(S+x)]$ and $\bern 0{D+x}f=\bern 0Df$.

(2) (a) Induction on $D_2$. Since $S_1\cup(S_2+x)=(S_1\cup S_2)+x$, splitting at $x$ both
$\bern s{D_1\cup(D_2+x)}f$ and the inner averages over $D_2+x$ gives the same combination of the
two cases of the induction hypothesis, by (1)(c). (b) is (a) for the disjoint sets $D_1$ and
$D\setminus D_1$ together with (1)(h), since $(S_1\cup S_2)\cap D_1=S_1$. (c) By (b) the left side
is an average over $P\cup Q$, by (a) it is the iterated average over $S_1\subseteq P$ and
$S_2\subseteq Q$ of $f(S_1)g(S_2)$, which factorises by (1)(c), and (b) identifies the factors.
(d) With $D'=D-x$ we have $f(S+x)=f(S)$ for $S\subseteq D'$, and (1)(g) for $D=D'+x$ gives the
three identities. (e) Induction on $D$, with $e(D+x)=e(D)+e(x)$ and $e(x)\notin e(D)$; (f) is (e)
with $D=\Omega$. (g) Reindex the sum of \cref{def:bern} by $T=\cmp S$; the weight of $S$ at $s$ is
the weight of $T$ at $1-s$. (h) and (i) are (1)(g) for $D=(D-x)+x$, rewritten with $(S+x)+x=S+x$,
$(S+x)-x=S$ and $S-x=S$ for $S\subseteq D-x$. (j) By (b) with $D_1=B$ and with $D_1=D\setminus B$,
the left side is $\bern s{D\setminus B}\bigl[S_1\mapsto\bern sB[V\mapsto f(S_1\cup V)]\bigr]$,
which is $\bern sDf$ by (a).

(3) (a) is the third identity of (2)(d) for the constant $1$, with (1)(h). (b) and (d) follow by
induction from (1)(g), (c), (h): $s(s\card D+1)+(1-s)s\card D=s(\card D+1)$, and with
$u=\card S-s\card D$, $s(u+1-s)^2+(1-s)(u-s)^2=u^2+s(1-s)$. (c) Only the term indexed by $S=\{x\}$
can contribute. Its weight is $s(1-s)^{\card D-1}$. (e) and (h) compare memberships. (f) and (i)
are (2)(e) for the injective maps $y\mapsto(i,y)$ and $i\mapsto(i,y)$, with (e), (h) and (2)(b) for
$D_1=\{i\}\times E$ and $D_1=D\times\{y\}$. (g) Induction on $J$: for $j\notin J$, $(J+j)\times E$ is
the disjoint union of $\{j\}\times E$ and $J\times E$; by (2)(a) and (e) the integrand becomes
$g_j((T_1)_j)\prod_{i\in J}g_i((T_2)_i)$ for $T_1\subseteq\{j\}\times E$ and $T_2\subseteq J\times
E$, and (1)(c), the induction hypothesis and (f) give the product. The sum follows from (1)(d) and
(f).

(4) (a) to (c) by induction on $D$. For (a), with $r=p+q-pq$, three of the four unions of $S$ or
$S+x$ with $U$ or $U+x$ equal $(S\cup U)+x$, so the left side for $D+x$ is $(p+(1-p)q)$ times the
average of $f((S\cup U)+x)$ plus $(1-p)(1-q)$ times that of $f(S\cup U)$, and $p+(1-p)q=r$. For (b),
put $u=(1-\delta)s$; since $(D+x)\setminus(M+x)=D\setminus M$ and $(D+x)\setminus M=(D\setminus M)+x$
for $M\subseteq D$, the left side for $D+x$ is
$\delta A_0+(1-\delta)(sA_1+(1-s)A_0)=uA_1+(1-u)A_0$, where $A_1$ and $A_0$ are the left sides for
$D$ with $S\mapsto f(S+x)$ and with $f$. For (c), in the same way with $S\cup(M+x)=(S+x)\cup
M=(S\cup M)+x$, the left side for $D+x$ is $(u+\delta)B_1+(1-u-\delta)B_0$. (d) Let $0\le p_1\le p_2\le1$; if $p_1=1$, then $p_2=1$ and there is nothing to show, so let
$p_1<1$. Then $r=(p_2-p_1)/(1-p_1)\in[0,1]$ and $p_1+r-p_1r=p_2$, so by (1)(h), (1)(f)
and (a),
$\bern{p_1}Df=\bern{p_1}D\bigl[S\mapsto\bern rD[U\mapsto f(S)]\bigr]
\le\bern{p_1}D\bigl[S\mapsto\bern rD[U\mapsto f(S\cup U)]\bigr]=\bern{p_2}Df$. For a decreasing $f$
apply this to $-f$.

(5) (a) $(S-x)+x=S+x$ and $(S-x)-x=S-x$. (b) Induction on $D$. With
$A(p')=\bern{p'}D[S\mapsto f(S+x)]$ and $B(p')=\bern{p'}Df$, (1)(g) gives
$\bern{p'}{D+x}f=p'A(p')+(1-p')B(p')$, whose derivative at $s$ is, by the product rule and the
induction hypothesis, $A(s)-B(s)+s\sum_{y\in D}\bern sD\gr y[V\mapsto f(V+x)]+(1-s)\sum_{y\in D}\bern
sD\gr yf$. For $S\subseteq D$, $\gr xf(S+x)=\gr xf(S)=f(S+x)-f(S)$, so by (1)(g) the term $y=x$ of
$\sum_{y\in D+x}\bern s{D+x}\gr yf$ is $A(s)-B(s)$; for $y\in D$, $\gr yf(S+x)=\gr y[V\mapsto
f(V+x)](S)$, and (1)(g) gives the remaining terms. (c) A function differentiable everywhere is
continuous. (d) By (b) and (c) the integrand is continuous and is the derivative of
$p'\mapsto\bern{p'}Df$; apply the fundamental theorem of calculus.
\end{proof}

\subsection{Two families of vectors}\label{sec:subsets-config}

This subsection proves the properties of the configuration rank, the dimension of the span of the
coordinate vectors on $S$ and the columns of a matrix $C$ on $T$, and of its averages. Its
ingredients are the diminishing returns of submodular functions and the dimension formula. The
identity $\cfg C(S,T)=\card S+\rk C[\cmp S,T]$ of \cref{prop:cfg-rank}(1)(d) relates the
configuration rank to the ranks of submatrices.

\begin{lemma}[Diminishing returns]\label{lem:submod-diff}
Let $\Omega$ be a set and $f$ a submodular real function on the finite subsets of $\Omega$.
\begin{enumerate}
\item If $X\subseteq X'$ and $Y\cap X'=\varnothing$ for finite $X,X',Y\subseteq\Omega$, then
$f(X'\cup Y)-f(X')\le f(X\cup Y)-f(X)$.
\item For every $x\in\Omega$, $\gr xf(T)\le\gr xf(S)$ whenever $S\subseteq T$.
\item Let $\Omega'$ be a set and $F$ a real function of a finite $S\subseteq\Omega$ and a finite
$T\subseteq\Omega'$ such that $S\mapsto F(S,T)$ is submodular for every $T$. If $0\le p\le1$ and
$D'\subseteq\Omega'$ is finite, then $S\mapsto\bern p{D'}[T\mapsto F(S,T)]$ is submodular.
\item For a finite set $I$ and submodular real functions $f_i$, $i\in I$, on the finite subsets of
$\Omega$, the function $S\mapsto\sum_{i\in I}f_i(S)$ is submodular.
\item Let $D$ be a set, $E$ a finite set, $g$ a submodular real function on the subsets of $E$ and
$i\in D$. With the rows $S_i$ of \cref{lem:bern-split}(3)(e), the function $S\mapsto g(S_i)$ on the finite subsets of $D\times E$ is submodular.
\item Let $n\in\N$, let $f$ be a submodular real function on the subsets of $\nset n$, and for $m\le n$
let $\bar f(m)$ be the mean of $f$ over the subsets of $\nset n$ with $m$ elements.
\begin{enumerate}
\item If $m+2\le n$, then $\bar f(m)+\bar f(m+2)\le2\bar f(m+1)$.
\item If $m\le n$, then $\bern{m/n}{\nset n}f\le\bar f(m)$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The submodular inequality for $X\cup Y$ and $X'$ reads $f(X)+f(X'\cup Y)\le f(X\cup Y)+f(X')$,
since $(X\cup Y)\cap X'=X$ and $(X\cup Y)\cup X'=X'\cup Y$.
(2) Apply (1) to $S-x\subseteq T-x$ and $Y=\{x\}$, and use $(U-x)\cup\{x\}=U+x$.
(3) By \cref{lem:bern-split}(1)(c) the two sides of the submodular inequality for the average are
the averages of the two sides for $F(\cdot,T)$, compared term by term by
\cref{lem:bern-split}(1)(f).
(4) Add the inequalities.
(5) $(S\cap T)_i=S_i\cap T_i$ and $(S\cup T)_i=S_i\cup T_i$ by \cref{lem:bern-split}(3)(e).
(6)(a) For $\card S=m$ and distinct $x,y\notin S$, (1) gives $f(S+x+y)-f(S+y)\le f(S+x)-f(S)$. Under the
uniform choice of such a triple $(S,x,y)$ the sets $S$, $S+x$, $S+y$ and $S+x+y$ are uniform among the
subsets with $m$, $m+1$, $m+1$ and $m+2$ elements, so averaging gives
$\bar f(m+2)-\bar f(m+1)\le\bar f(m+1)-\bar f(m)$.
(b) For $n=0$ both sides are $f(\varnothing)$. Let $n>0$. A sequence with the property (a) lies below a
line through its value at $m$: there is $\delta\in\R$ with $\bar f(r)\le\bar f(m)+(r-m)\delta$ for
$r\le n$. By the expansion by sizes of \cref{lem:by-size}(1), the average of $f$ at $m/n$ is that of
$S\mapsto\bar f(\card S)$; its weights are nonnegative, and \cref{lem:bern-split}(1)(c), (f), (h) and
(3)(b), with the mean $m$ of $\card S$, bound it by $\bar f(m)$.
\end{proof}

In the rest of this subsection $K$ is a field, $D$ is a finite set with $n=\card D$ and $C$ is a
matrix on $D$ over $K$. Vectors are in $K^D$, and for $S\subseteq D$ we write $\cmp S=D\setminus S$.

\begin{definition}\label{def:cfg}
Let $C$ be a matrix on a finite set $D$ with $n=\card D$ over a field $K$, and let $s,t\in\R$. The
\emph{configuration rank} of $S,T\subseteq D$ is the dimension of the span of the coordinate vectors
on $S$ and the columns of $C$ on $T$,
\[
\cfg C(S,T)=\dim_K\spn\bigl(\{e_x:x\in S\}\cup\{C_y:y\in T\}\bigr),
\]
and we put
\[
\er C(S)=\bern tD\bigl[T\mapsto\cfg C(S,T)\bigr],\qquad
\ner C(s,t)=\frac{\bern sD\er C}{n}.
\]
The function $\er C$ depends on $t$, which is suppressed when it is fixed.
\end{definition}

\begin{definition}\label{def:gains}
In the setting of \cref{def:cfg}, the \emph{gain} of $x\in D$ at $S\subseteq D$ is $\mg C(x,S)=\gr x\er C(S)$. For a real function $Z$
of $x\in D$ and $S\subseteq D$ write $\avg Zs=n^{-1}\sum_{x\in D}\bern sD[S\mapsto Z(x,S)]$. The
\emph{mean gain} and the two \emph{variance terms} are
\[
\mgain C(s,t)=\avg{\mg C}s,\qquad
\bvar C(s,t)=\avg{\mg C(1-\mg C)}s,\qquad
\gvar C(s,t)=\avg{\mg C^2}s-\mgain C(s,t)^2 .
\]
The prime in $\gvar C$ is part of the name and does not denote a derivative.
\end{definition}

\begin{definition}\label{def:words}
Let $d,k\in\N$ and let $A$ be a $d\times d$ matrix over a field. The bijections
\[
\consE\colon\nset d\times\nset d^{\nset k}\to\nset d^{\nset{k+1}},\qquad
\appE\colon\nset d^{\nset k}\times\nset d^{\nset k}\to\nset d^{\nset{k+k}}
\]
prepend a letter and concatenate two words: $\consE(a,x)$ has the letters $a,x_0,\dots,x_{k-1}$,
and $\appE(x,y)$ has the letter $x_l$ at position $l$ and $y_l$ at position $k+l$ for $l\in\nset k$.
With $\ner C$ and $\mgain C$ of \cref{def:cfg,def:gains}, for $s,t\in\R$ we write
\[
\ner k(s,t)=\ner{\Wk k}(s,t),\qquad
\Ik k(t)=\int_0^1\ner k(s,t)\,ds,\qquad
\Jk k(t)=\int_0^1\mgain{\Wk k}(s,t)\bigl(1-\mgain{\Wk k}(s,t)\bigr)\,ds .
\]
\end{definition}

\begin{proposition}[Configuration rank]\label{prop:cfg-rank}
\begin{enumerate}
\item Let $S,T\subseteq D$. In the clauses involving $x$, let $x\in D$.
\begin{enumerate}
\item $\cfg C(S,T)\le\card S+\card T$ and $\cfg C(S,T)\le n$.
\item $S\mapsto\cfg C(S,T)$ and $T\mapsto\cfg C(S,T)$ are increasing, and, as real functions,
submodular.
\item $\cfg C(S+x,T)$ equals $\cfg C(S,T)$ or $\cfg C(S,T)+1$, and it equals $\cfg C(S,T)+1$ if and
only if $e_x\notin\spn(\{e_z:z\in S\}\cup\{C_y:y\in T\})$.
\item $\cfg C(S,T)=\card S+\rk C[\cmp S,T]$.
\item $\cfg C(S,\varnothing)=\card S$ and $\cfg C(D,T)=n$.
\item If $C$ is a unit, then $\rk C[D,T]=\card T$, $\cfg C(\varnothing,T)=\card T$ and
$\cfg C(S,T)=\cfg{C^{-1}}(T,S)$.
\item For a finite set $D'$, a bijection $e\colon D'\to D$, the matrix
$C^e=(C_{e(i),e(j)})_{i,j\in D'}$ on $D'$ and $S',T'\subseteq D'$,
$\cfg{C^e}(S',T')=\cfg C(e(S'),e(T'))$.
\end{enumerate}
\item Let $s,t\in\R$ and $S\subseteq D$. In the clauses involving $x$, let $x\in D$. The function
$\er C$ and the gains are taken at the parameter $t$.
\begin{enumerate}
\item If $0\le t\le1$, then $\er C$ is submodular and increasing.
\item For every $T\subseteq D$, $\cfg C(S+x,T)$ equals $\cfg C(S-x,T)$ or $\cfg C(S-x,T)+1$.
\item $\mg C(x,S)=\bern tD\bigl[T\mapsto\cfg C(S+x,T)-\cfg C(S-x,T)\bigr]$, and if $0\le t\le1$,
then $0\le\mg C(x,S)\le1$.
\item $\er C(D)=n$, and if $C$ is a unit, then $\er C(\varnothing)=tn$.
\item If $D\ne\varnothing$, then $\ner C(1,t)=1$; if moreover $C$ is a unit, then $\ner C(0,t)=t$
and $\ner C(s,t)=t+\int_0^s\mgain C(u,t)\,du$.
\item If $0\le s\le1$ and $0\le t\le1$, then $\ner C(s,t)\le\min(s+t,1)$, $0\le\mgain C(s,t)\le1$
and $0\le\bvar C(s,t)\le1/4$.
\item If $0\le s\le1$, then $t'\mapsto\ner C(s,t')$ is increasing on $[0,1]$; if $0\le t\le1$, then
$s'\mapsto\mgain C(s',t)$ is decreasing on $[0,1]$.
\item The function $s'\mapsto\ner C(s',t)$ is differentiable at $s$ with derivative $\mgain C(s,t)$,
and the functions $s'\mapsto\ner C(s',t)$, $\mgain C(s',t)$, $\bvar C(s',t)$ and $\gvar C(s',t)$ are
continuous on $\R$.
\item $\mgain C(s,t)\bigl(1-\mgain C(s,t)\bigr)=\bvar C(s,t)+\gvar C(s,t)$.
\item For a finite set $D'$, a bijection $e\colon D'\to D$, the matrix $C^e$ of (1)(g) and
$S'\subseteq D'$, $\er{C^e}(S')=\er C(e(S'))$ and $\ner{C^e}(s,t)=\ner C(s,t)$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Write $G(S,T)=\{e_z:z\in S\}\cup\{C_y:y\in T\}$; it is the image of the disjoint union of $S$
and $T$ under the family that sends $z$ in the first copy of $D$ to $e_z$ and $y$ in the second copy
to $C_y$, and $G(S+x,T)=G(S,T)\cup\{e_x\}$.
(a) $G(S,T)$ has at most $\card S+\card T$ elements and spans a subspace of $K^D$.
(b) The span grows with the generating set. For a family $v$ of vectors and finite index sets $A$
and $B$, $\spn v(A\cap B)\subseteq\spn v(A)\cap\spn v(B)$ and $\spn v(A\cup B)=\spn v(A)+\spn v(B)$, so
the dimension formula $\dim(U+U')+\dim(U\cap U')=\dim U+\dim U'$ gives
$\dim\spn v(A\cap B)+\dim\spn v(A\cup B)\le\dim\spn v(A)+\dim\spn v(B)$. Intersections and unions of
the disjoint unions of $S,T$ and of $S',T'$ are the disjoint unions of $S\cap S',T\cap T'$ and of
$S\cup S',T\cup T'$, which gives submodularity in each argument.
(c) $\spn(G(S,T)\cup\{e_x\})=Ke_x+\spn G(S,T)$ equals $\spn G(S,T)$ if $e_x\in\spn G(S,T)$, and
otherwise has dimension one more, by the dimension formula with $Ke_x\cap\spn G(S,T)=0$.
(d) Let $\pi\colon K^D\to K^{\cmp S}$ restrict vectors to $\cmp S$. It is surjective with
$\ker\pi=\spn\{e_z:z\in S\}$, of dimension $\card S$. For $U=\spn G(S,T)$ we have $\ker\pi\subseteq
U$, and $\pi(U)$ is spanned by the columns $\pi C_y$, $y\in T$, of $C[\cmp S,T]$. Rank and nullity of
$\pi$ restricted to $U$ give $\dim U=\dim\pi(U)+\dim(U\cap\ker\pi)=\rk C[\cmp S,T]+\card S$.
(e) By (d): a matrix with no columns, or no rows, has rank $0$.
(f) The columns of a unit are linearly independent, so $\rk C[D,T]=\card T$, and (d) with
$\cmp\varnothing=D$ gives $\cfg C(\varnothing,T)=\card T$. The injective map $v\mapsto C^{-1}v$ sends
$e_z$ to $(C^{-1})_z$ and $C_y$ to $e_y$, hence $\spn G(S,T)$ isomorphically onto the span of the
generating set of $\cfg{C^{-1}}(T,S)$.
(g) By (d), as $C^e[\cmp{S'},T']$ is $C[\cmp{e(S')},e(T')]$ with rows and columns reindexed along
bijections induced by $e$, which does not change the rank.

(2) (a) Submodularity is \cref{lem:submod-diff}(3) for $F=\cfg C$, by (1)(b); monotonicity follows
from (1)(b) and \cref{lem:bern-split}(1)(f).
(b) This is (1)(c) for $S-x$, as $S+x=(S-x)+x$.
(c) The identity is \cref{def:gains} with \cref{lem:bern-split}(1)(c). For $0\le t\le1$ the integrand
takes values in $\{0,1\}$ by (b), and \cref{lem:bern-split}(1)(f), (h) give the bounds.
(d) By (1)(e), (1)(f), \cref{lem:bern-split}(1)(h) and (3)(b).
(e) For $n\ne0$, \cref{lem:bern-split}(1)(h) gives $\ner C(1,t)=\er C(D)/n=1$ and
$\ner C(0,t)=\er C(\varnothing)/n$, which is $t$ for a unit by (d); the integral formula follows
from (h) below and the fundamental theorem of calculus.
(f) By (1)(a), \cref{lem:bern-split}(1)(c), (f), (h) and (3)(b), $\er C(S)\le\card S+tn$ and
$\er C(S)\le n$; averaging over $S$ at $s$ and dividing by $n$ gives $\ner C(s,t)\le\min(s+t,1)$
(for $n=0$, $\ner C(s,t)=0\le\min(s+t,1)$, as $s+t\ge0$). By (c) the averages of the gains lie in
$[0,1]$, so $0\le\mgain C(s,t)\le1$, and $\mg C(1-\mg C)=1/4-(\mg C-1/2)^2\in[0,1/4]$ gives the bound
on $\bvar C$.
(g) By (1)(b) and \cref{lem:bern-split}(4)(d), $\er C(S)$ increases with $t'\in[0,1]$; average over
$S$ and divide by $n$. By (a) and \cref{lem:submod-diff}(2) each $\mg C(x,\cdot)$ is decreasing, and
\cref{lem:bern-split}(4)(d) gives the second claim.
(h) By \cref{lem:bern-split}(5)(b) the derivative of $s'\mapsto\bern{s'}D\er C$ at $s$ is
$\sum_{x\in D}\bern sD\mg C(x,\cdot)$; divide by $n$. The four functions are built by finite sums,
division by $n$, squaring and subtraction from functions $s'\mapsto\bern{s'}D\phi$, which are
continuous by \cref{lem:bern-split}(5)(c).
(i) By \cref{lem:bern-split}(1)(c), $\bvar C=\mgain C-\avg{\mg C^2}s$, hence
$\mgain C(1-\mgain C)=\bvar C+\avg{\mg C^2}s-\mgain C^2=\bvar C+\gvar C$.
(j) By (1)(g) and \cref{lem:bern-split}(2)(f) for $e$, applied to the average over $T'$ and then to
the average over $S'$, with $\card{D'}=\card D$.
\end{proof}
\subsection{From whole blocks to independent coordinates}\label{sec:subsets-interp}

Let $D$ and $E$ be finite sets and $F$ a submodular function on the subsets of $D\times E$. This
subsection compares two averages of $F$ at the same parameter $s$: the average
$\bern s{D\times E}F$ over sets that contain each element of $D\times E$ independently, and the
average $\bern sE[T\mapsto F(D\times T)]$ over unions of whole blocks $D\times\{y\}$. For $0\le s\le1$ the first is
at least the second (\cref{lem:interp}), and \cref{prop:block-sum} bounds the difference from below
by a sum over the blocks of averages of the excess and the jump of the next definition. In
\cref{sec:variance} this bound is applied to configuration ranks of Kronecker products, and in
\cref{sec:profile} to entropies of outputs.

\begin{definition}\label{def:jump-defect}
Let $D$ be a finite set and $E$ a set. For a finite $Y\subseteq E$ put $\Blk Y=D\times Y$, so that
$\Blk{\{y\}}=D\times\{y\}$ is the \emph{block} of $y\in E$. Let $F$ be a real function on the finite
subsets of $D\times E$ and $s\in\R$. For $y\in E$ and a finite $X\subseteq D\times E$, the
\emph{jump} and the \emph{excess} at $y$ are
\begin{align*}
\jmp y(X)&=F\bigl(X\cup\Blk{\{y\}}\bigr)-F(X),\\
\dfc y(X)&=\bern sD\bigl[Z\mapsto F\bigl(X\cup(Z\times\{y\})\bigr)\bigr]-s\,F\bigl(X\cup\Blk{\{y\}}\bigr)-(1-s)\,F(X).
\end{align*}
The excess depends on $F$ and $s$, and the jump on $F$; both are suppressed in the notation.
\end{definition}

Thus $\dfc y(X)$ compares the average of $F$ after adding a random part of the block of $y$,
each element taken with probability $s$, with the average after adding the whole block with
probability $s$ and nothing otherwise.

\begin{lemma}\label{lem:one-block}
In the setting of \cref{def:jump-defect} let $F$ be submodular, $0\le s\le1$ and $y\in E$.
\begin{enumerate}
\item $\dfc y(X)\ge0$ for every finite $X\subseteq D\times E$.
\item If $X_-\subseteq X\subseteq X_+$ are finite subsets of $D\times E$ and
$X_+\cap\Blk{\{y\}}=\varnothing$, then
$\dfc y(X_-)-\jmp y(X_-)+\jmp y(X_+)\le\dfc y(X)$.
\item Let $\Omega$ be a set and $U\subseteq\Omega$ finite.
\begin{enumerate}
\item If $g$ is a submodular real function on the finite subsets of $\Omega$ with $g(\varnothing)=0$,
then $s\,g(U)\le\bern sUg$.
\item If $q$ is a submodular real function on the finite subsets of $\Omega$ with $q(S)\ge0$ for
$S\subseteq U$ and $q(\varnothing)=q(U)=0$, then $s(1-s)\,q(\{i\})\le\bern sUq$ for every $i\in U$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(3)(a) We use induction on $U$; for $U=\varnothing$ both sides vanish. Let $u\in\Omega\setminus U$. For $Y\subseteq U$,
\cref{lem:submod-diff}(1) with $Y\subseteq U$ and the set $\{u\}$, which is disjoint from $U$, gives
$g(Y)+\bigl(g(U+u)-g(U)\bigr)\le g(Y+u)$. Averaging over $Y\subseteq U$ by \cref{lem:bern-split}(1)(c), (f) and (h), $\bern sUg+\bigl(g(U+u)-g(U)\bigr)\le\bern sU[Y\mapsto g(Y+u)]$. By
\cref{lem:bern-split}(1)(g), this inequality multiplied by $s\ge0$ and the induction hypothesis,
\[
\bern s{U+u}g\ge s\bigl(\bern sUg+g(U+u)-g(U)\bigr)+(1-s)\bern sUg
=\bern sUg+s\bigl(g(U+u)-g(U)\bigr)\ge s\,g(U+u).
\]
(b) By \cref{lem:bern-split}(1)(g) with $D=U-i$ and $x=i$,
$\bern sUq=s\,\bern s{U-i}[S\mapsto q(S+i)]+(1-s)\,\bern s{U-i}q$, and the second average is
nonnegative. The function $g(S)=q(S+i)-q(\{i\})$ on the finite subsets of $\Omega-i$ is submodular with
$g(\varnothing)=0$, so (a) gives $\bern s{U-i}g\ge s\,g(U-i)=-s\,q(\{i\})$, that is,
$\bern s{U-i}[S\mapsto q(S+i)]\ge(1-s)\,q(\{i\})$. Multiply by $s\ge0$.

(1) Let $g(Z)=F(X\cup(Z\times\{y\}))-F(X)$ for $Z\subseteq D$. Since
$(X\cup(A\times\{y\}))\cap(X\cup(B\times\{y\}))=X\cup((A\cap B)\times\{y\})$ and
$(X\cup(A\times\{y\}))\cup(X\cup(B\times\{y\}))=X\cup((A\cup B)\times\{y\})$, the submodularity of $F$
gives that of $g$, and $g(\varnothing)=0$. By \cref{lem:bern-split}(1)(c) and (h),
$\dfc y(X)=\bern sDg-s\,g(D)$, which is nonnegative by (3)(a) with $U=D$.

(2) Since $X\subseteq X_+$, also $X\cap\Blk{\{y\}}=\varnothing$. Let $Z\subseteq D$. The set
$(D\setminus Z)\times\{y\}$ is disjoint from $X\cup(Z\times\{y\})$, which contains $X_-\cup(Z\times\{y\})$,
and $W\cup(Z\times\{y\})\cup((D\setminus Z)\times\{y\})=W\cup\Blk{\{y\}}$ for every $W$. So
\cref{lem:submod-diff}(1) gives
\[
F(X\cup\Blk{\{y\}})-F(X_-\cup\Blk{\{y\}})\le F(X\cup(Z\times\{y\}))-F(X_-\cup(Z\times\{y\})).
\]
Averaging over $Z$ by \cref{lem:bern-split}(1)(c), (f) and (h),
\[
F(X\cup\Blk{\{y\}})-F(X_-\cup\Blk{\{y\}})\le\bern sD\bigl[Z\mapsto F(X\cup(Z\times\{y\}))\bigr]
-\bern sD\bigl[Z\mapsto F(X_-\cup(Z\times\{y\}))\bigr].
\]
By \cref{lem:submod-diff}(1) with the set $\Blk{\{y\}}$, which is disjoint from $X_+$, applied to
$X\subseteq X_+$ and to $X_-\subseteq X_+$, we have $\jmp y(X_+)\le\jmp y(X)$ and
$\jmp y(X_+)\le\jmp y(X_-)$. By \cref{def:jump-defect} and the averaged inequality above,
\[
\dfc y(X)-\dfc y(X_-)\ge(1-s)\bigl(F(X\cup\Blk{\{y\}})-F(X_-\cup\Blk{\{y\}})\bigr)-(1-s)\bigl(F(X)-F(X_-)\bigr)
=(1-s)\bigl(\jmp y(X)-\jmp y(X_-)\bigr).
\]
Finally
$(1-s)(\jmp y(X)-\jmp y(X_-))\ge(1-s)(\jmp y(X_+)-\jmp y(X_-))\ge\jmp y(X_+)-\jmp y(X_-)$, where the
first inequality uses $1-s\ge0$ and $\jmp y(X)\ge\jmp y(X_+)$, and the second uses $s\ge0$ and
$\jmp y(X_+)-\jmp y(X_-)\le0$.
\end{proof}

The comparison of the two averages runs through a family of intermediate averages, in which the
blocks of a set $P\subseteq E$ are sampled coordinate by coordinate and the other blocks as wholes.

\begin{definition}\label{def:interp}
Let $D$ and $E$ be finite sets, $F$ a real function on the subsets of $D\times E$ and $s\in\R$, and
let $\Blk\cdot$ be as in \cref{def:jump-defect}. For $P\subseteq E$, $S\subseteq D\times E$ and
$T\subseteq E$ put $\sigma_P(S,T)=\bigl(S\cap\Blk P\bigr)\cup\Blk{T\setminus P}$ and
\[
M(P)=\bern s{D\times E}\Bigl[S\mapsto\bern sE\bigl[T\mapsto F(\sigma_P(S,T))\bigr]\Bigr].
\]
\end{definition}

\begin{lemma}\label{lem:interp}
In the setting of \cref{def:interp}:
\begin{enumerate}
\item $M(\varnothing)=\bern sE[T\mapsto F(\Blk T)]$ and $M(E)=\bern s{D\times E}F$.
\item If $y\in E\setminus P$, then
\[
M(P+y)-M(P)=\bern s{D\times E}\Bigl[S\mapsto\bern sE\Bigl[T\mapsto
\dfc y\bigl((S\cap\Blk P)\cup\Blk{T\setminus(P+y)}\bigr)\Bigr]\Bigr],
\]
with the excess $\dfc y$ of $F$ at the parameter $s$.
\item If $F$ is submodular, $0\le s\le1$ and $P\subseteq P'\subseteq E$, then $M(P)\le M(P')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) We have $\sigma_\varnothing(S,T)=\Blk T$, so the inner average does not depend on $S$ and the
outer average of the constant is the constant by \cref{lem:bern-split}(1)(h). Likewise
$\sigma_E(S,T)=S$, since $\Blk E=D\times E$ and $T\setminus E=\varnothing$.

(2) Write $B_y=\Blk{\{y\}}$ and $\Phi(S,T)=(S\cap\Blk P)\cup\Blk{T\setminus(P+y)}$ for the set in
the excess. Since $y\notin P$, the following identities hold for all $S,U\subseteq D\times E$ and
$T\subseteq E$:
\begin{enumerate}[label=(\roman*)]
\item $\Phi(S,T+y)=\Phi(S,T)=\Phi(S,T-y)$;
\item $\Phi\bigl((S\setminus B_y)\cup(U\cap B_y),T\bigr)=\Phi(S,T)$ and
$\bigl((S\setminus B_y)\cup(U\cap B_y)\bigr)\cap B_y=U\cap B_y$;
\item $\sigma_{P+y}(S,T)=\Phi(S,T)\cup(S\cap B_y)$ and $\sigma_P(S,T)=\Phi(S,T)\cup\Blk{T\cap\{y\}}$.
\end{enumerate}
Each is checked elementwise: a pair $(i,b)$ lies in $\Phi(S,T)$ if and only if either $b\in P$ and
$(i,b)\in S$, or $b\in T$ and $b\notin P+y$, so membership in $\Phi(S,T)$ does not depend on whether
$y\in T$ nor on the part of $S$ in $B_y$.

First, by (iii) and \cref{lem:bern-split}(1)(e),
$M(P+y)=\bern sE\bigl[T\mapsto\bern s{D\times E}[S\mapsto F(\Phi(S,T)\cup(S\cap B_y))]\bigr]$. For fixed
$T$, \cref{lem:bern-split}(2)(j) with $B=B_y$ and (ii) give
\[
\bern s{D\times E}\bigl[S\mapsto F(\Phi(S,T)\cup(S\cap B_y))\bigr]
=\bern s{D\times E}\Bigl[S\mapsto\bern s{D\times E}\bigl[U\mapsto F(\Phi(S,T)\cup(U\cap B_y))\bigr]\Bigr].
\]
By \cref{lem:bern-split}(2)(b) the inner average is $\bern s{B_y}[V\mapsto F(\Phi(S,T)\cup V)]$, and
since $B_y$ is the image of $D$ under the injective map $i\mapsto(i,y)$, by \cref{lem:bern-split}(2)(e)
it equals $\bern sD[Z\mapsto F(\Phi(S,T)\cup(Z\times\{y\}))]$. Exchanging the averages back,
\[
M(P+y)=\bern s{D\times E}\Bigl[S\mapsto\bern sE\Bigl[T\mapsto\bern sD\bigl[Z\mapsto
F(\Phi(S,T)\cup(Z\times\{y\}))\bigr]\Bigr]\Bigr].
\]
Second, by (iii), for fixed $S$ the inner average in $M(P)$ is the average over $T$ of
$F(\Phi(S,T)\cup\Blk{T\cap\{y\}})$. Splitting it at $y$ by \cref{lem:bern-split}(2)(h), and using
$(T+y)\cap\{y\}=\{y\}$, $(T-y)\cap\{y\}=\varnothing$ and (i),
\[
M(P)=\bern s{D\times E}\Bigl[S\mapsto\bern sE\bigl[T\mapsto s\,F(\Phi(S,T)\cup B_y)+(1-s)\,F(\Phi(S,T))\bigr]\Bigr].
\]
Subtracting the two expressions by \cref{lem:bern-split}(1)(c), the integrand is
$\dfc y(\Phi(S,T))$ by \cref{def:jump-defect}.

(3) It suffices to show $M(P)\le M(P\cup Q)$ for every $Q\subseteq E$ and to take $Q=P'$. We use
induction on $Q$. Let $z\notin Q$. If $z\in P\cup Q$, then $P\cup(Q+z)=P\cup Q$. Otherwise, by (2),
$M((P\cup Q)+z)-M(P\cup Q)$ is an average at $s$ of values of the excess $\dfc z$, which are
nonnegative by \cref{lem:one-block}(1), and the average is nonnegative by \cref{lem:bern-split}(1)(f).
\end{proof}

The next proposition estimates all blocks at once through a random marking of blocks. For a set
$L\subseteq E$ of marked blocks, the interpolation of \cref{lem:interp} from $M(\varnothing)$ to
$M(L)$ adds the marked blocks one at a time, and by \cref{lem:interp}(2) its increment at a marked
block $y$ is an average of excesses $\dfc y(X)$ at sets $X$ that contain parts of the other marked
blocks and, as wholes, the unmarked blocks of a random set $T\subseteq E$. Each such excess is at
least the value that \cref{lem:one-block}(2) gives at the smallest of these sets, the unmarked
blocks of $T$ taken whole, corrected by the jumps there and at the largest, which contains in
addition all other marked blocks whole. This lower bound, $T_y(L)$ in the proof, depends only on
$L$ and $y$. When each block is marked independently with probability $\delta$ and the bound is
averaged over $L$, the unmarked blocks of $T$ form a sample of $E-y$ at $(1-\delta)s$, and together
with the other marked blocks a sample at $(1-\delta)s+\delta$ (\cref{lem:bern-split}(4)(b) and (c));
these are the two averages in the proposition. Since the increments add up to at most
$M(E)-M(\varnothing)$, their sum over the marked blocks is bounded by the difference of the two
averages of $F$.

\begin{proposition}\label{prop:block-sum}
Let $D$ and $E$ be finite sets, $F$ a submodular real function on the subsets of $D\times E$,
$0\le s\le1$ and $0\le\delta\le1$, and let $\jmp y$ and $\dfc y$ be the jump and the excess of $F$ at
the parameter $s$. Then
\[
\delta\sum_{y\in E}\Bigl(\bern{(1-\delta)s}{E-y}\bigl[U\mapsto\dfc y(\Blk U)-\jmp y(\Blk U)\bigr]
+\bern{(1-\delta)s+\delta}{E-y}\bigl[U\mapsto\jmp y(\Blk U)\bigr]\Bigr)
\le\bern s{D\times E}F-\bern sE\bigl[T\mapsto F(\Blk T)\bigr].
\]
\end{proposition}

\begin{proof}
Let $M$ be as in \cref{def:interp}. For $L\subseteq E$ and $y\in E$ put
\[
T_y(L)=\bern s{E\setminus L}\bigl[U\mapsto\dfc y(\Blk U)-\jmp y(\Blk U)+\jmp y\bigl(\Blk{U\cup(L-y)}\bigr)\bigr].
\]

Step 1: if $y\notin P$ and $P+y\subseteq L$, then $T_y(L)\le M(P+y)-M(P)$. Since $T\cap(E\setminus
L)=T\setminus L$, \cref{lem:bern-split}(2)(b) gives
$T_y(L)=\bern sE[T\mapsto\dfc y(\Blk{T\setminus L})-\jmp y(\Blk{T\setminus L})+\jmp
y(\Blk{(T\setminus L)\cup(L-y)})]$, which we also read, by \cref{lem:bern-split}(1)(h), as an average
over $S\subseteq D\times E$ of this average over $T$. By \cref{lem:interp}(2), $M(P+y)-M(P)$ is the
average of $\dfc y(\Phi(S,T))$ with $\Phi(S,T)=(S\cap\Blk P)\cup\Blk{T\setminus(P+y)}$, and by
\cref{lem:bern-split}(1)(f) it suffices to compare the integrands with \cref{lem:one-block}(2) for
$X_-=\Blk{T\setminus L}$, $X=\Phi(S,T)$ and $X_+=\Blk{(T\setminus L)\cup(L-y)}$. Its hypotheses hold:
$T\setminus L\subseteq T\setminus(P+y)$ because $P+y\subseteq L$, so $X_-\subseteq X$; a pair $(i,b)\in
S\cap\Blk P$ has $b\in P\subseteq L-y$, and a pair $(i,b)\in\Blk{T\setminus(P+y)}$ has $b\in T$,
$b\ne y$, hence $b\in L-y$ or $b\in T\setminus L$, so $X\subseteq X_+$; and $y\notin T\setminus L$ since
$y\in L$, and $y\notin L-y$, so $X_+\cap\Blk{\{y\}}=\varnothing$.

Step 2: if $P\subseteq L$, then $\sum_{y\in P}T_y(L)\le M(P)-M(\varnothing)$. This follows from Step 1 by
induction on $P$, adding one element $y\notin P$ at a time.

Step 3: for every $L\subseteq E$, Step 2 with $P=L$, \cref{lem:interp}(3) and \cref{lem:interp}(1)
give
\[
\sum_{y\in L}T_y(L)\le M(L)-M(\varnothing)\le M(E)-M(\varnothing)
=\bern s{D\times E}F-\bern sE\bigl[T\mapsto F(\Blk T)\bigr].
\]

Step 4: for every $y\in E$,
\[
\bern\delta E\bigl[L\mapsto\ind{y\in L}\,T_y(L)\bigr]
=\delta\Bigl(\bern{(1-\delta)s}{E-y}\bigl[U\mapsto\dfc y(\Blk U)-\jmp y(\Blk U)\bigr]
+\bern{(1-\delta)s+\delta}{E-y}\bigl[U\mapsto\jmp y(\Blk U)\bigr]\Bigr).
\]
By \cref{lem:bern-split}(2)(i) the left side is $\delta\,\bern\delta{E-y}[L'\mapsto T_y(L'+y)]$. For
$L'\subseteq E-y$ we have $E\setminus(L'+y)=(E-y)\setminus L'$ and $(L'+y)-y=L'$, so by
\cref{lem:bern-split}(1)(c)
\[
T_y(L'+y)=\bern s{(E-y)\setminus L'}\bigl[U\mapsto\dfc y(\Blk U)-\jmp y(\Blk U)\bigr]
+\bern s{(E-y)\setminus L'}\bigl[U\mapsto\jmp y(\Blk{U\cup L'})\bigr].
\]
Averaging over $L'$ at $\delta$ on $E-y$, \cref{lem:bern-split}(4)(b) turns the first term into the first
average on the right and \cref{lem:bern-split}(4)(c), applied to $V\mapsto\jmp y(\Blk V)$, turns the second
into the second.

Step 5: by Step 4, \cref{lem:bern-split}(1)(c) and (d), the left side of the proposition is
$\bern\delta E\bigl[L\mapsto\sum_{y\in E}\ind{y\in L}T_y(L)\bigr]=\bern\delta E\bigl[L\mapsto\sum_{y\in
L}T_y(L)\bigr]$. By Step 3 and \cref{lem:bern-split}(1)(f) and (h), since $0\le\delta\le1$, this is at most
$\bern s{D\times E}F-\bern sE[T\mapsto F(\Blk T)]$.
\end{proof}

\subsection{Comparing discrete derivatives and a rounding lemma}\label{sec:variance-compare}

The second variance term is treated by comparing the discrete derivatives of two submodular
functions $g\le f$ that agree at the empty and at the full set: the integrated $L^1$ distance of
their derivatives is controlled by the integrated mean of $f-g$. The comparison is stated for
general set functions; \cref{sec:variance-square} applies it to a tensor square.

\begin{lemma}[One-sided comparison of discrete derivatives]\label{lem:one-sided}
Let $f$ and $g$ be submodular real functions on the finite subsets of a set $\Omega$ with
$g(S)\le f(S)$ for every finite $S\subseteq\Omega$.
\begin{enumerate}[label=(\alph*)]
\item For all finite $S,U\subseteq\Omega$,
\[
\sum_{x\in U\setminus S}\pos{\gr xg(S)-\gr xf(S)}\le f(S)-g(S)
+\sum_{x\in U\setminus S}\bigl(\gr xg(S)-\gr xg(S\cup U)\bigr).
\]
\item If $\Omega$ is finite, then for $0\le s\le1$ and $0\le\delta\le1$,
\begin{multline*}
\delta(1-s)\sum_{x\in\Omega}\Bern s\bigl[S\mapsto\pos{\gr xg(S)-\gr xf(S)}\bigr]\\
\le\Bern s(f-g)+\delta(1-s)\sum_{x\in\Omega}\Bigl(\Bern s\gr xg-\Bern{\delta+(1-\delta)s}\gr xg\Bigr).
\end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:submod-diff}(2) each $\gr xg$ is decreasing, so $\gr xg(S)-\gr xg(S\cup U)\ge0$ for
every $x$. We first show that for every $P\subseteq U\setminus S$,
\[
\sum_{x\in P}\bigl(\gr xg(S\cup U)-\gr xf(S)\bigr)\le(g-f)(S\cup P)-(g-f)(S),
\]
where the summand is $(\gr xg(S)-\gr xf(S))-(\gr xg(S)-\gr xg(S\cup U))$. For $P=\varnothing$ both
sides vanish. Let $x\in U\setminus S$, $x\notin P$, with $P\subseteq U\setminus S$. Then
$x\notin S\cup P$, so $\gr xg(S\cup P)=g(S\cup P+x)-g(S\cup P)$ and likewise for $f$. By
\cref{lem:submod-diff}(2), $\gr xg(S\cup U)\le\gr xg(S\cup P)$ as $S\cup P\subseteq S\cup U$, and
$\gr xf(S\cup P)\le\gr xf(S)$. Hence
\[
\gr xg(S\cup U)-\gr xf(S)\le\gr xg(S\cup P)-\gr xf(S\cup P)
=(g-f)(S\cup P+x)-(g-f)(S\cup P),
\]
and adding this to the inequality for $P$ gives the inequality for $P+x$. Now let $P$ be the set of
$x\in U\setminus S$ with $\gr xg(S)-\gr xf(S)>0$. The left side of (a) equals
$\sum_{x\in P}(\gr xg(S)-\gr xf(S))$, and $(g-f)(S\cup P)\le0$. The inequality for this $P$ gives
\[
\sum_{x\in P}\bigl(\gr xg(S)-\gr xf(S)\bigr)\le f(S)-g(S)+\sum_{x\in P}\bigl(\gr xg(S)-\gr xg(S\cup U)\bigr),
\]
and the last sum is at most the sum over $U\setminus S$, since its terms are nonnegative.

(b) Average (a) over $S$ sampled at $s$ and $U$ sampled at $\delta$ on $\Omega$; the averages are
order preserving (\cref{lem:bern-split}(1)(f)). Write each sum over $U\setminus S$ as the sum over all
$x\in\Omega$ of the term times $\ind{x\in U}\ind{x\notin S}$. Let $\psi(S,U)$ be a function that is
unchanged when $x$ is erased from $S$ and unchanged when $x$ is erased from $U$. By
\cref{lem:bern-split}(2)(d), the average over $U$ of $\ind{x\in U}\psi(S,U)$ is $\delta$ times the
average of $\psi(S,U)$, and then the average over $S$ of $\ind{x\notin S}$ times a function unchanged
by erasing $x$ from $S$ is $(1-s)$ times its average; thus
\[
\Bern s\Bigl[S\mapsto\Bern\delta\bigl[U\mapsto\ind{x\in U\setminus S}\psi(S,U)\bigr]\Bigr]
=\delta(1-s)\,\Bern s\Bigl[S\mapsto\Bern\delta\bigl[U\mapsto\psi(S,U)\bigr]\Bigr].
\]
The term $\pos{\gr xg(S)-\gr xf(S)}$ and the term $\gr xg(S)-\gr xg(S\cup U)$ have this invariance,
since a discrete derivative at $x$ ignores the membership of $x$, and the sets $(S-x)\cup U$ and
$S\cup(U-x)$ differ from $S\cup U$ at most in $x$. The left side of (a) therefore averages to the
left side of (b). On the right, $f(S)-g(S)$ does not depend on $U$, and the average of
$\gr xg(S\cup U)$ over independent $S$ and $U$ at $s$ and $\delta$ is
$\Bern{s+\delta-s\delta}\gr xg$ by \cref{lem:bern-split}(4)(a), with $s+\delta-s\delta=\delta+(1-\delta)s$.
\end{proof}

\begin{proposition}[Integrated comparison of discrete derivatives]\label{prop:int-compare}
Let $\Omega$ be a finite nonempty set with $n=\card\Omega$, and let $f$ and $g$ be real functions on
the subsets of $\Omega$ such that $f$ is submodular and increasing, $g$ is submodular, $g(S)\le f(S)$
for every $S$, and $0\le\gr xg(S)\le1$ for all $x\in\Omega$ and $S\subseteq\Omega$. Let $0<\eta<1$
and $0<\delta\le1-\eta$. Then
\begin{multline*}
\int_0^1\frac1n\sum_{x\in\Omega}\Bern s\bigl[S\mapsto\abs{\gr xf(S)-\gr xg(S)}\bigr]\,ds\\
\le\frac{(f(\Omega)-g(\Omega))-(f(\varnothing)-g(\varnothing))}n+2\eta+2\delta
+\frac2{\delta\eta}\int_0^1\frac{\Bern s(f-g)}n\,ds .
\end{multline*}
\end{proposition}

\begin{proof}
Since $f$ is increasing, $\gr xf(S)\ge0$. Put
\[
P(s)=\frac1n\sum_{x}\Bern s\bigl[S\mapsto\pos{\gr xg(S)-\gr xf(S)}\bigr],\quad
a(s)=\frac{\Bern s(f-g)}n,\quad
b(u)=\frac1n\sum_x\Bern u\gr xg .
\]
These functions are continuous (\cref{lem:bern-split}(5)(c)). For $s,u\in[0,1]$, $a(s)\ge0$,
$0\le b(u)\le1$ and $P(s)\le1$, the last because $\pos{\gr xg-\gr xf}\le1$ by $\gr xg\le1$ and
$\gr xf\ge0$; all three use that averages at parameters in $[0,1]$ are order preserving and
preserve constants (\cref{lem:bern-split}(1)(f) and (h)).

Step 1, a pointwise bound. Let $0\le s\le1-\eta$. Dividing \cref{lem:one-sided}(b) by $n$ gives
$\delta(1-s)P(s)\le a(s)+\delta(1-s)\bigl(b(s)-b(\delta+(1-\delta)s)\bigr)$. If
$P(s)-(b(s)-b(\delta+(1-\delta)s))\le0$, then this quantity is at most $a(s)/(\delta\eta)$ since
$a(s)\ge0$. Otherwise, as $\delta\eta\le\delta(1-s)$,
$\delta\eta\bigl(P(s)-b(s)+b(\delta+(1-\delta)s)\bigr)\le a(s)$. In both cases
\[
P(s)\le\frac{a(s)}{\delta\eta}+b(s)-b\bigl(\delta+(1-\delta)s\bigr)\qquad(0\le s\le1-\eta).
\]

Step 2, the integral of $P$. Integrate this bound over $[0,1-\eta]$. The substitution
$u=\delta+(1-\delta)s$ gives
$\int_0^{1-\eta}b(\delta+(1-\delta)s)\,ds=(1-\delta)^{-1}\int_\delta^{c}b(u)\,du$ with
$c=(1-\delta)(1-\eta)+\delta$, and $1-\eta\le c\le1$. As $b\ge0$ on $[0,1]$ and $(1-\delta)^{-1}\ge1$,
this is at least $\int_\delta^{1-\eta}b$. Hence
$\int_0^{1-\eta}b(s)\,ds-\int_0^{1-\eta}b(\delta+(1-\delta)s)\,ds\le\int_0^\delta b\le\delta$, using
$b\le1$. Moreover $\int_0^{1-\eta}a\le\int_0^1a$ as $a\ge0$, and $\int_{1-\eta}^1P\le\eta$ as $P\le1$.
Together,
\[
\int_0^1P(s)\,ds\le\eta+\delta+\frac1{\delta\eta}\int_0^1a(s)\,ds .
\]

Step 3, conclusion. For real $v$ and $w$, $\abs{v-w}=(v-w)+2\pos{w-v}$. With $v=\gr xf(S)$,
$w=\gr xg(S)$ and $\gr xf-\gr xg=\gr x(f-g)$,
\[
\frac1n\sum_x\Bern s\bigl[S\mapsto\abs{\gr xf(S)-\gr xg(S)}\bigr]
=\frac1n\sum_x\Bern s\gr x(f-g)+2P(s).
\]
By \cref{lem:bern-split}(5)(d), the integral over $[0,1]$ of $\sum_x\Bern s\gr x(f-g)$ is
$\Bern1(f-g)-\Bern0(f-g)=(f(\Omega)-g(\Omega))-(f(\varnothing)-g(\varnothing))$, using the endpoint
values of \cref{lem:bern-split}(1)(h). Adding twice the bound for $\int_0^1P$ gives the claim.
\end{proof}

The following rounding lemma compares the area under a decreasing function with values in $[0,1]$
with a minimum. It is applied to the mean gains of the rank and entropy profiles.

\begin{lemma}[Rounding]\label{lem:rounding}
Let $b\colon\R\to\R$ be continuous on $[0,1]$, with $b(u')\le b(u)$ for $0\le u\le u'\le1$ and
$0\le b(u)\le1$ for $u\in[0,1]$, and let $0\le s\le1$. Then
\[
\Bigl\lvert\int_0^sb(u)\,du-\min\Bigl(s,\int_0^1b(u)\,du\Bigr)\Bigr\rvert
\le\int_0^1b(u)\bigl(1-b(u)\bigr)\,du .
\]
\end{lemma}

\begin{proof}
Put $c=\int_0^1b$ and $\Lambda=\int_0^1b(1-b)$. As $0\le b\le1$ on $[0,1]$, $\int_0^sb\le s$ and
$\int_0^sb\le c$, so the left side is
$\min(s,c)-\int_0^sb=\min\bigl(\int_0^s(1-b),\int_s^1b\bigr)$. Let $\beta=b(s)\in[0,1]$. Since $b$ is
decreasing, $b\ge\beta$ on $[0,s]$ and $1-b\ge1-\beta$ on $[s,1]$, so
$\beta\int_0^s(1-b)\le\int_0^sb(1-b)$ and $(1-\beta)\int_s^1b\le\int_s^1b(1-b)$. The minimum of two
numbers is at most their combination with the weights $\beta$ and $1-\beta$, and adding the two
inequalities bounds this combination by $\Lambda$.
\end{proof}

\section{Entropy polarization}\label{sec:entropy}

This section proves \cref{thm:outputs}. \Cref{sec:entropy-setfn} fixes the entropy of
finite observations and shows that the output entropy $\fQ C$ of a unit $C$ is a polymatroid whose
discrete derivatives are conditional entropies. \Cref{sec:entropy-blocks} compares output entropies
of a product with those of its factors: on whole blocks the entropy multiplies by the order of the
first factor, and on the tensor square of a triangular matrix it dominates the sum over rows.
\Cref{sec:entropy-column} bounds the excess $\dfc y$ of \cref{def:jump-defect} on a partially
sampled column from below, with an explicit entropy gain for sums over $\Fp$ that is proved in
\cref{app:gain}. These three estimates are the inputs of \cref{sec:profile}.

\subsection{Conditional entropy as a set function}\label{sec:entropy-setfn}

Throughout, $\Omega$ and all sets of values are finite.

\begin{definition}\label{def:entropy}
Let $P$ be a real function on $\Omega$. It is a \emph{law}, or a \emph{probability}, if
$P(\omega)\ge0$ for every $\omega$ and $\sum_{\omega\in\Omega}P(\omega)=1$. For a map $U$ from
$\Omega$ to a finite set $\mathcal A$, the \emph{law of $U$} is
$\lw PU(a)=\sum_{\omega\in\Omega,\ U(\omega)=a}P(\omega)$. With $\nml(t)=-t\log t$, so that
$\nml(0)=0$, the \emph{entropy} of $U$ in natural units and in base $b\in\R$ are
\[
\Lnat_P(U)=\sum_{a\in\mathcal A}\nml\bigl(\lw PU(a)\bigr),\qquad
\Hb b(U)=\frac{\Lnat_P(U)}{\log b},
\]
and for a further map $V$ from $\Omega$ to a finite set the \emph{conditional entropy} in base $b$
is $\Hb b(U\mid V)=\Hb b((U,V))-\Hb b(V)$, where $(U,V)$ is the map
$\omega\mapsto(U(\omega),V(\omega))$. The law $P$ is omitted from the notation when it is fixed, and
$\Hb b(U_1,\dots,U_r)$ is the entropy of the tuple.
\end{definition}

\begin{definition}\label{def:setentropy}
For a finite set $J$, a finite set $\mathcal B$ and real functions $\nu_j$ on $\mathcal B$, $j\in J$,
the \emph{product} $\bigotimes_{j\in J}\nu_j$ is the function $\omega\mapsto\prod_{j\in J}\nu_j(\omega_j)$
on $\mathcal B^J$; when all $\nu_j$ equal $\nu$ we write $\nu^{\otimes J}$. For a real function $P$ on
$\Omega$, a map $T$ from $\Omega$ to the families $(T_i)_{i\in\iota}$ indexed by a set $\iota$ with
values in a finite set, and a finite $A\subseteq\iota$, the \emph{set entropy} of $A$ is
$\Lnat_P(T_A)=\Lnat_P\bigl(\omega\mapsto(T(\omega)_i)_{i\in A}\bigr)$.
\end{definition}

\begin{definition}\label{def:condlaw}
Let $\mathcal U$ and $\mathcal D$ be finite sets and $\lambda$ a real function on
$\mathcal U\times\mathcal D$. For $e\in\mathcal D$ and $u\in\mathcal U$ put
\[
r(e)=\sum_{u\in\mathcal U}\lambda(u,e),\qquad m_e(u)=\frac{\lambda(u,e)}{r(e)}.
\]
When $r(e)=0$, $m_e$ is the zero function, by the convention $x/0=0$, and it enters the conditional
entropy of a law (\cref{prop:source-polymatroid}(2)(e)) only with weight zero. For a real function $m$
on a finite set $\mathcal A$ we write $\Lnat(m)=\sum_{a\in\mathcal A}\nml(m(a))$.
\end{definition}

\begin{definition}\label{def:source}
Let $p$ be a prime, $\Ycal$ a finite set, $\mu$ a real function on $\Fp\times\Ycal$, $\iota$ a finite
set and $C$ a matrix on $\iota$ over $\Fp$. On $\Omega=(\Fp\times\Ycal)^\iota$ let $P=\mu^{\otimes\iota}$,
and write $\omega_x=(X_x,Y_x)$, $\Xv=(X_x)_{x\in\iota}$ and $\Yv=(Y_x)_{x\in\iota}$. Let $T(\omega)$ be
the family on the disjoint union $\iota\sqcup\iota$ of two copies of $\iota$ with values in
$\Fp\sqcup\Ycal$ that takes the value $(C\Xv)_x$ at $x$ in the first copy and $Y_x$ at $x$ in the
second. For $S\subseteq\iota$, the \emph{side entropy} $\side C(S)$ is the set entropy of the union
of $S$ in the first copy with the whole second copy, that is, the entropy in natural units of the
observation of $(C\Xv)_x$ for $x\in S$ together with all of $\Yv$, and the \emph{output entropy} is
\[
\fQ C(S)=\frac{\side C(S)-\side C(\varnothing)}{\log p}.
\]
The \emph{source entropy} of $\mu$ is $H(\mu)=(\Lnat_\mu(\omega)-\Lnat_\mu(Y))/\log p$, where
$\Lnat_\mu(\omega)$ is the entropy of the identity map of $\Fp\times\Ycal$ and $Y$ the second
coordinate.
\end{definition}

\begin{definition}\label{def:outputmeans}
Let $p$ be a prime, $\Ycal$ a finite set, $\mu$ a real function on $\Fp\times\Ycal$, $A$ a
$d\times d$ matrix over $\Fp$, $k\in\N$ and $N=d^k$. On $\Omega=(\Fp\times\Ycal)^{\nset N}$ let
$P=\mu^{\otimes\nset N}$, write $\Xv$ and $\Yv$ as in \cref{def:source}, and let $Z=\Bk k\Xv$ for the
matrix $\Bk k=A^{\otimes k}$ of \cref{def:kronpow}. For $S\subseteq\nset N$ let $Z_S=(Z_x)_{x\in S}$.
For $s\in\R$ the \emph{mean output entropy} and the \emph{mean conditional output entropy} are
\begin{align*}
\Mk k(s)&=\frac1N\sum_{S\subseteq\nset N}\bw s(S)\,\Hb p\bigl(Z_S\mid\Yv\bigr),\\
\bk k(s)&=\frac1N\sum_{S\subseteq\nset N}\bw s(S)\sum_{x\in\nset N}
\Hb p\bigl(Z_x\mid Z_{S-x},\Yv\bigr),
\end{align*}
with the conditional entropies under $P$ and the weights $\bw s(S)$ of \cref{def:bern}. The inner
sum in $\bk k(s)$ runs over all $x\in\nset N$, also over $x\notin S$. The functions $\Mk k$ and
$\bk k$ depend on $p$, $A$ and $\mu$, which are fixed when they are used.
\end{definition}

\begin{definition}\label{def:polymatroid}
Let $\kappa$ be a finite set with $n=\card\kappa$ and $H\in\R$. A real function $f$ on the subsets
of $\kappa$ is a \emph{polymatroid with value $H$} if it is submodular and increasing,
$f(\varnothing)=0$, $f(\kappa)=nH$, and $\gr xf(S)\le1$ for all $x\in\kappa$ and $S\subseteq\kappa$.
For a real function $f$ on the subsets of $\kappa$ and $s\in\R$ put $g(x,S)=\gr xf(S)$ and, with
the average $\avg\cdot s$ of \cref{def:gains} on $D=\kappa$,
\[
\Mf f(s)=\frac{\Bern sf}{n},\quad \bfm f(s)=\avg gs,\quad
\Tf f(s)=\avg{g^2(1-g)}s,\quad \Vf f(s)=\avg{g^2}s-\bfm f(s)^2 .
\]
For a family of real functions $f_k$ on the sets of words of length $k$ over $\nset d$, $k\in\N$,
we write $\Ient k=\int_0^1\Mf{f_k}(s)\,ds$ and $\Jent k=\int_0^1\bfm{f_k}(s)(1-\bfm{f_k}(s))\,ds$.
\end{definition}

The next proposition collects the properties of entropy used below and identifies $\fQ C$ and its
discrete derivatives with conditional entropies. Part (1) holds for every real function $P$ unless
a hypothesis on $P$ is stated; for its conditional form, part (2) uses $r(e)$ and $m_e$ of
\cref{def:condlaw}.

\begin{proposition}\label{prop:source-polymatroid}
\begin{enumerate}
\item Let $P$ be a real function on $\Omega$ and let $U\colon\Omega\to\mathcal A$,
$V\colon\Omega\to\mathcal B$ and $T\colon\Omega\to\mathcal C$ be maps to finite sets.
\begin{enumerate}
\item $\Lnat_P(U)=\sum_{\omega\in\Omega}P(\omega)\bigl(-\log\lw PU(U(\omega))\bigr)$.
\item If $U(\omega)=U(\omega')\iff V(\omega)=V(\omega')$ for all $\omega,\omega'\in\Omega$, then
$\Lnat_P(U)=\Lnat_P(V)$. If $\varphi\colon\mathcal A\to\mathcal A'$ is injective, then
$\Lnat_P(\varphi\circ U)=\Lnat_P(U)$. If $e\colon\Omega'\to\Omega$ is a bijection, then
$\Lnat_{P\circ e}(U\circ e)=\Lnat_P(U)$.
\item For $\varphi\colon\mathcal A\to\mathcal A'$ and $c\in\mathcal A'$,
$\lw P{\varphi\circ U}(c)=\sum_{a\in\mathcal A,\ \varphi(a)=c}\lw PU(a)$. If $Q$ is a real function on
$\mathcal A$ with $\lw PU(a)=Q(a)$ for every $a$, then $\Lnat_P(\varphi\circ U)=\Lnat_Q(\varphi)$.
\item If $P\ge0$ and $V(\omega)=V(\omega')$ implies $U(\omega)=U(\omega')$ for all $\omega,\omega'$,
then $\Lnat_P(U)\le\Lnat_P(V)$.
\item Let $P$ be a law. Then $\Lnat_P(U)\ge0$, the entropy of a constant map is $0$, and
$\Lnat_P(U)\le\log\card{\mathcal A}$ if $\mathcal A$ is nonempty. If $q$ is a real function on
$\mathcal A$ with $q\ge0$, $\sum_{a\in\mathcal A}q(a)\le1$ and $q(U(\omega))>0$ whenever
$P(\omega)>0$, then $\Lnat_P(U)\le\sum_{\omega\in\Omega}P(\omega)\bigl(-\log q(U(\omega))\bigr)$.
\item If $P$ is a law, then $\Lnat_P(U,V,T)+\Lnat_P(T)\le\Lnat_P(U,T)+\Lnat_P(V,T)$.
\item Let $T$ be a map from $\Omega$ to the families $(T_i)_{i\in\iota}$ indexed by a set $\iota$ with
values in a finite set. If $P\ge0$ and $A\subseteq A'$ are finite subsets of $\iota$, then
$\Lnat_P(T_A)\le\Lnat_P(T_{A'})$. If $P$ is a law, then for all finite $A,A'\subseteq\iota$
\[
\Lnat_P(T_{A\cup A'})+\Lnat_P(T_{A\cap A'})\le\Lnat_P(T_A)+\Lnat_P(T_{A'}),\qquad
\Lnat_P(T_{A\cup A'})\le\Lnat_P(T_A)+\Lnat_P(T_{A'}).
\]
\end{enumerate}
\item Let $J$ and $\mathcal B$ be finite sets and $\nu=(\nu_j)_{j\in J}$ real functions on $\mathcal B$.
\begin{enumerate}
\item Let $P_1$ and $P_2$ be laws on $\Omega_1$ and $\Omega_2$ and $f$, $g$ maps from $\Omega_1$ and
$\Omega_2$ to finite sets. Under the law $(\omega_1,\omega_2)\mapsto P_1(\omega_1)P_2(\omega_2)$,
the entropy of $(\omega_1,\omega_2)\mapsto(f(\omega_1),g(\omega_2))$ is $\Lnat_{P_1}(f)+\Lnat_{P_2}(g)$.
\item For maps $g_j\colon\mathcal B\to\mathcal A$, $j\in J$, the map
$G(\omega)=(g_j(\omega_j))_{j\in J}$ has under $\bigotimes_j\nu_j$ the law
$z\mapsto\prod_{j\in J}\lw{(\nu_j)}{g_j}(z_j)$. If every $\nu_j$ is a law, then $\bigotimes_j\nu_j$
is a law and $\Lnat_{\bigotimes_j\nu_j}(G)=\sum_{j\in J}\Lnat_{\nu_j}(g_j)$.
\item Let every $\nu_j$ be a law and $a\in J$. For maps $f$ on $\mathcal B$ and $g$ on the families
$(\omega_j)_{j\ne a}$, both to finite sets, the entropy under $\bigotimes_{j\in J}\nu_j$ of
$\omega\mapsto(f(\omega_a),g((\omega_j)_{j\ne a}))$ is
$\Lnat_{\nu_a}(f)+\Lnat_{\bigotimes_{j\ne a}\nu_j}(g)$.
\item Let $P\ge0$ and let $U$ and $V$ be maps from $\Omega$ to finite sets $\mathcal A$ and
$\mathcal B$. Then
\[
\Lnat_P(U,V)-\Lnat_P(V)=\sum_{b\in\mathcal B}\lw PV(b)\sum_{a\in\mathcal A}
\nml\Bigl(\frac{\lw P{(U,V)}(a,b)}{\lw PV(b)}\Bigr).
\]
\item Let $\lambda$ be a law on $\mathcal U\times\mathcal D$ and $\Phi\colon\mathcal U^J\to\mathcal T$ a
map to a finite set. Under $\lambda^{\otimes J}$ on $(\mathcal U\times\mathcal D)^J$ write
$\omega_j=(u_j,\delta_j)$, $u=(u_j)_j$ and $\delta=(\delta_j)_j$. Then
\[
\Lnat_{\lambda^{\otimes J}}(\Phi(u),\delta)-\Lnat_{\lambda^{\otimes J}}(\delta)
=\sum_{\delta\in\mathcal D^J}\Bigl(\prod_{j\in J}r(\delta_j)\Bigr)
\Lnat_{\bigotimes_{j\in J}m_{\delta_j}}(\Phi).
\]
\end{enumerate}
\item Let $p$ be a prime, $\Ycal$ and $\iota$ finite sets, $\mu$ a real function on $\Fp\times\Ycal$
and $C$ a matrix on $\iota$ over $\Fp$, with the notation of \cref{def:source} and the law $P$
there.
\begin{enumerate}
\item For every $S\subseteq\iota$, $\fQ C(S)=\Hb p\bigl((C\Xv)_S\mid\Yv\bigr)$, and for every
$S\subseteq\iota$ and $x\in\iota$,
$\gr x\fQ C(S)=\Hb p\bigl((C\Xv)_x\mid(C\Xv)_{S-x},\Yv\bigr)$.
\item If $\mu$ is a law, then $\side C(\varnothing)=\card\iota\,\Lnat_\mu(Y)$, where $Y$ is the second
coordinate on $\Fp\times\Ycal$. If moreover $C$ is a unit, then
$\side C(\iota)=\card\iota\,\Lnat_\mu(\omega)$, the entropy of the identity map of $\Fp\times\Ycal$.
\item If $\mu$ is a law and $C$ is a unit, then $\fQ C$ is a polymatroid with value $H(\mu)$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) and (2) are the standard properties of Shannon entropy and of product laws (Gibbs' inequality,
data processing, the chain rule and independence), extended to real $P$ where no hypothesis is
stated; each is proved by a declaration listed for this proposition in \cref{app:lean}.

(3) (a) By \cref{def:entropy}, $\Hb p(U\mid V)=(\Lnat_P(U,V)-\Lnat_P(V))/\log p$. The pair
$((C\Xv)_S,\Yv)$ and the restriction of $T(\omega)$ to $S$ in the first copy and the whole second copy
have the same fibres, so by (1)(b) its entropy is $\side C(S)$, and $\Lnat_P(\Yv)=\side C(\varnothing)$.
In the same way the two entropies in the derivative identity are $\side C(S+x)$ and $\side C(S-x)$,
and their difference divided by $\log p$ is $\fQ C(S+x)-\fQ C(S-x)$.
(b) By (1)(b) and (2)(b), the observation of $\Yv$ has entropy $\card\iota\,\Lnat_\mu(Y)$. If $C$ is a
unit, $(C\Xv,\Yv)$ determines $\Xv=C^{-1}(C\Xv)$ and hence $\omega$, and (2)(b) gives
$\card\iota\,\Lnat_\mu(\omega)$.
(c) By (2)(b), $P$ is a law. For $S\subseteq\iota$ let $S^\sqcup$ be the union of $S$ in the first copy
with the whole second copy; then $S\mapsto S^\sqcup$ preserves unions, intersections and inclusion,
so (1)(g) gives that $\fQ C$ is submodular and increasing. Clearly $\fQ C(\varnothing)=0$, and by
(b), $\fQ C(\iota)=\card\iota(\Lnat_\mu(\omega)-\Lnat_\mu(Y))/\log p=\card\iota\,H(\mu)$. Finally
$(S+x)^\sqcup$ is the union of $(S-x)^\sqcup$ and the element $x$ of the first copy, whose set
entropy is at most $\log\card\Fp=\log p$ by (1)(d) and (e); the union bound of (1)(g) gives
$\gr x\fQ C(S)\le1$.
\end{proof}

\subsection{Whole blocks and triangular slices}\label{sec:entropy-blocks}

In this subsection the index set of a product is identified with a product set by a bijection
$e$. For $S'\subseteq\kappa$ and a finite set $\alpha$ we write $e(\alpha\times S')$ for the image of
$\alpha\times S'$; this is the block $\Blk{S'}$ of \cref{sec:subsets-interp} transported by $e$. The
first lemma says that observing whole blocks of a product $A\otimes Q$ with $A$ a unit is the same
as observing the corresponding outputs of $Q$ in $\card\alpha$ independent rows.

\begin{lemma}\label{lem:whole-blocks}
Let $p$ be a prime, $\Ycal$ a finite set and $\mu$ a real function on $\Fp\times\Ycal$, with the
side and output entropies of \cref{def:source}.
\begin{enumerate}
\item Let $\alpha$, $\kappa$ and $\iota$ be finite sets, $A$ a unit matrix on $\alpha$, $Q$ a matrix on
$\kappa$ and $C$ a matrix on $\iota$ over $\Fp$, and $e\colon\alpha\times\kappa\to\iota$ a bijection
with $C_{e(i),e(j)}=A_{i_1j_1}Q_{i_2j_2}$ for all $i=(i_1,i_2)$ and $j=(j_1,j_2)$ in
$\alpha\times\kappa$. If $\mu$ is a law, then for every $S'\subseteq\kappa$
\[
\side C\bigl(e(\alpha\times S')\bigr)=\card\alpha\,\side Q(S'),\qquad
\fQ C\bigl(e(\alpha\times S')\bigr)=\card\alpha\,\fQ Q(S').
\]
\item Let $C$ be a matrix on a finite set $\iota$ and $\sigma$ a permutation of $\iota$ with
$C_{\sigma(i),\sigma(j)}=C_{ij}$ for all $i,j\in\iota$. Then $\side C(\sigma(S))=\side C(S)$ for every
$S\subseteq\iota$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Regroup a configuration $\omega\in(\Fp\times\Ycal)^\iota$ into rows: the bijection
$\eta\mapsto\omega$, $\omega_{e(a,x)}=\eta_a(x)$, from $((\Fp\times\Ycal)^\kappa)^\alpha$ onto
$(\Fp\times\Ycal)^\iota$ carries $\bigotimes_{a\in\alpha}\mu^{\otimes\kappa}$ to $\mu^{\otimes\iota}$, since
both are the product of the values $\mu(\eta_a(x))$. Let $\Xv_b$ be the vector of first coordinates
of $\eta_b$ and $R_b=Q\Xv_b$. Writing $j=e(b,y)$ in the sum defining $(C\Xv)_{e(a,x)}$ and using the
hypothesis on $C$,
\[
(C\Xv)_{e(a,x)}=\sum_{b\in\alpha}A_{ab}\,(R_b)_x\qquad(a\in\alpha,\ x\in\kappa).
\]
By \cref{prop:source-polymatroid}(1)(b) for this bijection, $\side C(e(\alpha\times S'))$ is the entropy under
$\bigotimes_a\mu^{\otimes\kappa}$ of the observation of $(C\Xv)_{e(a,x)}$ for $a\in\alpha$ and $x\in S'$
together with all second coordinates. For fixed $x\in S'$ the observed values form the vector
$A\bigl((R_b)_x\bigr)_{b\in\alpha}$, which determines $((R_b)_x)_b$ because $A$ is a unit. Hence the
observation has the fibres of $\eta\mapsto(o(\eta_a))_{a\in\alpha}$, where $o(\eta_a)$ is the
observation of $((R_a)_x)_{x\in S'}$ and of the second coordinates of $\eta_a$, and
\cref{prop:source-polymatroid}(1)(b) and \cref{prop:source-polymatroid}(2)(b) give $\sum_{a\in\alpha}\side Q(S')$. The identity
for $\fQ C$ follows from those at $S'$ and at $S'=\varnothing$, since $e(\alpha\times\varnothing)=\varnothing$.

(2) The bijection $\omega\mapsto\omega\circ\sigma^{-1}$ of $(\Fp\times\Ycal)^\iota$ preserves
$\mu^{\otimes\iota}$. For $\omega'=\omega\circ\sigma^{-1}$ the reindexing $j\mapsto\sigma(j)$ and the
hypothesis give $(C\Xv')_{\sigma(x)}=(C\Xv)_x$, and the second coordinate of $\omega'$ at
$\sigma(x)$ is $Y_x$. Thus the observation defining $\side C(\sigma(S))$, evaluated at $\omega'$, has
the fibres of the observation defining $\side C(S)$ at $\omega$, and \cref{prop:source-polymatroid}(1)(b) applies.
\end{proof}

The second comparison concerns the tensor square of a matrix that becomes lower triangular after a
relabelling of its indices by an injective label $v$. The output entropy of the square on a set
$S$ of cells dominates the sum of the output entropies of the rows $S_i$ of $S$ (\cref{def:setfun}).

\begin{proposition}\label{prop:square-slices}
Let $p$ be a prime, $\Ycal$ a finite set and $\mu$ a law on $\Fp\times\Ycal$. Let $\kappa$ and
$\iota$ be finite sets, $Q$ a matrix on $\kappa$ over $\Fp$ and $v\colon\kappa\to\N$ an injective map
such that $Q_{ii}\ne0$ for every $i\in\kappa$ and $Q_{ij}\ne0$ implies $v(j)\le v(i)$. Let $C$ be a
matrix on $\iota$ and $e\colon\kappa\times\kappa\to\iota$ a bijection with
$C_{e(i),e(j)}=Q_{i_1j_1}Q_{i_2j_2}$ for all $i,j\in\kappa\times\kappa$. Then for every
$S\subseteq\kappa\times\kappa$
\[
\sum_{i\in\kappa}\bigl(\side Q(S_i)-\side Q(\varnothing)\bigr)\le\side C(e(S))-\side C(\varnothing).
\]
\end{proposition}

\begin{proof}
Regroup configurations into rows as in the proof of \cref{lem:whole-blocks}(1), now with
$\alpha=\kappa$: $\eta=(\eta_j)_{j\in\kappa}$ with $\eta_j\in(\Fp\times\Ycal)^\kappa$ has the law
$\bigotimes_{j\in\kappa}\mu^{\otimes\kappa}$, and with $R_j=Q\Xv_j$ the output at the cell $e(i,y)$ is
\[
Z(i,y)=\sum_{j\in\kappa}Q_{ij}\,(R_j)_y .
\]
For $t\subseteq\kappa$ let $S_{(t)}=\{z\in S:z_1\in t\}$ and let $O_t(\eta)$ be the observation of
$Z(z)$ for $z\in S_{(t)}$ together with all second coordinates of all rows. By \cref{prop:source-polymatroid}(1)(b)
for the regrouping bijection, $\side C(e(S_{(t)}))=\Lnat(O_t)$. In the same way, for a single row
under $\mu^{\otimes\kappa}$ with $R=Q\Xv$, $\side Q(T)$ is the entropy of the observation of
$(R_y)_{y\in T}$ and of the second coordinates, for every $T\subseteq\kappa$.

The main step is the following. Let $a\in\kappa$ and $t\subseteq\kappa$ with $v(x)<v(a)$ for every
$x\in t$. Then
\begin{equation}\label{eq:slice-step}
\side Q(S_a)-\side Q(\varnothing)\le\side C\bigl(e(S_{(t+a)})\bigr)-\side C\bigl(e(S_{(t)})\bigr).
\end{equation}
Let $W(\eta)=(\eta_j)_{v(j)<v(a)}$ be the observation of the entire rows of smaller label. Two
facts on $W$ are used. First, if $v(i)<v(a)$, then $Z(i,y)$ is determined by $W$ for every $y$,
because $Q_{ij}\ne0$ implies $v(j)\le v(i)<v(a)$. Second, every $j\ne a$ with $Q_{aj}\ne0$ has
$v(j)<v(a)$, by the hypothesis and injectivity of $v$; hence
$Z(a,y)=Q_{aa}(R_a)_y+\sum_{j\ne a}Q_{aj}(R_j)_y$ with the sum determined by $W$, and since
$Q_{aa}\ne0$, given $W$ the values $Z(a,y)$ and $(R_a)_y$ determine each other.

Let $U$ be the observation of $Z(a,y)$ for $y\in S_a$. Then $O_{t+a}$ and $(U,O_t)$ have the same
fibres, so the right side of \eqref{eq:slice-step} is $\Lnat(U,O_t)-\Lnat(O_t)$, which by
\cref{prop:source-polymatroid}(1)(f) is at least $\Lnat(U,W,O_t)-\Lnat(W,O_t)$. Since every element of $t$ has label
smaller than $v(a)$, the two facts show that $(U,W,O_t)$ has the fibres of the pair formed by the
observation $((R_a)_y)_{y\in S_a}$ with the second coordinates of $\eta_a$, and the observation $W'$
of $W$ with the second coordinates of the rows $j\ne a$; and that $(W,O_t)$ has the fibres of the
pair formed by the second coordinates of $\eta_a$ and $W'$. The first component of each pair is a
function of $\eta_a$ and the second a function of $(\eta_j)_{j\ne a}$, so \cref{prop:source-polymatroid}(2)(c)
gives
\[
\Lnat(U,W,O_t)-\Lnat(W,O_t)=\bigl(\side Q(S_a)+\Lnat(W')\bigr)-\bigl(\side Q(\varnothing)+\Lnat(W')\bigr),
\]
by the description of $\side Q$ in a single row. This proves \eqref{eq:slice-step}.

Now prove by induction on $t$ that
$\sum_{i\in t}(\side Q(S_i)-\side Q(\varnothing))\le\side C(e(S_{(t)}))-\side C(\varnothing)$ for every
$t\subseteq\kappa$, adding at each step an element $a$ of maximal label. For $t=\varnothing$ both
sides vanish because $S_{(\varnothing)}=\varnothing$. If $a\notin t$ has $v(a)\ge v(x)$ for $x\in t$,
then $v(x)<v(a)$ by injectivity, and \eqref{eq:slice-step} adds the term of $a$ on the left and
the increment from $S_{(t)}$ to $S_{(t+a)}$ on the right. For $t=\kappa$ we have $S_{(\kappa)}=S$,
which is the assertion.
\end{proof}

\subsection{A partially sampled column}\label{sec:entropy-column}

This subsection bounds the excess $\dfc y$ of \cref{def:jump-defect} for the output entropy of
$A\otimes Q$ on a column that is sampled inside a block of whole columns. Given the whole columns,
the partially sampled column behaves like the outputs of $A$ applied to $d$ independent symbols,
each with the conditional law of one row; for such outputs \cref{prop:indep-inputs} in
\cref{app:gain} gives an explicit gain when $A$ is triangular with a nonzero entry off the diagonal.
For a set $S$ of columns and a further column
$y\notin S$ of $Q$, its derivative $g=\gr y\fQ Q(S)$ lies in $[0,1]$ by
\cref{prop:source-polymatroid}(3)(c), and the excess at the block of the whole columns $S$ is bounded
below by a multiple of $g^2(1-g)$, the integrand of $\Tf{\fQ Q}$ in \cref{def:polymatroid}.

For two independent copies of a pair $(X,Y)$ with $X$ in $\Zm q$, $q$ prime, Guruswami and Velingker
\cite[Theorem~1]{GuruswamiVelingker2014} prove that the normalised conditional entropy of $X_1+X_2$
given $(Y_1,Y_2)$ exceeds $\Hb q(X\mid Y)$ by at least $\alpha(q)\Hb q(X\mid Y)(1-\Hb q(X\mid Y))$ for a
constant $\alpha(q)>0$.

\begin{proposition}\label{prop:cond-gain}
Let $p$ be a prime, $\Ycal$ a finite set and $\mu$ a law on $\Fp\times\Ycal$, with the side and
output entropies of \cref{def:source}. Let $d\in\N$ and let $A$ be a $d\times d$ unit matrix over
$\Fp$ with $A_{ij}=0$ for $i<j$ and $A_{ii}\ne0$ for every $i$, and let $l_0,j_0\in\nset d$ with
$j_0\ne l_0$ and $A_{l_0j_0}\ne0$. Let $\kappa$ and $\iota$ be finite sets, $Q$ a unit matrix on
$\kappa$, $C$ a matrix on $\iota$ over $\Fp$, and $e\colon\nset d\times\kappa\to\iota$ a bijection with
$C_{e(i),e(j)}=A_{i_1j_1}Q_{i_2j_2}$ for all $i,j\in\nset d\times\kappa$. For $T\subseteq\nset d\times\kappa$
put $F(T)=\fQ C(e(T))$, and let $\dfc y$ be the excess of \cref{def:jump-defect} for $F$ at the
parameter $s$, that is,
\[
\dfc y(X)=\bern s{\nset d}\bigl[B\mapsto F(X\cup(B\times\{y\}))\bigr]-s\,F\bigl(X\cup(\nset d\times\{y\})\bigr)-(1-s)F(X).
\]
If $0\le s\le1$, $y\in\kappa$, $S\subseteq\kappa$, $y\notin S$ and $g=\gr y\fQ Q(S)$, then
\[
\frac{(\log p)^2}{64p^5}\,s(1-s)\,g^2(1-g)\le\dfc y(\nset d\times S).
\]
\end{proposition}

\begin{proof}
We begin with the law of one row. On $(\Fp\times\Ycal)^\kappa$ under $\mu^{\otimes\kappa}$ let $R=Q\Xv$ and
consider the pair $(R_y,\varepsilon)$ with $\varepsilon=((R_x)_{x\in S},\Yv)$, a value in
$\Fp\times\mathcal D$, $\mathcal D=\Fp^S\times\Ycal^\kappa$. Let $\lambda$ be its law, a law on
$\Fp\times\mathcal D$, and let $r$ and $m_\varepsilon$ be as in \cref{def:condlaw} with
$\mathcal U=\Fp$; thus $\sum_\varepsilon r(\varepsilon)=1$, $m_\varepsilon$ is a law when
$r(\varepsilon)>0$, and $0\le m_\varepsilon\le1$ always. The pair $(R_y,\varepsilon)$ has the fibres
of the observation defining $\side Q(S+y)$, and $\varepsilon$ those of the observation defining
$\side Q(S)$; by \cref{prop:source-polymatroid}(1)(b), (c) these side entropies are the entropies under $\lambda$ of the
identity map and of the second coordinate. Since $y\notin S$, $\gr y\fQ Q(S)=(\side Q(S+y)-\side Q(S))/\log p$,
and \cref{prop:source-polymatroid}(2)(d) gives
\begin{equation}\label{eq:gain-row}
g\log p=\sum_{\varepsilon\in\mathcal D}r(\varepsilon)\,\Lnat(m_\varepsilon).
\end{equation}

Next we write the excess as a mean over rows. For $\delta\in\mathcal D^{\nset d}$ let $\Psi_\delta(B)$ be the
function $R$ of \cref{prop:indep-inputs} for the family $(m_{\delta_j})_{j\in\nset d}$ and the
matrix $A$. Regroup a configuration on $\iota$ into rows $\eta_j\in(\Fp\times\Ycal)^\kappa$,
$j\in\nset d$, as in the proof of \cref{lem:whole-blocks}(1), and let $R_j=Q\Xv_j$. For
$B\subseteq\nset d$, the observation defining $\side C(e(\nset d\times S\cup B\times\{y\}))$ consists
of the values $(A((R_j)_x)_j)_a$ for $a\in\nset d$ and $x\in S$, of $(A((R_j)_y)_j)_a$ for $a\in B$, and
of all second coordinates. Because $A$ is a unit, the first group determines $((R_j)_x)_j$ for each
$x\in S$; so the observation has the fibres of $(((Au)_a)_{a\in B},\delta)$, where
$(u_j,\delta_j)=((R_j)_y,\varepsilon_j)$ is the pair of row $j$. By \cref{prop:source-polymatroid}(2)(b) the
family of these pairs has the law $\lambda^{\otimes\nset d}$, and \cref{prop:source-polymatroid}(1)(c) gives
\[
\side C\bigl(e(\nset d\times S\cup B\times\{y\})\bigr)=\Lnat_{\lambda^{\otimes\nset d}}\bigl(((Au)_a)_{a\in B},\delta\bigr).
\]
For $B=\varnothing$ the right side is $\Lnat_{\lambda^{\otimes\nset d}}(\delta)$, and
\cref{prop:source-polymatroid}(2)(e) with $\Phi(u)=((Au)_a)_{a\in B}$ yields
\[
F(\nset d\times S\cup B\times\{y\})=F(\nset d\times S)+\varphi(B),\qquad
\varphi(B)=\frac1{\log p}\sum_{\delta\in\mathcal D^{\nset d}}\Bigl(\prod_jr(\delta_j)\Bigr)\Psi_\delta(B).
\]
Inserting this into the definition of $\dfc y$ and using linearity and constants
(\cref{lem:bern-split}(1)), $\dfc y(\nset d\times S)=\Bern s\varphi-s\,\varphi(\nset d)$, so
\begin{equation}\label{eq:gain-excess}
\log p\cdot\dfc y(\nset d\times S)=\sum_{\delta}\Bigl(\prod_jr(\delta_j)\Bigr)
\bigl(\Bern s\Psi_\delta-s\,\Psi_\delta(\nset d)\bigr).
\end{equation}

It remains to bound the right side of \eqref{eq:gain-excess} from below. For every
$\varepsilon\in\mathcal D$ choose $a_0(\varepsilon)\in\Fp$ with $m_\varepsilon(u)\le m_\varepsilon(a_0(\varepsilon))$ for all $u$,
and put
\[
\Xi=\sum_{\varepsilon}r(\varepsilon)\bigl(1-m_\varepsilon(a_0(\varepsilon))\bigr),\qquad
\Theta=\sum_{\varepsilon}r(\varepsilon)\sqrt{1-m_\varepsilon(a_0(\varepsilon))}.
\]
Let $\delta\in\mathcal D^{\nset d}$. If $r(\delta_j)>0$ for every $j$, all $m_{\delta_j}$ are laws, and
\cref{prop:indep-inputs}(1) with $M=m_{\delta_{j_0}}(a_0(\delta_{j_0}))\le1$, followed by
\cref{prop:indep-inputs}(3) and $s(1-s)\ge0$, gives
\[
\frac{s(1-s)}{16p^3}\bigl(1-m_{\delta_{j_0}}(a_0(\delta_{j_0}))\bigr)\bigl(\log p-\Lnat(m_{\delta_{l_0}})\bigr)
\le\Bern s\Psi_\delta-s\,\Psi_\delta(\nset d).
\]
Multiply by $\prod_jr(\delta_j)\ge0$; if $r(\delta_j)=0$ for some $j$, both sides of the product
inequality vanish. Sum over $\delta$. For weights $w$ on $\mathcal D$ with $\sum_\varepsilon w(\varepsilon)=1$,
$j_0\ne l_0$ and real functions $f_1,f_2$ on $\mathcal D$, the sum over $\delta\in\mathcal D^{\nset d}$
factorises as
\[
\sum_\delta\Bigl(\prod_jw(\delta_j)\Bigr)f_1(\delta_{j_0})f_2(\delta_{l_0})
=\Bigl(\sum_\varepsilon w(\varepsilon)f_1(\varepsilon)\Bigr)\Bigl(\sum_\varepsilon w(\varepsilon)f_2(\varepsilon)\Bigr),
\]
since the product of sums over the coordinates $j\ne j_0,l_0$ equals one. With $w=r$ the left side of
the summed inequality becomes $s(1-s)(16p^3)^{-1}\,\Xi\sum_\varepsilon r(\varepsilon)(\log p-\Lnat(m_\varepsilon))$,
and by \eqref{eq:gain-row} and $\sum r=1$ the last sum is $(1-g)\log p$. With
\eqref{eq:gain-excess} we obtain
\begin{equation}\label{eq:gain-main}
\frac{s(1-s)}{16p^3}\,\Xi\,(1-g)\log p\le\log p\cdot\dfc y(\nset d\times S).
\end{equation}

Next we bound $\Xi$ from below. For $r(\varepsilon)>0$, \cref{prop:prime-gain}(2) gives
$\Lnat(m_\varepsilon)\le2p\sqrt{1-m_\varepsilon(a_0(\varepsilon))}$, and terms with $r(\varepsilon)=0$ vanish, so
\eqref{eq:gain-row} gives $g\log p\le2p\,\Theta$. The Cauchy--Schwarz inequality with the factors
$\sqrt{r(\varepsilon)}$ and $\sqrt{r(\varepsilon)}\sqrt{1-m_\varepsilon(a_0(\varepsilon))}$ and $\sum r=1$ gives
$\Theta^2\le\Xi$. By \cref{prop:source-polymatroid}(3)(c), $0\le g\le1$, so
$0\le g\log p/(2p)\le\Theta$ and $\Xi\ge\Theta^2\ge g^2(\log p)^2/(4p^2)$. Finally, as $s(1-s)\ge0$,
$1-g\ge0$ and $\log p>0$,
\[
\frac{(\log p)^2}{64p^5}\,s(1-s)\,g^2(1-g)\log p
=\frac{s(1-s)}{16p^3}(1-g)\log p\cdot\frac{g^2(\log p)^2}{4p^2}
\le\frac{s(1-s)}{16p^3}\,\Xi\,(1-g)\log p,
\]
and \eqref{eq:gain-main} divided by $\log p$ is the assertion.
\end{proof}

\subsection{Two integrated estimates for entropy}\label{sec:profile-integrated}\label{sec:profile}

By \cref{prop:source-polymatroid}(3) the output entropies of \cref{def:source} are polymatroids, and
for a polymatroid $f$ the integral of $\bfm f(1-\bfm f)$ is bounded, up to an arbitrarily small
error, by the integrals of $\Tf f$ and of $\Vf f$ (\cref{lem:mean-deriv}). This subsection bounds
the integral of $\Tf f$ by the gain of $f$ under a successor function on $\nset d\times\kappa$
(\cref{prop:successor}), and the integral of $\Vf f$ by the gain under a function on
$\kappa\times\kappa$ (\cref{prop:square}); both use only the subset calculus of
\cref{sec:subsets}. \Cref{sec:profile-proof} combines them along a family of polymatroids on words
and proves \cref{thm:outputs}; it ends with the erasure source, for which the entropies are ranks.

For a binary linear code of length $N$ on the binary erasure channel with erasure probability $b$,
Kudekar et al.\ \cite[Proposition~4]{KudekarRM2016} write the conditional entropy of a bit given the
outputs of the other bits as the sum of the weights $b^{\card T}(1-b)^{N-1-\card T}$ over the sets $T$ of
erased other bits that prevent the recovery of the bit, and the integral over $b\in[0,1]$
of the mean of these functions over the bits is the rate (the area theorem).

\begin{lemma}\label{lem:mean-deriv}
Let $\kappa$ be a finite set with $n=\card\kappa$, let $H\in\R$ and let $f$ be a real function on
the subsets of $\kappa$. Assertion (1) holds for every such $f$, and assertions (2) to (7) hold
whenever $f$ is a polymatroid with value $H$.
\begin{enumerate}
\item The functions $\Mf f$, $\bfm f$, $\Tf f$ and $\Vf f$ are continuous on $\R$, and $\Mf f$ has
the derivative $\bfm f(s)$ at every $s\in\R$.
\item $f(S)\ge0$ for every $S\subseteq\kappa$, and $\gr xf(S)\ge0$ for all $x\in\kappa$ and
$S\subseteq\kappa$.
\item Let $0\le s\le1$. Then $0\le\bfm f(s)\le1$, $0\le\Tf f(s)\le4/27$ and $\Mf f(s)\ge0$, and
$0\le\bern s\kappa\gr xf\le1$ for every $x\in\kappa$.
\item The function $\bfm f$ is decreasing on $[0,1]$.
\item $\Mf f(0)=0$, and $\Mf f(s)=\int_0^s\bfm f(u)\,du$ for every $s\in\R$.
\item If $\kappa$ is nonempty, then $\Mf f(1)=H$, $\int_0^1\bfm f(u)\,du=H$, $0\le H\le1$, and
$\Mf f(s)\le H$ for $0\le s\le1$.
\item If $\kappa$ is nonempty, $0\le s\le1$ and $\theta>0$, then
\[
\bfm f(s)\bigl(1-\bfm f(s)\bigr)\le\theta+\frac{\Tf f(s)}\theta+\Vf f(s).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout, $g(x,S)=\gr xf(S)$. (1) Each of the four functions is built from finitely many subset
averages, which are polynomials in $s$, and by \cref{lem:bern-split}(5)(b),
$\frac{d}{ds}\bern s\kappa f=\sum_{x\in\kappa}\bern s\kappa\gr xf$; division by $n$ gives the
derivative $\bfm f(s)$ of $\Mf f$.

(2) Since $S-x\subseteq S+x$ and $f$ is increasing, $g(x,S)\ge0$, and $f(S)\ge f(\varnothing)=0$.

(3) By (2) and $g\le1$, and since averages at parameters in $[0,1]$ are order preserving and
preserve constants (\cref{lem:bern-split}(1)), $0\le\bern s\kappa\gr xf\le1$; averaging over $x$
gives $0\le\bfm f(s)\le1$ (if $n=0$, then $\bfm f(s)=0$). For $0\le z\le1$,
$\tfrac4{27}-z^2(1-z)=\bigl(z-\tfrac23\bigr)^2\bigl(z+\tfrac13\bigr)\ge0$ and $z^2(1-z)\ge0$; applied
to $z=g(x,S)$ and averaged, this gives $0\le\Tf f(s)\le4/27$. Finally $\Mf f(s)\ge0$ as $f\ge0$.

(4) By \cref{lem:submod-diff}, each $g(x,\cdot)$ is decreasing under inclusion, so
$s\mapsto\bern s\kappa\gr xf$ is decreasing on $[0,1]$ by \cref{lem:bern-split}(4)(d).

(5) At the parameter $0$ the subset average is the value at the empty set, so
$\Mf f(0)=f(\varnothing)/n=0$, and (1) and the fundamental theorem of calculus give the integral.

(6) Let $n>0$. At the parameter $1$ the average is the value at $\kappa$, so $\Mf f(1)=f(\kappa)/n=H$,
and by (5), $\int_0^1\bfm f=H$. Hence $0\le H\le1$ by (3). For $0\le s\le1$, $f\le f(\kappa)=nH$
gives $\Mf f(s)\le H$.

(7) Let $n>0$. By linearity of subset averages,
\[
\bfm f(s)\bigl(1-\bfm f(s)\bigr)-\Vf f(s)
=\frac1n\sum_{x\in\kappa}\bern s\kappa\bigl[S\mapsto g(x,S)\bigl(1-g(x,S)\bigr)\bigr].
\]
For $0\le z\le1$ and $\theta>0$,
$\theta+z^2(1-z)/\theta-z(1-z)=\bigl((1-z)z(z-\theta)+\theta^2\bigr)/\theta\ge0$, since for $z\ge\theta$
the numerator is a sum of nonnegative terms, and for $z<\theta$ we have
$(1-z)z(\theta-z)\le z\theta\le\theta^2$. Applying this to $z=g(x,S)$ and averaging gives the claim.
\end{proof}

The first estimate compares $f$ with a submodular function $G$ on $\nset d\times\kappa$ whose values
on whole blocks $\nset d\times S$ are $d f(S)$. A lower bound for the excess of $G$ at partial
blocks in terms of the cubic $g^2(1-g)$ turns the gain $\Mf G-\Mf f$ into an upper bound for the
integral of $\Tf f$.

\begin{proposition}\label{prop:successor}
Let $\kappa$ be a finite set, $d\in\N$ with $d>0$, $f$ a real function on the subsets of $\kappa$
and $G$ a submodular real function on the subsets of $\nset d\times\kappa$ with
$G(\nset d\times S)=d\,f(S)$ for every $S\subseteq\kappa$. For $s\in\R$ let $\dfc y$ be the
excess of \cref{def:jump-defect} for $G$ at the parameter $s$, with $D=\nset d$ and $E=\kappa$.
\begin{enumerate}
\item For $0\le s\le1$, $\Mf f(s)\le\Mf G(s)$.
\item Let $c\in\R$ and suppose that for all $s\in[0,1]$, $y\in\kappa$ and $S\subseteq\kappa$ with
$y\notin S$, writing $g=\gr yf(S)$,
\begin{equation}\label{eq:succ-gain}
c\,s(1-s)^{d-1}g^2(1-g)\le\dfc y(\nset d\times S).
\end{equation}
Then for $0\le s\le1$ and $0\le\delta\le1$, with $u=(1-\delta)s$,
\[
\frac\delta d\,s(1-s)^{d-1}c\,\Tf f(u)-\delta\bigl(\bfm f(u)-\bfm f(u+\delta)\bigr)
\le\Mf G(s)-\Mf f(s).
\]
\item If in addition $f$ is a polymatroid with value $H\in\R$, $c>0$, $0<\eta\le1/2$ and
$0<\delta\le\eta/2$, then
\[
\int_0^1\Tf f(u)\,du\le\frac\eta2+\frac{d\,2^{d-1}}{c\,\eta^d}
\Biggl(\frac{\int_0^1(\Mf G(s)-\Mf f(s))\,ds}\delta+\delta\Biggr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $n=\card\kappa$. If $n=0$, all the normalised means vanish. In (1) and (2) both sides are
zero. In (3) the left side is zero and the right side is nonnegative. Henceforth $n>0$. The normalisation of $\Mf G$ is
$\card{\nset d\times\kappa}=dn$.

(1) By \cref{lem:interp}, applied to $G$ on $\nset d\times\kappa$ with the parameter $s$, the mean
of the interpolation at the empty set is at most its mean at $\kappa$, and the two endpoint values
are $\bern s\kappa[S\mapsto G(\nset d\times S)]=d\,\bern s\kappa f$ and $\Bern sG$. Dividing
$d\,\bern s\kappa f\le\Bern sG$ by $dn$ gives $\Mf f(s)\le\Mf G(s)$.

(2) Write $w=c\,s(1-s)^{d-1}$ and $v(y,S)=g(y,S)^2(1-g(y,S))$ with $g(y,S)=\gr yf(S)$. Let
$y\in\kappa$ and $S\subseteq\kappa-y$. Since $(\nset d\times S)\cup\Blk{\{y\}}=\nset d\times(S+y)$
and $S-y=S$, the jump of \cref{def:jump-defect} is
\[
\jmp y(\nset d\times S)=G(\nset d\times(S+y))-G(\nset d\times S)=d\,\gr yf(S).
\]
Hence \eqref{eq:succ-gain} gives
$(\dfc y-\jmp y)(\nset d\times S)\ge w\,v(y,S)-d\,\gr yf(S)$ for every $S\subseteq\kappa-y$. The
function $S\mapsto\gr yf(S)$ satisfies $\gr yf(S-y)=\gr yf(S)$, and so does $v(y,\cdot)$. By
\cref{lem:bern-split}(2)(d), the subset average on $\kappa-y$ of such a function equals its subset
average on $\kappa$ at the same parameter. Averaging at $u$ on $\kappa-y$, and averaging the
identity for the jump at $u+\delta$ on $\kappa-y$, we obtain
\begin{align*}
\bern u{\kappa-y}\bigl[S\mapsto(\dfc y-\jmp y)(\nset d\times S)\bigr]
+\bern{u+\delta}{\kappa-y}\bigl[S\mapsto\jmp y(\nset d\times S)\bigr]
\ge{}& w\,\bern u\kappa v(y,\cdot)-d\,\bern u\kappa\gr yf\\
&+d\,\bern{u+\delta}\kappa\gr yf ,
\end{align*}
where the first average uses $0\le u\le1$ and the order preservation of \cref{lem:bern-split}(1). Sum
over $y\in\kappa$ and multiply by $\delta\ge0$. The sums on the right are
$n\Tf f(u)$, $n\bfm f(u)$ and $n\bfm f(u+\delta)$. By \cref{prop:block-sum} and the endpoint values
of \cref{lem:interp}, the left side multiplied by $\delta$ is at most
\[
\Bern sG-\bern s\kappa\bigl[S\mapsto G(\nset d\times S)\bigr]=dn\,\Mf G(s)-dn\,\Mf f(s).
\]
Thus $\delta n\bigl(w\Tf f(u)-d\bfm f(u)+d\bfm f(u+\delta)\bigr)\le dn(\Mf G(s)-\Mf f(s))$, and
division by $dn>0$ gives the assertion, since $(\delta/d)\,d=\delta$.

(3) We have $\delta\le1/4<1$. All functions below are continuous by \cref{lem:mean-deriv}, so
all integrals exist. For $s\in[0,1]$, (2) with this $\delta$ gives
\[
\frac{\delta c}d\,s(1-s)^{d-1}\Tf f((1-\delta)s)
-\delta\bigl(\bfm f((1-\delta)s)-\bfm f((1-\delta)s+\delta)\bigr)\le\Mf G(s)-\Mf f(s).
\]
Integrate over $[0,1]$ and put
\[
\varepsilon=\int_0^1(\Mf G-\Mf f),\quad
J=\int_0^1s(1-s)^{d-1}\Tf f((1-\delta)s)\,ds,\quad
I_1=\int_0^{1-\delta}\bfm f,\quad I_2=\int_\delta^1\bfm f .
\]
By (1), $\varepsilon\ge0$. The substitutions $u=(1-\delta)s$ and $u=(1-\delta)s+\delta$ give
$\int_0^1\bfm f((1-\delta)s)\,ds=(1-\delta)^{-1}I_1$ and
$\int_0^1\bfm f((1-\delta)s+\delta)\,ds=(1-\delta)^{-1}I_2$, so the integrated inequality reads
\[
\frac{\delta c}dJ-\frac\delta{1-\delta}(I_1-I_2)\le\varepsilon .
\]
Splitting $I_1=\int_0^\delta\bfm f+\int_\delta^{1-\delta}\bfm f$ and
$I_2=\int_\delta^{1-\delta}\bfm f+\int_{1-\delta}^1\bfm f$, and using $0\le\bfm f\le1$ on $[0,1]$
(\cref{lem:mean-deriv}), we get $I_1-I_2\le\int_0^\delta\bfm f\le\delta$. Multiplying the integrated
inequality by $1-\delta>0$ and using $(1-\delta)\varepsilon\le\varepsilon$ and
$\delta(I_1-I_2)\le\delta^2$ gives $\frac{\delta c}d(1-\delta)J\le\varepsilon+\delta^2$, that is,
\begin{equation}\label{eq:succ-int}
(1-\delta)J\le\frac dc\Bigl(\frac\varepsilon\delta+\delta\Bigr).
\end{equation}
Let $a=\eta/(1-\delta)$ and $b=(1-\eta)/(1-\delta)$. Then $\eta\le a\le b\le1$, and
$b\le1-\eta/2$ because $1-\eta\le(1-\delta)(1-\eta/2)$ is equivalent to
$\delta(1-\eta/2)\le\eta/2$, which holds since $\delta\le\eta/2$. The substitution
$u=(1-\delta)s$ gives
\[
\int_\eta^{1-\eta}\Tf f(u)\,du=(1-\delta)\int_a^b\Tf f((1-\delta)s)\,ds .
\]
For $s\in[a,b]$ we have $s\ge\eta$ and $1-s\ge\eta/2$, hence
$s(1-s)^{d-1}\ge\eta(\eta/2)^{d-1}$, and $\Tf f((1-\delta)s)\ge0$ since $(1-\delta)s\in[0,1]$.
The integrand of $J$ is nonnegative on $[0,a]$ and on $[b,1]$ for the same reason, so
\[
\eta\Bigl(\frac\eta2\Bigr)^{d-1}\int_a^b\Tf f((1-\delta)s)\,ds
\le\int_a^bs(1-s)^{d-1}\Tf f((1-\delta)s)\,ds\le J .
\]
Multiplying by $1-\delta$, using \eqref{eq:succ-int} and $\eta(\eta/2)^{d-1}=\eta^d/2^{d-1}$ (here
$d\ge1$), we obtain
\[
\int_\eta^{1-\eta}\Tf f\le\frac{d\,2^{d-1}}{c\,\eta^d}\Bigl(\frac\varepsilon\delta+\delta\Bigr).
\]
Finally $0\le\Tf f\le4/27\le1/4$ on $[0,1]$ by \cref{lem:mean-deriv}, so
$\int_0^\eta\Tf f\le\eta/4$ and $\int_{1-\eta}^1\Tf f\le\eta/4$. Adding the three pieces of
$\int_0^1\Tf f$ gives the assertion.
\end{proof}

The second estimate compares $f$ with a function on $\kappa\times\kappa$ that is invariant under
the interchange of the two coordinates and dominates the sum of $f$ over the rows. For
$S\subseteq\kappa\times\kappa$ we write $S^\top=\{(y,i):(i,y)\in S\}$, and $S_i$, $S^y$ are the
row and the column of \cref{def:setfun}.

\begin{proposition}\label{prop:square}
Let $\kappa$ be a finite set, $H\in\R$, $f$ a polymatroid with value $H$ on the subsets of $\kappa$
and $G$ a real function on the subsets of $\kappa\times\kappa$ that is submodular and increasing and
satisfies $G(S^\top)=G(S)$ and $\sum_{i\in\kappa}f(S_i)\le G(S)$ for every
$S\subseteq\kappa\times\kappa$, $G(\kappa\times\kappa)=\card\kappa\,f(\kappa)$ and
$G(\varnothing)=0$. Then for $0<\eta<1$ and $0<\delta\le1-\eta$,
\[
\int_0^1\Vf f(u)\,du\le2\eta+2\delta+\frac2{\delta\eta}\int_0^1(\Mf G(s)-\Mf f(s))\,ds .
\]
\end{proposition}

\begin{proof}
Let $n=\card\kappa$. If $n=0$, then $\Vf f$, $\Mf G$ and $\Mf f$ vanish identically by division by
zero, and the assertion is $0\le2\eta+2\delta$. Let $n>0$, write $R(S)=\sum_{i\in\kappa}f(S_i)$
for $S\subseteq\kappa\times\kappa$, and $\gr x$ for the discrete derivative at
$x\in\kappa\times\kappa$.

Inserting or removing $(i,y)$ changes only the row at $i$, where it inserts or removes $y$, so
$\gr{(i,y)}R(S)=\gr yf(S_i)$. By \cref{lem:submod-diff}(4), (5), $R$ is submodular, as a sum of
compositions of the submodular $f$ with row slices, and $0\le\gr xR\le1$ for all $x$ and $S$ since
$f$ is a polymatroid. Together with the hypotheses on $G$ this allows us to apply
\cref{prop:int-compare} to the pair $G$, $R$ on the ground set $\kappa\times\kappa$ of size $n^2>0$.
Its boundary term vanishes: the rows of $\kappa\times\kappa$ are $\kappa$ and those of $\varnothing$
are empty, so
\[
\bigl(G(\kappa\times\kappa)-R(\kappa\times\kappa)\bigr)-\bigl(G(\varnothing)-R(\varnothing)\bigr)
=n f(\kappa)-nf(\kappa)-0+nf(\varnothing)=0 .
\]
By \cref{lem:bern-split}(3)(g), $\bern s{\kappa\times\kappa}R=\sum_{i\in\kappa}\bern s\kappa f
=n\,\bern s\kappa f$, hence $\bern s{\kappa\times\kappa}(G-R)/n^2=\Mf G(s)-\Mf f(s)$. Thus
\cref{prop:int-compare} gives
\begin{equation}\label{eq:sq-int}
\int_0^1\frac1{n^2}\sum_{(i,y)}\bern s{\kappa\times\kappa}
\bigl[S\mapsto\abs{\gr{(i,y)}G(S)-\gr yf(S_i)}\bigr]\,ds
\le2\eta+2\delta+\frac2{\delta\eta}\int_0^1(\Mf G-\Mf f).
\end{equation}
It remains to show that for $0\le s\le1$ the integrand on the left is at least $\Vf f(s)$; both are
continuous in $s$, so integration then gives the assertion. Fix $s\in[0,1]$ and write, for
$(i,y)\in\kappa\times\kappa$ and $S\subseteq\kappa\times\kappa$,
\[
X=\gr yf(S_i),\qquad Y=\gr if(S^y),\qquad Z=\gr{(i,y)}G(S),
\]
and $E$ for the subset average at $s$ on $\kappa\times\kappa$.

Interchange. For all $i,y$,
$E\abs{\gr{(i,y)}G(S)-\gr if(S^y)}=E\abs{\gr{(y,i)}G(S)-\gr if(S_y)}$. Indeed the map
$S\mapsto S^\top$ is induced by a bijection of $\kappa\times\kappa$, so by
\cref{lem:bern-split}(2)(f) the average of a function equals the average of its composition with this
map; and $\gr{(y,i)}G(S^\top)=\gr{(i,y)}G(S)$ because $G$ is invariant and the interchange commutes
with insertion and removal, while the row of $S^\top$ at $y$ is the column $S^y$. Summing over $i$
and $y$ and exchanging the names of the two summation variables,
\begin{equation}\label{eq:sq-swap}
\sum_{i,y}E\abs{Z-Y}=\sum_{i,y}E\abs{Z-X}.
\end{equation}

Pointwise bound. For $X,Y\in[0,1]$ and real $Z$,
$(X-Y)^2\le\abs{X-Y}\le\abs{Z-X}+\abs{Z-Y}$. Here $X,Y\in[0,1]$ since $f$ is a polymatroid, so
by order preservation of averages and \eqref{eq:sq-swap},
\begin{equation}\label{eq:sq-point}
\sum_{i,y}E(X-Y)^2\le\sum_{i,y}E\abs{Z-X}+\sum_{i,y}E\abs{Z-Y}=2\sum_{i,y}E\abs{Z-X}.
\end{equation}

Independence. Since $X$ does not change when $y$ is removed from $S_i$, and
$S_i-y$ is the row at $i$ of $S\cap(\{i\}\times(\kappa-y))$, $X$ depends only on
$S\cap(\{i\}\times(\kappa-y))$; likewise $Y$ depends only on $S\cap((\kappa-i)\times\{y\})$, whose
column at $y$ is $S^y-i$. The two sets $\{i\}\times(\kappa-y)$ and $(\kappa-i)\times\{y\}$ are
disjoint, so by \cref{lem:bern-split}(2)(c) the average of $XY$ factors, and by
\cref{lem:bern-split}(3)(f) each factor is the average on $\kappa$:
\[
E[XY]=\bern s\kappa\gr yf\cdot\bern s\kappa\gr if .
\]
In the same way $E X^2=\bern s\kappa(\gr yf)^2$ and $EY^2=\bern s\kappa(\gr if)^2$. With
$A_x=\bern s\kappa(\gr xf)^2$ and $B_x=\bern s\kappa\gr xf$ we obtain
\[
\sum_{i,y}E(X-Y)^2=\sum_{i,y}(A_y+A_i-2B_yB_i)
=2n\sum_xA_x-2\Bigl(\sum_xB_x\Bigr)^2
=2n^2\Bigl(\frac1n\sum_xA_x-\Bigl(\frac1n\sum_xB_x\Bigr)^2\Bigr)=2n^2\Vf f(s).
\]
With \eqref{eq:sq-point} this gives $\Vf f(s)\le n^{-2}\sum_{i,y}E\abs{Z-X}$, which is the
integrand in \eqref{eq:sq-int}.
\end{proof}

\subsection{The entropy profile}\label{sec:profile-proof}

We now apply the two estimates along a family of functions on words. For $T\subseteq\nset
d\times\nset d^{\nset k}$ we write $\consE(T)=\{\consE(a,x):(a,x)\in T\}$, and for
$S\subseteq\nset d^{\nset k}\times\nset d^{\nset k}$ we write $\appE(S)=\{\appE(x,y):(x,y)\in S\}$,
with the bijections of \cref{def:words}. For a real function $F$ on the subsets of a finite set
$\iota'$ and a bijection $e\colon\iota\to\iota'$ we write $F\circ e$ for $T\mapsto F(e(T))$. Since $e$
commutes with intersections, unions, insertion and removal, $F\circ e$ is submodular or increasing
if $F$ is, $\gr x(F\circ e)(S)=\gr{e(x)}F(e(S))$, and by the transport of subset averages along $e$
(\cref{lem:bern-split}(2)(f)), $\Mf{F\circ e}=\Mf F$ and $\bfm{F\circ e}=\bfm F$.

\begin{theorem}\label{prop:abstract-family}
Let $d\in\N$. For $H,c\in\R$, a family $(F_k)_{k\in\N}$, where $F_k$ is a real function on the
subsets of $\nset d^{\nset k}$, is a \emph{Kronecker family} with parameters $d$, $H$ and $c$ if for
every $k\in\N$:
\begin{enumerate}[label=(H\arabic*)]
\item $F_k$ is a polymatroid with value $H$;
\item $F_{k+1}(\consE(\nset d\times S))=d\,F_k(S)$ for every $S\subseteq\nset d^{\nset k}$;
\item for all $s\in[0,1]$, $y\in\nset d^{\nset k}$ and $S\subseteq\nset d^{\nset k}$ with $y\notin S$,
writing $g=\gr yF_k(S)$, $c\,s(1-s)^{d-1}g^2(1-g)\le\dfc y(\nset d\times S)$, where $\dfc y$ is the
excess at the parameter $s$, as in \cref{prop:successor}, of $F_{k+1}\circ\consE$ on the subsets of
$\nset d\times\nset d^{\nset k}$;
\item $F_{k+k}(\appE(S^\top))=F_{k+k}(\appE(S))$ for every
$S\subseteq\nset d^{\nset k}\times\nset d^{\nset k}$;
\item $\sum_{i\in\nset d^{\nset k}}F_k(S_i)\le F_{k+k}(\appE(S))$ for every
$S\subseteq\nset d^{\nset k}\times\nset d^{\nset k}$.
\end{enumerate}
For such a family, $\Ient k$ and $\Jent k$ are the integrals of \cref{def:polymatroid}.
\begin{enumerate}
\item Let $H,c\in\R$ and let $(F_k)$ be a Kronecker family with parameters $d$, $H$ and $c$.
\begin{enumerate}
\item If $d>0$, then $\Mf{F_k}(s)\le\Mf{F_{k+1}}(s)$ for every $k$ and $0\le s\le1$, the sequence
$(\Ient k)$ is increasing, $\Ient k\le H$ for every $k$, $\Ient k$ tends to $\sup_j\Ient j$, and
$\Ient{k+1}-\Ient k\to0$ and $\Ient{k+k}-\Ient k\to0$ as $k\to\infty$.
\item If $d>0$ and $c>0$, then for every $k$, $0<\eta\le1/2$ and $0<\delta\le\eta/2$,
\[
\int_0^1\Tf{F_k}\le\frac\eta2+\frac{d\,2^{d-1}}{c\,\eta^d}
\Bigl(\frac{\Ient{k+1}-\Ient k}\delta+\delta\Bigr).
\]
\item For every $k$, $0<\eta<1$ and $0<\delta\le1-\eta$,
$\int_0^1\Vf{F_k}\le2\eta+2\delta+\frac2{\delta\eta}\bigl(\Ient{k+k}-\Ient k\bigr)$.
\item For every $k$, $\Jent k\ge0$; if $d>0$, then for every $k$ and $\theta>0$,
$\Jent k\le\theta+\theta^{-1}\int_0^1\Tf{F_k}+\int_0^1\Vf{F_k}$.
\item If $d>0$ and $c>0$, then $\Jent k\to0$ as $k\to\infty$.
\end{enumerate}
\item
\begin{enumerate}
\item Let $b\colon\R\to\R$ be continuous, decreasing on $[0,1]$, with $0\le b(u)\le1$ for
$u\in[0,1]$, and let $0\le s\le1$ and $\varepsilon\ge0$. If $b(s)\le1-\varepsilon$, then
$\varepsilon\bigl(\int_0^1b-s\bigr)\le\int_0^1b(1-b)$. If $\varepsilon\le b(s)$, then
$\varepsilon\bigl(s-\int_0^1b\bigr)\le\int_0^1b(1-b)$.
\end{enumerate}
Let $H,c\in\R$ and let $(F_k)$ be a Kronecker family with parameters $d$, $H$ and $c$, where $d>0$.
\begin{enumerate}[resume]
\item For every $k$ and $0\le s\le1$, $\abs{\Mf{F_k}(s)-\min(s,H)}\le4\Jent k$.
\item If $c>0$, then for every $\varepsilon>0$ there is $k_0\in\N$ such that
$\abs{\Mf{F_k}(s)-\min(s,H)}\le\varepsilon$ for all $k\ge k_0$ and $0\le s\le1$.
\item If $c>0$ and $0\le s<H$, then $\bfm{F_k}(s)\to1$ as $k\to\infty$.
\item If $c>0$ and $H<s\le1$, then $\bfm{F_k}(s)\to0$ as $k\to\infty$.
\end{enumerate}
\item Let $p$ be a prime, $A$ a $d\times d$ matrix over $\Fp$ that is a unit, $\Ycal$ a finite set,
$\mu$ a probability on $\Fp\times\Ycal$, $H=\Hb p(X\mid Y)$ for the two coordinates $X$ and $Y$ under
$\mu$, and $\Lambda_k=\int_0^1\bk k(u)(1-\bk k(u))\,du$ for $k\in\N$, with $\bk k$ of
\cref{def:outputmeans}.
\begin{enumerate}
\item If $d>0$, then for every $k\in\N$, $\gamma>0$ and $0\le s\le1$: if $s\le H-\gamma$, then
$1-\bk k(s)\le\Lambda_k/\gamma$, and if $H+\gamma\le s$, then $\bk k(s)\le\Lambda_k/\gamma$.
\item If $A$ is not monomial and there are permutations $\sigma,\tau$ of $\nset d$ with
$A_{\sigma(i),\tau(j)}=0$ whenever $j<i$, then $\Lambda_k\to0$ as $k\to\infty$, and for all
$\gamma>0$ and $\varepsilon>0$ there is $k_0\in\N$ such that for all $k\ge k_0$ and $0\le s\le1$,
$1-\bk k(s)\le\varepsilon$ if $s\le H-\gamma$, and $\bk k(s)\le\varepsilon$ if $H+\gamma\le s$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (1) and (2)]
If $d>0$, the set $\nset d^{\nset k}$ is nonempty for every $k$.

(1)(a) The function $F_{k+1}\circ\consE$ is submodular and satisfies the block identity (H2), so
\cref{prop:successor}(1) gives $\Mf{F_k}(s)\le\Mf{F_{k+1}\circ\consE}(s)=\Mf{F_{k+1}}(s)$ for
$0\le s\le1$. Integrating gives $\Ient k\le\Ient{k+1}$, and $\Ient k\le H$ by
\cref{lem:mean-deriv}(6). An increasing real sequence bounded above tends to its supremum, and
$\Ient{k+1}$ and $\Ient{k+k}$ have the same limit.
(b) Apply \cref{prop:successor}(3) to $f=F_k$ and $G=F_{k+1}\circ\consE$; its hypothesis
\eqref{eq:succ-gain} is (H3), and the integral of $\Mf G-\Mf{F_k}$ is $\Ient{k+1}-\Ient k$.
(c) Apply \cref{prop:square} to $f=F_k$ and $G=F_{k+k}\circ\appE$, which is submodular and increasing,
invariant by (H4) and dominates the row sum by (H5). Since $\appE$ is a bijection, $G$ of the full set
is $\card{\nset d^{\nset k}}^2H=\card{\nset d^{\nset k}}F_k(\nset d^{\nset k})$, and
$G(\varnothing)=0$; the integral of $\Mf G-\Mf{F_k}$ is $\Ient{k+k}-\Ient k$.
(d) By \cref{lem:mean-deriv}(3) the integrand of $\Jent k$ is nonnegative on $[0,1]$, and if $d>0$,
\cref{lem:mean-deriv}(7) bounds it pointwise; integrate over $[0,1]$.
(e) Let $a>0$. Put $\theta=a/4$, $\eta=\min(a\theta/8,1/2)$, $C=d\,2^{d-1}/(c\,\eta^d)>0$,
$\delta=\min(\eta/2,a\theta/(8C))$ and $\eta_2=\min(a/16,1/2)$. By (d), (b) with $\eta,\delta$, and (c)
with $\eta_2$ and $\delta_2=\eta_2/2$ (note $\eta_2<1$ and $\eta_2/2\le1-\eta_2$),
\[
0\le\Jent k\le\theta+\frac1\theta\Bigl(\frac\eta2+C\Bigl(\frac{\Ient{k+1}-\Ient k}\delta+\delta\Bigr)\Bigr)
+3\eta_2+\frac4{\eta_2^2}\bigl(\Ient{k+k}-\Ient k\bigr).
\]
By (a) the right side tends to $\theta+(\eta/2+C\delta)/\theta+3\eta_2\le a/4+a/8+a/8+3a/16<a$, since
$\eta/2\le a\theta/16$ and $C\delta\le a\theta/8$. Hence $\Jent k<a$ for all large $k$.

(2)(a) Suppose $b(s)\le1-\varepsilon$. For $u\in[s,1]$, $b(u)\le1-\varepsilon$, so
$b(u)(1-b(u))\ge\varepsilon b(u)$; with $\int_0^sb\le s$ this gives
$\varepsilon(\int_0^1b-s)\le\varepsilon\int_s^1b\le\int_s^1b(1-b)\le\int_0^1b(1-b)$. Suppose
$\varepsilon\le b(s)$. For $u\in[0,s]$, $b(u)\ge\varepsilon$, so $b(u)(1-b(u))\ge\varepsilon(1-b(u))$;
with $\int_s^1b\ge0$ this gives
$\varepsilon(s-\int_0^1b)\le\varepsilon\int_0^s(1-b)\le\int_0^sb(1-b)\le\int_0^1b(1-b)$.
(b) By \cref{lem:mean-deriv}, $\bfm{F_k}$ is continuous, decreasing on $[0,1]$ with values in
$[0,1]$ there, $\int_0^1\bfm{F_k}=H$ and $\int_0^s\bfm{F_k}=\Mf{F_k}(s)$. Apply \cref{lem:rounding}
to $b=\bfm{F_k}$.
(c) By (1)(e) there is $k_0$ with $\Jent k<\varepsilon/4$ for $k\ge k_0$; apply (b).
(d) By \cref{lem:mean-deriv}(6) for $F_0$, $H\le1$. Let $\varepsilon>0$ and
$\varepsilon'=\min(\varepsilon,1)$. By (1)(e) there is $k_0$ with
$\Jent k<(\varepsilon'/2)(H-s)$ for $k\ge k_0$. For such $k$, $\bfm{F_k}(s)\le1-\varepsilon'/2$ would
give $(\varepsilon'/2)(H-s)\le\Jent k$ by (a). Hence $1-\varepsilon/2\le1-\varepsilon'/2<\bfm{F_k}(s)\le1$.
(e) By \cref{lem:mean-deriv}(6) for $F_0$, $H\ge0$. Let $\varepsilon>0$ and take $k_0$ by (1)(e) with
$\Jent k<(\varepsilon/2)(s-H)$ for $k\ge k_0$. For such $k$, $\bfm{F_k}(s)\ge\varepsilon/2$ would give
$(\varepsilon/2)(s-H)\le\Jent k$ by (a). Hence $0\le\bfm{F_k}(s)<\varepsilon/2$.
\end{proof}

\subsubsection{Proof of the output entropy theorem}\label{sec:proof-outputs}

The proof checks (H1) to (H5) for the output entropies of the word powers of a lower triangular
form of $A$ with the results of \cref{sec:entropy-setfn,sec:entropy-blocks,sec:entropy-column}, and
returns to the enumerated powers by relabelling.

\begin{proof}[Proof of \cref{thm:outputs}]
Let $p$, $d$, $A$, $\sigma$, $\tau$, $\Ycal$ and $\mu$ be as in \cref{thm:outputs}.

Step 1 (lower triangular form). Let $\bar\imath=d-1-i$ for $i\in\nset d$ and
$A'_{ij}=A_{\sigma(\bar\imath),\tau(\bar\jmath)}$. If $i<j$, then $\bar\jmath<\bar\imath$ and
$A'_{ij}=0$. Permuting rows and columns preserves being a unit and being monomial, so $A'$ is a unit
that is not monomial, and $d>0$, since the $0\times0$ matrix is monomial. The determinant of $A'$ is
the product of its diagonal entries, so $A'_{ii}\ne0$ for every $i$, and as $A'$ is not monomial,
$A'_{l_0j_0}\ne0$ for some $j_0\ne l_0$.

Step 2 (the family). Let $\Wk k'$ be the word matrix of $A'$ (\cref{def:kronpow}) and
$F_k=\fQ{\Wk k'}$ the output entropy for $\mu$ on $\nset d^{\nset k}$. By \cref{lem:succ-double},
$\Wk k'$ is a unit and
\[
(\Wk{k+1}')_{\consE(i),\consE(j)}=A'_{i_1j_1}(\Wk k')_{i_2j_2},\qquad
(\Wk{k+k}')_{\appE(i),\appE(j)}=(\Wk k')_{i_1j_1}(\Wk k')_{i_2j_2}
\]
for pairs $i=(i_1,i_2)$ and $j=(j_1,j_2)$. Then (H1) with $H=H(\mu)$ is
\cref{prop:source-polymatroid}(3)(c); (H2) is \cref{lem:whole-blocks}(1) for $A'$, $Q=\Wk k'$ and
$\consE$; (H3) with $c=(\log p)^2/(64p^5)$ follows from \cref{prop:cond-gain} for $A'$, the entry
$A'_{l_0j_0}$, $Q=\Wk k'$ and $\consE$, since $d\ge2$ gives $s(1-s)^{d-1}\le s(1-s)$ for $0\le s\le1$; (H4) is \cref{lem:whole-blocks}(2), at the set and at the empty set, for the
permutation $\pi(\appE(x,y))=\appE(y,x)$, which preserves $\Wk{k+k}'$ by the second product formula
and maps $\appE(S)$ onto $\appE(S^\top)$. For (H5), the label $v(x)=\sum_{l\in\nset k}x_l\,d^{\,l}$ is
injective, $(\Wk k')_{xy}\ne0$ implies $y_l\le x_l$ for every $l$ and hence $v(y)\le v(x)$, and
$(\Wk k')_{xx}=\prod_lA'_{x_lx_l}\ne0$; so \cref{prop:square-slices} applies to $Q=\Wk k'$ and
$\appE$, and division by $\log p>0$ gives (H5). Thus $(F_k)$ is a Kronecker family with parameters
$d>0$, $H(\mu)$ and $c=(\log p)^2/(64p^5)>0$.

Step 3 (the source entropy). The pair of the two coordinates is the identity of $\Fp\times\Ycal$, so
$\Hb p(X\mid Y)=(\Lnat_\mu(\omega)-\Lnat_\mu(Y))/\log p=H(\mu)$; we write $H=H(\mu)$.

Step 4 (return to the enumerated power). Let $\Wk k$ be the word matrix of $A$ and $v$ the bijection
$x\mapsto\sum_lx_ld^{\,l}$ of $\nset d^{\nset k}$ onto $\nset N$, $N=d^k$, so that
$(\Bk k)_{v(x),v(y)}=(\Wk k)_{xy}$. If $e\colon\iota\to\iota'$ is a bijection and $C'_{e(i),e(j)}=C_{ij}$,
relabelling the independent pairs along $e$ preserves the product law and carries the observation
defining $\side C(S)$ to the one defining $\side{C'}(e(S))$, so $\fQ{C'}\circ e=\fQ C$ by
\cref{prop:source-polymatroid}(1)(b). If $\alpha,\beta$ are permutations of $\iota$ and
$C''_{ij}=C_{\alpha(i),\beta(j)}$, the bijection $\omega\mapsto\omega'$ with $\omega'_{\beta(i)}=\omega_i$
preserves the product law and gives $(C\Xv')_{\alpha(x)}=(C''\Xv)_x$, while $\Yv'$ and $\Yv$ determine
each other; so $\fQ{C''}=\fQ C\circ\alpha$. By \cref{def:outputmeans},
\cref{prop:source-polymatroid}(3)(a) and the exchange of the sums over $S$ and $x$,
$\Mk k=\Mf{\fQ{\Bk k}}$ and $\bk k=\bfm{\fQ{\Bk k}}$; hence $\Mk k=\Mf{\fQ{\Wk k}}$ and
$\bk k=\bfm{\fQ{\Wk k}}$, since $\fQ{\Wk k}=\fQ{\Bk k}\circ v$. Finally
$(\Wk k')_{xy}=(\Wk k)_{\alpha(x),\beta(y)}$ with $\alpha(x)_l=\sigma(\overline{x_l})$ and
$\beta(y)_l=\tau(\overline{y_l})$, so $F_k=\fQ{\Wk k}\circ\alpha$, and $\Mk k=\Mf{F_k}$ and
$\bk k=\bfm{F_k}$ for all $k\in\N$.

Step 5 (conclusion). By \cref{prop:abstract-family}(2)(c), for every $\varepsilon>0$ there is $k_0$
with $\abs{\Mk k(s)-\min(s,H)}\le\varepsilon$ for $k\ge k_0$ and $0\le s\le1$, which is
\cref{thm:outputs}(1); \cref{prop:abstract-family}(2)(d), (e) give \cref{thm:outputs}(2), (3).
\end{proof}

\begin{proof}[Proof of \cref{prop:abstract-family}(3)]
Steps 3 and 4 of the proof of \cref{thm:outputs} use neither the triangular form nor the hypothesis
that $A$ is not monomial; they give $H=H(\mu)$ and $\bk k=\bfm{\fQ{\Wk k}}$, and $\Wk k$ is a unit by
\cref{lem:succ-double}(c), so $\fQ{\Wk k}$ is a polymatroid with value $H$ by
\cref{prop:source-polymatroid}(3)(c).

(a) Let $d>0$. By \cref{lem:mean-deriv}, $b=\bk k$ satisfies the hypotheses of (2)(a) and
$\int_0^1b=H$. With $\varepsilon=1-\bk k(s)\ge0$, (2)(a) gives $(1-\bk k(s))(H-s)\le\Lambda_k$, and
with $\varepsilon=\bk k(s)\ge0$ it gives $\bk k(s)(s-H)\le\Lambda_k$. If $s\le H-\gamma$, then
$H-s\ge\gamma$, and if $H+\gamma\le s$, then $s-H\ge\gamma$; divide by $\gamma>0$.

(b) Here $d>0$, and by Steps 1 to 4, $\bk k=\bfm{F_k}$ for a Kronecker family $(F_k)$ with parameters
$d$, $H$ and $c>0$. Hence $\Lambda_k=\Jent k\to0$ by (1)(e). Given $\gamma,\varepsilon>0$, take $k_0$
with $\Lambda_k<\varepsilon\gamma$ for $k\ge k_0$, and apply (a).
\end{proof}

\subsubsection{The erasure source}\label{sec:profile-erasure}

Over a finite field, fixing the inputs outside $J$ and
choosing those on $J$ uniformly makes the rank on $I$ and $J$ an entropy.

\begin{corollary}\label{cor:c9}
Let $K$ be a finite field with $q$ elements.
\begin{enumerate}
\item Let $n\in\N$, $B$ an $n\times n$ matrix over $K$, $I,J\subseteq\nset n$ and $c\in K^n$. For
$u\in K^J$ let $v(u)\in K^n$ have the entries $u_l$ for $l\in J$ and $c_l$ for $l\notin J$. Under
the law $u\mapsto q^{-\card J}$ on $K^J$,
\[
\Hb q\bigl((Bv(u))_I\bigr)=\sr B(I,J).
\]
\item Let $A$ be a unit over $K$ that is not monomial, and for every $k$ and all
$I,J\subseteq\nset N$ let $c_k(I,J)\in K^N$. For every $\varepsilon>0$ there is $k_0\in\N$ such that
for all $k\ge k_0$ and all $a,b\in[0,1]$,
\[
\Bigl|\frac1N\Eab ab\,\Hb q\bigl((\Bk kv(u))_I\bigr)-\min(a,b)\Bigr|\le\varepsilon,
\]
where for each pair $(I,J)$ the entropy is that of (1) with $B=\Bk k$ and $c=c_k(I,J)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Write $(Bv(u))_I=Lu+w$ with the linear map $L=B[I,J]\colon K^J\to K^I$ and
$w_i=\sum_{l\notin J}B_{il}c_l$. Let $\ell$ be the dimension of the image of $L$, so that
$\ell=\sr B(I,J)$ and the kernel has dimension $\card J-\ell$. A value $y$ is attained if and only if
$y-w$ lies in the image; then its fibre is a translate of the kernel and has $q^{\card J-\ell}$
elements, so its law is $q^{-\ell}$. There are $q^\ell$ attained values, so
$\Lnat((Bv(u))_I)=q^\ell\nml(q^{-\ell})=\ell\log q$, and $\Hb q$ is this divided by $\log q$.
(2) By (1) the average equals $\Eab abr/N$, and \cref{thm:rank}(1) applies.
\end{proof}

For a prime $p$ and $b\in\R$ let $\epsilon_b$ be the function on $\Fp\times(\Fp\sqcup\{\ast\})$
with $\epsilon_b(u,\ast)=b/p$, $\epsilon_b(u,u)=(1-b)/p$ and $\epsilon_b(u,v)=0$ for $v\in\Fp$,
$v\ne u$. For $0\le b\le1$ it is the law of a uniform symbol $X$ and an observation $Y$ that is
the erasure symbol $\ast$ with probability $b$, independently of $X$, and $X$ otherwise. Under the product of copies of
$\epsilon_b$ the erased positions form a set $J$ sampled at $b$, and the entropy of observed outputs
becomes a rank. No hypothesis on $A$ is needed.

\begin{corollary}\label{cor:c10}
Let $p$ be a prime and $b\in\R$ with $0\le b\le1$.
\begin{enumerate}
\item Let $n\in\N$, $C$ an $n\times n$ matrix over $\Fp$ and $S\subseteq\nset n$. Under
$\omega\mapsto\prod_{x\in\nset n}\epsilon_b(\omega_x)$ on $(\Fp\times(\Fp\sqcup\{\ast\}))^{\nset n}$,
with $\omega_x=(X_x,Y_x)$,
\[
\Hb p\bigl((C\Xv)_S\mid\Yv\bigr)=\bern b{\nset n}\bigl[J\mapsto\sr C(S,J)\bigr].
\]
\item Let $A$ be a $d\times d$ matrix over $\Fp$, and let $\Mk k$ and $\bk k$ be formed for $\mu=\epsilon_b$.
Then $\Hb p(X\mid Y)=b$ under $\epsilon_b$, and for all $k\in\N$ and $s\in\R$,
\[
\Mk k(s)=\frac{\Eab sb\,r}N,\qquad
\bk k(s)=\frac1N\sum_{x\in\nset N}\Eab sb\bigl[\sr{\Bk k}(I+x,J)-\sr{\Bk k}(I-x,J)\bigr].
\]
\item In the setting of (2), if $N=d^k>0$, then $\bk k(s)=1-\mgain{\Wk k}(1-s,b)$ for every
$s\in\R$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Since $\epsilon_b$ is a law, \cref{prop:source-polymatroid}(2)(e) with $\lambda=\epsilon_b$ and
$\Phi(u)=(Cu)_S$ writes $\Lnat((C\Xv)_S,\Yv)-\Lnat(\Yv)$ as the sum over $\delta$ of
$\prod_jr(\delta_j)$ times $\Lnat_{\bigotimes_jm_{\delta_j}}(\Phi)$, in the notation of
\cref{def:condlaw}. Here $r(\ast)=b$ and $r(v)=(1-b)/p$ for $v\in\Fp$; where $r(\delta_j)>0$,
$m_\ast$ is the uniform law $1/p$ and $m_v$ is the point mass at $v$. If all $r(\delta_j)>0$, the
conditional law of the inputs is uniform on the affine space obtained by fixing the coordinates
outside $J=\{j:\delta_j=\ast\}$. By \cref{cor:c9}(1) and \cref{prop:source-polymatroid}(1)(c), its
image under the observation map has entropy $\sr C(S,J)\log p$ in nats. Its contribution to the
conditional-entropy sum is therefore $\bigl(\prod_jr(\delta_j)\bigr)\sr C(S,J)\log p$. A zero weight
contributes zero. For fixed $J$, the weights of the $\delta$ with erased set $J$ sum to
$b^{\card J}(1-b)^{n-\card J}$, since for each $j$ the sum of $r(o)$ over the $o$ that are $\ast$
exactly when $j\in J$ is $b$ or $p\cdot(1-b)/p$. Summing over $J$ and dividing by $\log p$ gives the
claim.

(2) By \cref{prop:source-polymatroid}(1)(b) and \cref{def:source},
$\Hb p(X\mid Y)=(\Lnat(\omega)-\Lnat(Y))/\log p$ under $\epsilon_b$. The values of $\epsilon_b$ are
$b/p$ and $(1-b)/p$ once for each $u\in\Fp$, and the law of $Y$ takes the value $b$ at $\ast$ and
$(1-b)/p$ elsewhere, so $\Lnat(\omega)-\Lnat(Y)=p\nml(b/p)-\nml(b)=b\log p$ (both sides are $0$ for
$b=0$). By \cref{def:outputmeans} and \cref{prop:source-polymatroid}(3)(a),
$\Mk k(s)=N^{-1}\Bern s\fQ{\Bk k}$ and $\bk k(s)=N^{-1}\sum_x\Bern s\gr x\fQ{\Bk k}$. By
\cref{prop:source-polymatroid}(3)(a) and (1),
$\fQ{\Bk k}(S)=\bern b{\nset N}[J\mapsto\sr{\Bk k}(S,J)]$ for every $S$, and
\cref{lem:by-size}(2) turns the iterated subset averages into $\Eab sb$.

(3) Let $S=\cmp I$. By \cref{prop:ordinary-rank}(2), $\sr{\Bk k}(I,J)=\cfg{\Bk k}(S,J)-\card S$, and
since $\cmp{(I+x)}=S-x$ and $\cmp{(I-x)}=S+x$,
$\sr{\Bk k}(I+x,J)-\sr{\Bk k}(I-x,J)=1-\bigl(\cfg{\Bk k}(S+x,J)-\cfg{\Bk k}(S-x,J)\bigr)$. The
average over $J$ at $b$ is $1-\mg{\Bk k}(x,S)$ by \cref{prop:cfg-rank}(2)(c), and the average over $I$ at
$s$ is the average over $S$ at $1-s$ by \cref{lem:bern-split}(2)(g). With (2) and \cref{def:gains},
$\bk k(s)=1-\mgain{\Bk k}(1-s,b)$. Finally $\ner{\Bk k}=\ner{\Wk k}$ by \cref{prop:cfg-rank}(2)(j), so the
two derivatives in the first variable agree by \cref{prop:cfg-rank}(2)(h), and
$\mgain{\Bk k}=\mgain{\Wk k}$.
\end{proof}

With \cref{cor:c10}, a uniform bound on the rank deficit of any matrix gives the profile and the
marginal of its erasure means; for the powers of every unit $A$ over $\Fp$ that is not monomial,
with no triangular hypothesis, this gives the two means of the erasure source uniformly at distance
$c$ from the threshold $b$. For a
matrix $C$ on $\nset n$ over $\Fp$ we write $\Mf{\fQ C}$ and $\bfm{\fQ C}$ for the means of
\cref{def:polymatroid} of the output entropy of \cref{def:source}.

\begin{corollary}\label{cor:erasure-threshold}
Let $p$ be a prime, $b\in\R$ with $0\le b\le1$, and $\mu=\epsilon_b$.
\begin{enumerate}
\item Let $n\in\N$ with $n>0$, $C$ an $n\times n$ matrix over $\Fp$, $\fQ C$ formed for $\mu$, and
$U\in\R$ with $\min(a',b')-\Eab{a'}{b'}\sr C/n\le U$ for all $a',b'\in[0,1]$. For all
$s\in[0,1]$ and $c>0$: $0\le\min(s,b)-\Mf{\fQ C}(s)\le U$; if $s\le b-c$, then
$1-U/c\le\bfm{\fQ C}(s)$; and if $b+c\le s$, then $\bfm{\fQ C}(s)\le U/c$.
\item Let $A$ be a $d\times d$ matrix over $\Fp$ that is a unit and is not monomial, and let $\Mk k$
and $\bk k$ be formed for $\mu$. For all $c,v>0$ there is $k_0\in\N$ such that for all $k\ge k_0$
and $s\in[0,1]$: $\abs{\Mk k(s)-\min(s,b)}\le v$; if $s\le b-c$, then $1-v\le\bk k(s)$; and if
$b+c\le s$, then $\bk k(s)\le v$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) As in the proof of \cref{cor:c10}(2), $\fQ C(S)=\bern b{\nset n}[J\mapsto\sr C(S,J)]$, so
$\Mf{\fQ C}(s)=\Eab sb\sr C/n$ and, by the argument of \cref{cor:c10}(3),
$\bfm{\fQ C}(s)=1-\mgain C(1-s,b)$. By \cref{prop:ordinary-rank}(5),
$\min(s,b)-\Mf{\fQ C}(s)=\min((1-s)+b,1)-\ner C(1-s,b)$, which is nonnegative by
\cref{prop:cfg-rank}(2)(f) and at most $U$ by hypothesis; the same identity turns the hypothesis into
$\min(s'+t,1)-\ner C(s',t)\le U$ for all $s',t\in[0,1]$. If $s\le b-c$, then $(1-s)+b\ge1+c$, and
\cref{cor:mixed-abs}(8)(a) gives $\mgain C(1-s,b)\le U/c$; if $b+c\le s$, then $(1-s)+b\le1-c$ and
$\mgain C(1-s,b)\ge1-U/c$.

(2) By \cref{prop:ordinary-rank}(1), $d\ge2$, so $N>0$. Take $k_0$ from
\cref{prop:uniform-profile}(2)(b) with the tolerance $\min(v,cv)$. For $k\ge k_0$, the matrix $\Bk k$
satisfies the hypothesis of (1) with $U=\min(v,cv)$, by \cref{prop:ordinary-rank}(4),(5). By
the proof of \cref{cor:c10}(2), $\Mk k=\Mf{\fQ{\Bk k}}$ and $\bk k=\bfm{\fQ{\Bk k}}$, and (1) gives the three
claims, since $U\le v$ and $U/c\le v$.
\end{proof}

\section{Random frozen sets}\label{sec:coding}

This section proves \cref{thm:frozen}. The binary kernel $\Kt$ is a lower triangular unit that is
not monomial, so \cref{thm:outputs} applies to it with $p=2$ and the law $\mu(x,y)=W(y\mid x)/2$ of a
uniform input bit and the corresponding channel output; the source entropy of this law is
$1-\capa(C)$. \Cref{sec:coding-symmetry} fixes channels, codes and bit-MAP errors, and bounds each
bit-MAP error $\err iF$ of a code with frozen set $F$ by half the discrete derivative of the output
entropy at $F$; the symmetry of the channel allows us to freeze the transformed bits to zero.
\Cref{sec:coding-proof} passes from the random set of \cref{thm:outputs}, which contains each
position independently, to a uniform set of fixed size $\clp{s2^k}$ and completes the proof.

\subsection{Channel symmetry and zero frozen values}\label{sec:coding-symmetry}

\begin{definition}\label{def:channel}
Let $\Ycal$ be a finite set. A \emph{binary-input symmetric channel} $C$ with output set $\Ycal$
consists of real numbers $W(y\mid x)$ for $x\in\Ft$ and $y\in\Ycal$ with $W(y\mid x)\ge0$ and
$\sum_{y\in\Ycal}W(y\mid x)=1$ for every $x$, and of a permutation $\iota$ of $\Ycal$ with
$\iota(\iota(y))=y$ and $W(\iota(y)\mid x+1)=W(y\mid x)$ for all $x$ and $y$. For a real function
$\pi$ on $\Ft$, the \emph{mutual information} is
\[
\IC C(\pi)=\Hb2(X)+\Hb2(Y)-\Hb2(X,Y)
\]
for the two coordinates $X$ and $Y$ on $\Ft\times\Ycal$ under the function
$(x,y)\mapsto\pi(x)W(y\mid x)$, where $\Hb2(X,Y)$ is the entropy of the identity map of
$\Ft\times\Ycal$, and the \emph{capacity} of $C$ is
\[
\capa(C)=\sup\{\IC C(\pi):\pi\text{ a probability on }\Ft\},
\]
the supremum in $\R$ of this set of real numbers.
\end{definition}

\begin{definition}\label{def:biterror}
Let $C$ be a binary-input symmetric channel with output set $\Ycal$, $N\in\N$, and let $B$ be an
$N\times N$ matrix over $\Ft$. For $x\in\Ft^N$ and $y\in\Ycal^N$ put
$\WN(y\mid x)=\prod_{l\in\nset N}W(y_l\mid x_l)$. For $F\subseteq\nset N$ let
$\Code F=\{x\in\Ft^N:(Bx)_l=0\text{ for every }l\in F\}$, and for $i\in\nset N$ let
\[
\err iF=\sum_{y\in\Ycal^N}\min\Biggl(\ \sum_{\substack{x\in\Code F\\(Bx)_i=0}}
\frac{\WN(y\mid x)}{\card{\Code F}},\ \sum_{\substack{x\in\Code F\\(Bx)_i=1}}
\frac{\WN(y\mid x)}{\card{\Code F}}\Biggr).
\]
For $k\in\N$, $N=2^k$ and $B=\Bk k$ the $k$-th Kronecker power of the matrix $\Kt$ over $\Ft$ we
call $\err iF$ the \emph{bit-MAP error} of position $i$ for the frozen set $F$, and we put
\[
\aerr F=\frac{\sum_{i\in\cmp F}\err iF}{\card{\cmp F}},\qquad \cmp F=\nset N\setminus F .
\]
By the convention $x/0=0$ of \cref{sec:conventions}, $\aerr{\nset N}=0$.
\end{definition}

When $x$ is uniform on $\Code F$ and $y$ has the law $\WN(\cdot\mid x)$ given $x$, the two inner sums
in $\err iF$ are the probabilities that $(Bx)_i=0$ and the output is $y$, and that $(Bx)_i=1$ and
the output is $y$; the code $\Code F$ is the code in which the transformed bits $(Bx)_l$, $l\in F$,
are frozen to zero. For $B=\Bk k$ we have $\Bk k\Bk k=1$ over $\Ft$, and $\Bk k^{\mathsf T}=R\Bk kR$ for the
matrix $R$ of the reversal $i\mapsto2^k-1-i$ of $\nset{2^k}$; so the transform $x\mapsto\Bk kx$ is its own
inverse, and its transpose is the same transform with the positions of input and output reversed.

Throughout, $C$ is a binary-input symmetric channel with output set $\Ycal$,
transition numbers $W(y\mid x)$ and involution $\iota$, and $\pi_0$ is the function with
$\pi_0(0)=\pi_0(1)=1/2$ on $\Ft$. The first lemma gives the source entropy of the uniform input, the
capacity and the rate of the codes of \cref{thm:frozen}.

\begin{lemma}\label{lem:source-choice}
\begin{enumerate}
\item The function $\mu(x,y)=W(y\mid x)/2$ is a law on $\Ft\times\Ycal$, and its source entropy of
\cref{def:source} with $p=2$ is $H(\mu)=1-\IC C(\pi_0)$.
\item
\begin{enumerate}
\item $\capa(C)=\IC C(\pi_0)$.
\item Under $\mu$, $\Hb2(X\mid Y)=1-\capa(C)$ for the two coordinates $X$ and $Y$.
\item If $B$ is an $N\times N$ matrix over $\Ft$ that is a unit and $F\subseteq\nset N$, then the set
of $x\in\Ft^N$ with $(Bx)_l=0$ for every $l\in F$ has $2^{N-\card F}$ elements.
\item Let $0\le s\le1$. Then $(2^k-\clp{s2^k})/2^k\to1-s$ as $k\to\infty$, and if $F_k\subseteq\nset{2^k}$
with $\card{F_k}=\clp{s2^k}$ for every $k$, then $\log_2\card{\Code{F_k}}/2^k\to1-s$, with
$\Code{F_k}$ formed for the $k$-th Kronecker power of $\Kt$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Clearly $\mu\ge0$, and $\sum_{x,y}\mu(x,y)=\frac12\sum_x\sum_yW(y\mid x)=1$. Under $\mu$ the first
coordinate $X$ has the law $\pi_0$, so $\Lnat_\mu(X)=2\nml(1/2)=\log2$, and since
$\mu(x,y)=\pi_0(x)W(y\mid x)$, the definition of $\IC C(\pi_0)$ gives
$\IC C(\pi_0)=(\Lnat_\mu(X)+\Lnat_\mu(Y)-\Lnat_\mu(\omega))/\log2=1-H(\mu)$.

(2)(a) For a real function $\nu$ on $\Ft$ put $q_\nu(y)=\sum_x\nu(x)W(y\mid x)$ and
$R(x)=\sum_y\nml(W(y\mid x))$. Under $(x,y)\mapsto\nu(x)W(y\mid x)$ the two coordinates have the laws
$\nu$ and $q_\nu$, and $\nml(ab)=a\nml(b)+b\nml(a)$ with $\sum_yW(y\mid x)=1$ gives
$\sum_y\nml(\nu(x)W(y\mid x))=\nml(\nu(x))+\nu(x)R(x)$; hence
\[
\IC C(\nu)\log2=\sum_{y\in\Ycal}\nml(q_\nu(y))-\sum_{x\in\Ft}\nu(x)R(x).
\]
The substitutions $y\mapsto\iota(y)$ and $x\mapsto x+1$ and $W(\iota(y)\mid x+1)=W(y\mid x)$ give
$R(1)=R(0)$ and $q_{\nu'}(\iota(y))=q_\nu(y)$ for $\nu'(x)=\nu(x+1)$. Let $\nu$ be a probability. Then
$\sum_x\nu(x)R(x)=R(0)=\sum_x\pi_0(x)R(x)$ and $q_{\pi_0}=\frac12q_\nu+\frac12q_{\nu'}$, so the concavity
of $\nml$ on $[0,\infty)$ and $\sum_y\nml(q_{\nu'}(y))=\sum_y\nml(q_\nu(y))$ give
$\sum_y\nml(q_\nu(y))\le\sum_y\nml(q_{\pi_0}(y))$, that is, $\IC C(\nu)\le\IC C(\pi_0)$. Since $\pi_0$ is
a probability, the set whose supremum is $\capa(C)$ contains $\IC C(\pi_0)$ and is bounded above by
it.
(b) The pair of the two coordinates is the identity of $\Ft\times\Ycal$, so $\Hb2(X\mid Y)=H(\mu)$ by
\cref{prop:source-polymatroid}(1)(b); apply (1) and (a).
(c) The map $x\mapsto Bx$ is a bijection of $\Ft^N$, and $2^{N-\card F}$ vectors vanish on $F$.
(d) From $s2^k\le\clp{s2^k}<s2^k+1$ and $\clp{s2^k}\le2^k$,
$1-s-2^{-k}\le(2^k-\clp{s2^k})/2^k\le1-s$. The $k$-th Kronecker power of $\Kt$ is a unit by
\cref{lem:succ-double}(c), since $\det\Kt=1$, so (c) gives $\log_2\card{\Code{F_k}}=2^k-\clp{s2^k}$.
\end{proof}

By (2)(b), the hypothesis $1-\capa(C)<s$ of \cref{thm:frozen} says that $s$ exceeds the source
entropy $H$ of the uniform input, which is the threshold of \cref{thm:outputs} for $p=2$, and by
(2)(d) the codes of \cref{thm:frozen} have rate tending to $1-s<\capa(C)$.

The next proposition is the comparison of a bit-MAP error with a conditional entropy. Its proof
first removes the condition that the frozen bits are zero: a translation of the input by a suitable
vector changes the frozen values to zero and acts on the outputs by the involution $\iota$ at the
translated positions.

\begin{proposition}\label{prop:frozen-values}
Let $N\in\N$, let $B$ be an $N\times N$ matrix over $\Ft$ that is a unit, let $F\subseteq\nset N$ and
$i\in\nset N$ with $i\notin F$, let $\mu(x,y)=W(y\mid x)/2$, and let $\fQ B$ be the output entropy of
\cref{def:source} for $p=2$, the law $\mu$ and the matrix $B$. For $a\in\Ft$, $z\in\Ft^F$ and
$y\in\Ycal^N$ put
\[
q(a,z,y)=\sum_{\substack{x\in\Ft^N\\(Bx)_i=a,\ (Bx)_F=z}}2^{-N}\,\WN(y\mid x),
\]
where $(Bx)_F=((Bx)_l)_{l\in F}$. Then
\[
\err iF=\sum_{z\in\Ft^F}\ \sum_{y\in\Ycal^N}\min\bigl(q(0,z,y),q(1,z,y)\bigr)
\qquad\text{and}\qquad
\err iF\le\frac{\gr i\fQ B(F)}2.
\]
\end{proposition}

\begin{proof}
Let $\Omega=(\Ft\times\Ycal)^N$ with the product $P$ of copies of $\mu$, and write $\omega\in\Omega$
as the pair $(x,y)$ with $x\in\Ft^N$ and $y\in\Ycal^N$. Then $P(\omega)=2^{-N}\WN(y\mid x)$, so
$q(a,z,y)$ is the mass under $P$ of the event that $(Bx)_i=a$, $(Bx)_F=z$ and the output is $y$;
in other words, $q$ is the law under $P$ of the observation $\omega\mapsto((Bx)_i,(Bx)_F,y)$. In
particular $\sum_{a,z,y}q(a,z,y)=1$, since $\mu$ is a law (\cref{lem:source-choice}(1)) and so is the
product $P$ (\cref{prop:source-polymatroid}(2)(b)).

Step 1 (translation). Fix $z\in\Ft^F$. Let $v\in\Ft^N$ agree with $z$ on $F$ and vanish elsewhere,
so that $v_i=0$ as $i\notin F$, and let $x_0=B^{-1}v$, so that $Bx_0=v$. Let $\phi$ be the
bijection of $\Ycal^N$ that applies $\iota$ at the positions $l$ with $(x_0)_l=1$ and leaves the
other positions unchanged; $\phi$ is its own inverse. Since $W(\iota(y_l)\mid x_l+1)=W(y_l\mid x_l)$,
we have $\WN(\phi(y)\mid x+x_0)=\WN(y\mid x)$ for all $x,y$. Substituting $x\mapsto x+x_0$ in the
sum defining $q(a,z,\phi(y))$, and using $B(x+x_0)=Bx+v$, $v_i=0$ and that in $\Ft$ the condition
$(Bx)_F+z=z$ means $(Bx)_F=0$, we obtain
\[
q(a,z,\phi(y))=q(a,0,y)\qquad(a\in\Ft,\ y\in\Ycal^N).
\]
Since $\phi$ is a bijection, summation over $y$ gives
$\sum_y\min(q(0,z,y),q(1,z,y))=\sum_y\min(q(0,0,y),q(1,0,y))$ and
$\sum_a\sum_yq(a,z,y)=\sum_a\sum_yq(a,0,y)$.

Step 2 (the zero fibre). By definition of $\Code F$, for $a\in\Ft$ and $y\in\Ycal^N$,
\[
q(a,0,y)=2^{-N}\sum_{\substack{x\in\Code F\\(Bx)_i=a}}\WN(y\mid x),
\]
and since $\sum_y\WN(y\mid x)=\prod_l\sum_{y_l}W(y_l\mid x_l)=1$ for every $x$, the sum over $a$ and
$y$ is $\sum_a\sum_yq(a,0,y)=2^{-N}\card{\Code F}$.

Step 3 (the identity). By Step 1, the total mass $1=\sum_z\sum_a\sum_yq(a,z,y)$ equals
$2^{\card F}\cdot2^{-N}\card{\Code F}$; in particular $\card{\Code F}\ne0$. By Step 2, the two inner sums in the definition of $\err iF$ (\cref{def:biterror}) are
$2^N q(0,0,y)/\card{\Code F}$ and $2^Nq(1,0,y)/\card{\Code F}$, so
\[
\err iF=\frac{2^N}{\card{\Code F}}\sum_y\min\bigl(q(0,0,y),q(1,0,y)\bigr)
=2^{\card F}\sum_y\min\bigl(q(0,0,y),q(1,0,y)\bigr)
=\sum_z\sum_y\min\bigl(q(0,z,y),q(1,z,y)\bigr),
\]
the last equality by Step 1 again, since there are $2^{\card F}$ values of $z$.

Step 4 (two masses). For real $a,b\ge0$,
\[
2(\log2)\min(a,b)\le\nml(a)+\nml(b)-\nml(a+b).
\]
By symmetry let $a\le b$. If $a=0$ both sides vanish. If $a>0$, put $v=a/(a+b)\le1/2$; the right side
is $(a+b)h(v)$ with $h(v)=\nml(v)+\nml(1-v)$, and $h$ is concave with $h(0)=0$ and $h(1/2)=\log2$, so
$h(v)\ge2v\log2$ and the right side is at least $2a\log2$.

Step 5 (comparison with the entropy). Let $U(\omega)=(Bx)_i$ and $O(\omega)=((Bx)_F,y)$. For each
value $o$ of $O$ the masses $P_{(U,O)}(0,o)$ and $P_{(U,O)}(1,o)$ are nonnegative with sum
$P_O(o)$. Applying Step 4 to them and summing over $o$, and using
$\Lnat(U,O)=\sum_o\bigl(\nml(P_{(U,O)}(0,o))+\nml(P_{(U,O)}(1,o))\bigr)$ and
$\Lnat(O)=\sum_o\nml(P_O(o))$, gives
\[
2(\log2)\sum_o\min\bigl(P_{(U,O)}(0,o),P_{(U,O)}(1,o)\bigr)\le\Lnat(U,O)-\Lnat(O).
\]
Here $P_{(U,O)}(a,(z,y))=q(a,z,y)$, so by Step 3 the left side is $2(\log2)\,\err iF$. Dividing
by $2\log2$, the right side becomes $\Hb2(U\mid O)/2$. Since $F-i=F$ and $(Bx)_F$ together with $y$ is
the observation $(Z_{F-i},\Yv)$ for $Z=B\Xv$, \cref{prop:source-polymatroid}(3)(a) gives
$\Hb2(U\mid O)=\gr i\fQ B(F)$.
\end{proof}

\subsection{The fixed-size layer}\label{sec:coding-proof}

The frozen set of \cref{thm:frozen} is uniform among the sets of a fixed size $m$, while
\cref{thm:outputs} concerns a set sampled at a parameter $s$. The next lemma passes between the two
through the means of the output entropy over the sets of one size: for a prime $p$, a $d\times d$
matrix $A$ over $\Fp$, a finite set $\Ycal$, a law $\mu$ on $\Fp\times\Ycal$, $k\in\N$, $N=d^k$ and
$m\le N$, let $\bar M_{k,m}$ be the mean of $\Hb p(Z_S\mid\Yv)$ over the sets $S\subseteq\nset N$ with
$\card S=m$, under the law of \cref{def:outputmeans}. Part (1) bounds the mean bit-MAP error on a
layer by an increment of these means, and part (2) compares them with $\Mk k$.

\begin{lemma}\label{lem:transfer}
\begin{enumerate}
\item Let $C$ be a binary-input symmetric channel with a finite output set, $\mu(x,y)=W(y\mid x)/2$,
$H=\Hb2(X\mid Y)$ for the two coordinates under $\mu$, $k\in\N$, $N=2^k$, and let $\bar M_{k,m}$ and
$\Mk k$ be formed for $p=2$, $A=\Kt$ and $\mu$. Let $m\in\N$ with $m<N$, and let $\mathbb E$ denote the
average over the $\binom Nm$ sets $F\subseteq\nset N$ with $\card F=m$.
\begin{enumerate}
\item $\mathbb E\aerr F\le(\bar M_{k,m+1}-\bar M_{k,m})/2$.
\item If $w\in\R$ satisfies $\min(s,H)-\Mk k(s)\le w$ for every $s\in[0,1]$, and $\clp{NH}<m$, then
\[
\mathbb E\aerr F\le\frac{Nw}{2\bigl(m-\clp{NH}\bigr)}.
\]
\end{enumerate}
\item Let $p$ be a prime, $\Ycal$ a finite set, $\mu$ a probability on $\Fp\times\Ycal$ and
$H=\Hb p(X\mid Y)$ for the two coordinates under $\mu$.
\begin{enumerate}
\item If $A$ is a unit and $d>0$, then for all $k\in\N$ and $m\le N$,
\[
\Mk k\Bigl(\frac mN\Bigr)\le\frac{\bar M_{k,m}}N\le\min\Bigl(\frac mN,H\Bigr).
\]
\item Under the hypotheses of \cref{thm:outputs}, for every $\varepsilon>0$ there is $k_0\in\N$ such
that for all $k\ge k_0$ and all $m\le N$,
\[
\Bigl|\frac{\bar M_{k,m}}N-\min\Bigl(\frac mN,H\Bigr)\Bigr|\le\varepsilon .
\]
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
For a polymatroid $f$ with value $H$ on the subsets of $\nset N$ write $\bar f(r)$ for its mean over
the sets with $r$ elements. Then $\bar f$ satisfies \cref{lem:submod-diff}(6), and
$\bar f(r)\le\min(r,NH)$, since $f(S)\le\card S$ by $f(\varnothing)=0$ and $\gr xf\le1$, and
$f(S)\le f(\nset N)=NH$.

(1) The matrix $\Bk k$ is a unit (\cref{lem:succ-double}(c), $\det\Kt=1$), so
$f=\fQ{\Bk k}$ is a polymatroid with value $H$ by \cref{prop:source-polymatroid}(3)(c) and
\cref{lem:source-choice}(2)(b), and $\bar f(r)=\bar M_{k,r}$ by \cref{prop:source-polymatroid}(3)(a).
(a) For $\card F=m$, \cref{prop:frozen-values} gives
$\aerr F\le\sum_{i\notin F}\gr if(F)/(2(N-m))$. The map $(F,i)\mapsto(F+i,i)$ is a bijection from the
pairs with $\card F=m$, $i\notin F$ onto the pairs with $\card{F'}=m+1$, $i\in F'$, so
$\sum_{\card F=m}\sum_{i\notin F}\gr if(F)=(m+1)\binom N{m+1}\bar f(m+1)-(N-m)\binom Nm\bar f(m)$, and
$(m+1)\binom N{m+1}=(N-m)\binom Nm$. Averaging gives (a).
(b) Put $m_0=\clp{NH}$, so $NH\le m_0<m<N$. By \cref{lem:submod-diff}(6)(a), $\bar f$ is concave, so
$\bar f(m+1)-\bar f(m)\le(\bar f(m)-\bar f(m_0))/(m-m_0)$. Here $\bar f(m)\le NH$, and by
\cref{lem:submod-diff}(6)(b), \cref{def:polymatroid} and \cref{prop:source-polymatroid}(3)(a),
$\bar f(m_0)\ge\Bern{m_0/N}f=N\Mk k(m_0/N)\ge N(H-w)$, as $\min(m_0/N,H)=H$. With (a) this gives (b).

(2)(a) As in (1), $f=\fQ{\Bk k}$ is a polymatroid with value $H$ and $\bar f(m)=\bar M_{k,m}$; by
\cref{lem:submod-diff}(6)(b), $N\Mk k(m/N)=\Bern{m/N}f\le\bar f(m)\le\min(m,NH)$.
(b) By \cref{prop:ordinary-rank}(1), $d\ge2$, and by (a),
$\Mk k(m/N)-\min(m/N,H)\le \bar M_{k,m}/N-\min(m/N,H)\le0$; \cref{thm:outputs}(1) at $s=m/N\in[0,1]$
bounds the left side below by $-\varepsilon$ for $k\ge k_0$.
\end{proof}

\subsubsection{Proof of the frozen set theorem}\label{sec:proof-frozen}

Part (1) applies the first clause of \cref{thm:outputs} through \cref{lem:transfer}(1) at the layer
of size $m=\clp{s2^k}$. Parts (2) and (3)(b) follow from part (1); part (3)(a) repeats the translation
of \cref{prop:frozen-values}.

\begin{proof}[Proof of \cref{thm:frozen}]
(1) Let $C$, $s$ and $\varepsilon$ be as in \cref{thm:frozen}(1), let $\mu(x,y)=W(y\mid x)/2$, a law on
$\Ft\times\Ycal$ by \cref{lem:source-choice}(1), and write $K=\Kt$ over $\Ft$.

Step 1 (the kernel). $\det K=1$, so $K$ is a unit; its second row $(1,1)$ has two nonzero entries, so
$K$ is not monomial; and with $\sigma=\tau$ the transposition of $0$ and $1$, the matrix
$(K_{\sigma(i),\tau(j)})_{ij}$ has the rows $(1,1)$ and $(0,1)$. Thus $K$ satisfies the hypotheses of
\cref{thm:outputs} with $p=2$ and $d=2$.

Step 2 (the layer). Let $H=\Hb2(X\mid Y)$ under $\mu$; by \cref{lem:source-choice}(2)(a), (b),
$H=1-\capa(C)<s$. Let $v>0$. By \cref{thm:outputs}(1) there is $k_0$ such that
$\min(s',H)-\Mk k(s')\le v$ for all $k\ge k_0$ and $s'\in[0,1]$. Let $N=2^k$ and $m=\clp{sN}$, so
that $sN\le m<sN+1$. If moreover $(1-s)N\ge1$ and $(s-H)N\ge2$, then $m<N$ and
$m-\clp{NH}>sN-NH-1\ge(s-H)N/2>0$, and \cref{lem:transfer}(1)(b) with $w=v$ gives
$\mathbb E\aerr F\le v/(s-H)$ for the average $\mathbb E$ over the sets of size $m$.

Step 3 (conclusion). Each $\err iF$ is a sum of minima of nonnegative numbers, so $\aerr F\ge0$, and
each $F$ counted in $P_k$ has $\aerr F>\varepsilon$. Hence $\varepsilon P_k\le\mathbb E\aerr F$, and
$0\le P_k\le v/(\varepsilon(s-H))$ for all large $k$. As $v>0$ is arbitrary, $P_k\to0$.

(2) With $m_k$, $\mathbb E_k$ and $\beta_\tau$ as in \cref{thm:frozen}(2), each $\err iF$ is nonnegative
and at most the sum over $y$ of the first argument of its minimum, which is the number of
$x\in\Code F$ with $(\Bk kx)_i=0$ divided by $\card{\Code F}$, since $\sum_y\WN(y\mid x)=1$. Hence
$0\le\aerr F\le1$ and $\beta_\tau(F)\ge0$, and each $i$ counted in $\beta_\tau(F)$ contributes more
than $\tau$ to the sum of the errors over $\cmp F$, so $\tau\beta_\tau(F)\le\aerr F$. Since $s<1$,
$m_k\le2^k$ and $\binom{2^k}{m_k}>0$.
(a) Let $\varepsilon>0$ and let $P_k$ be the fraction of (1) at the tolerance $\varepsilon/2$. For
every $F$, $\aerr F\le\varepsilon/2+\ind{\varepsilon/2<\aerr F}$, so
$\mathbb E_k\aerr F\le\varepsilon/2+P_k<\varepsilon$ for all large $k$, by (1).
(b) $0\le\mathbb E_k\beta_\tau(F)\le\mathbb E_k\aerr F/\tau\to0$ by (a).
(c) If $\eta<\beta_\tau(F)$, then $\tau\eta<\tau\beta_\tau(F)\le\aerr F$, so the fraction is
nonnegative and at most the fraction of (1) at the tolerance $\tau\eta>0$.

(3)(a) Put $x_0=B^{-1}z$, so that $Bx_0=z$, and let $\phi$ be the bijection of $\Ycal^N$ that applies
$\iota$ at the positions $l$ with $(x_0)_l=1$, as in Step 1 of the proof of \cref{prop:frozen-values};
then $\WN(\phi(y)\mid x+x_0)=\WN(y\mid x)$. Since $B(x+x_0)=Bx+z$, the substitution $x\mapsto x+x_0$
maps $\Code F$ bijectively onto $\Code{F,z}$ and turns the condition $(B(x+x_0))_i=a$ into
$(Bx)_i=a+z_i$. Substituting $y\mapsto\phi(y)$ and then $x\mapsto x+x_0$, the inner sum of
$\err i{F,z}$ for the value $a$ becomes the inner sum of $\err iF$ for the value $a+z_i$. If $z_i=0$
this is $\err iF$; if $z_i=1$, the two arguments of each minimum are interchanged, and the symmetry
of $\min$ gives $\err iF$ again.
(b) By \cref{lem:succ-double}(c) and $\det\Kt=1$, $\Bk k$ is a unit, so by (a) the fraction is that of
(1).
\end{proof}

\section{Expected ranks}\label{sec:variance}

This section studies the configuration rank of a Kronecker product $P\otimes Q$ and proves the
two estimates on which the rank results rest: the integral of the variance term $\bvar Q$ is
controlled by the gain $\ner{A\otimes Q}-\ner Q$ when $A$ is a nonmonomial unit
(\cref{prop:first-var}), and for units $P$ and $Q$ the integral of the variance term $\gvar Q$ is
controlled by the two gains $\ner{P\otimes Q}-\ner Q$ and $\ner{P\otimes Q}-\ner P$
(\cref{prop:second-var}(3)), with a sharper bound for $P=Q$ (\cref{prop:second-var}(2)). For powers the gains are increments of the integrated
profile (\cref{lem:succ-double}).

Throughout, $K$ is a field. For matrices $P$ on a finite set $D$ and $Q$ on a finite set $E$, the
\emph{Kronecker product} $P\otimes Q$ is the matrix on $D\times E$ with entries
$(P\otimes Q)_{(i,x),(j,y)}=P_{ij}Q_{xy}$; it satisfies
$(P\otimes Q)(P'\otimes Q')=PP'\otimes QQ'$, a Kronecker product of units is a unit, and
$(P\otimes Q)^{-1}=P^{-1}\otimes Q^{-1}$ for units $P$ and $Q$. For a bijection $e\colon D'\to D$
we write $P^e$ for the matrix of \cref{prop:cfg-rank}(1)(g). Blocks $\Blk Y=D\times Y$ are those of
\cref{def:jump-defect}. Rows $S_i$ and columns $S^y$ of a set $S\subseteq D\times E$ are those
of \cref{def:setfun}.

\subsection{Direct sums and reindexing}\label{sec:reindex}

For $j\in D$ let $L_j\colon K^E\to K^{D\times E}$ place a vector in the row $j$:
$(L_jw)(i,y)=w(y)$ if $i=j$ and $0$ otherwise. Each $L_j$ is injective with $L_je_y=e_{(j,y)}$, and
since the images of different $L_j$ are supported on different rows, the span of
$\bigcup_{j\in J}L_j(U_j)$ has dimension $\sum_{j\in J}\dim\spn U_j$ for sets $U_j\subseteq K^E$ and
$J\subseteq D$. For a unit $P$ on $D$ the injective map $\Phi=P^{-1}\otimes1$ sends the column of
$P\otimes Q$ at $(j,y)$ to $L_jQ_y$, because $(P^{-1}\otimes1)(P\otimes Q)=1\otimes Q$, and it maps
$\spn\{e_p:p\in\Blk S\}$ into itself, hence onto itself, for every $S\subseteq E$.

For a finite set $\sigma$ and a family $C=(C_j)_{j\in\sigma}$ of matrices on $\nset{c_j}$ we write
$C^{\otimes\sigma}$ for its matrix in the sense of \cref{def:mixed}, on the words on $\sigma$. The
entries are products over $\sigma$, so $C^{\otimes\sigma}C'^{\otimes\sigma}=(CC')^{\otimes\sigma}$
with $(CC')_j=C_jC'_j$ and $1^{\otimes\sigma}=1$; hence $C^{\otimes\sigma}$ is a unit when every $C_j$
is. In particular, for the matrices $\Pf S$ of \cref{def:mixed}, $\Pf S$ is a unit for every finite
$S$ when every $A_i$ is, and the set of words on $S$ is nonempty when every $d_i\ge1$. Comparing entries, the following matrices arise from
one another by reindexing rows and columns along one bijection: $C^{\otimes\sigma}$ and
$(C_{e(j)})_{j\in\omega}^{\otimes\omega}$ for a bijection $e\colon\omega\to\sigma$;
$C^{\otimes\sigma}$ and $(C|_\omega)^{\otimes\omega}\otimes(C|_{\omega'})^{\otimes\omega'}$ when $\sigma$ is
the disjoint union of $\omega$ and $\omega'$, along the restriction of words; $\Pf{\{i\}}$ and $A_i$;
$\Pf{\nset k}$ and the matrix $B$ of \cref{def:mixed}, along $\nu$; $Q\otimes P$ and $P\otimes Q$,
along $(y,i)\mapsto(i,y)$; and $P^e\otimes Q$ and $P\otimes Q$. Since $\ner{C^e}=\ner C$
(\cref{prop:cfg-rank}(2)(j)), all these matrices have the same normalised profile; in particular
$\ner B=\ner{\Pf{\nset k}}$, $\ner{\Pf{S\cup T}}=\ner{\Pf S\otimes\Pf T}$ for disjoint $S$ and $T$,
$\ner{\Pf{T\cup\{i\}}}=\ner{A_i\otimes\Pf T}$ for $i\notin T$, $\ner{Q\otimes P}=\ner{P\otimes Q}$
and $\ner{P^e\otimes Q}=\ner{P\otimes Q}$.

\subsection{Linear algebra of a product}\label{sec:variance-product}

The configuration rank of $P\otimes Q$ on a block $\Blk S$ splits along the rows of the product
when $P$ is a unit: the map $P^{-1}\otimes1$ of \cref{sec:reindex} turns the columns of $P\otimes Q$
into copies of columns of $Q$ placed in single rows.

\begin{proposition}\label{prop:slices}
Let $D$ and $E$ be finite sets, $P$ a matrix on $D$ and $Q$ a matrix on $E$.
\begin{enumerate}[label=(\alph*)]
\item If $P$ is a unit, then for every $S\subseteq E$ and every $T\subseteq D\times E$,
\[
\cfg{P\otimes Q}(\Blk S,T)=\sum_{i\in D}\cfg Q(S,T_i).
\]
\item If $P$ and $Q$ are units, then for every $S\subseteq D\times E$ and every
$T\subseteq E$,
\[
\cfg{P\otimes Q}(S,\Blk T)=\sum_{i\in D}\cfg Q(S_i,T).
\]
\item If $P$ is a unit and $t\in\R$, then for every $S\subseteq E$, with $\er{P\otimes Q}$ and
$\er Q$ taken at $t$,
\[
\er{P\otimes Q}(\Blk S)=\card D\,\er Q(S).
\]
In particular, for $d\in\N$ and a unit $d\times d$ matrix $A$, $\er{A\otimes Q}(\nset d\times
S)=d\,\er Q(S)$.
\item If $P$ is a unit, $D\ne\varnothing$, $0\le s\le1$ and $0\le t\le1$, then
$\ner Q(s,t)\le\ner{P\otimes Q}(s,t)$. In particular, $\ner Q(s,t)\le\ner{A\otimes Q}(s,t)$ for
$A$ as in (c) with $d>0$.
\item If $Q$ is a unit, $E\ne\varnothing$, $0\le s\le1$ and $0\le t\le1$, then
$\ner P(s,t)\le\ner{P\otimes Q}(s,t)$.
\item Let $\tau$ be a set, $d\colon\tau\to\N$ and $A_i$ a unit matrix on $\nset{d_i}$ over $K$ with
$d_i\ge1$ for every $i\in\tau$, and let $\Pf S$ be the matrix of the family $(A_i)_{i\in S}$. If
$S\subseteq S'$ are finite subsets of $\tau$, $0\le s\le1$ and $0\le t\le1$, then
$\ner{\Pf S}(s,t)\le\ner{\Pf{S'}}(s,t)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\Phi=P^{-1}\otimes1$ and $L_j$ be as in \cref{sec:reindex}. The span whose dimension is
$\cfg{P\otimes Q}(\Blk S,T)$ is the sum of $\spn\{e_p:p\in\Blk S\}$ and of the span of the columns of
$P\otimes Q$ on $T$. The injective map $\Phi$ preserves dimensions, maps the first span onto itself,
which is the span of $\bigcup_{j\in D}L_j(\{e_y:y\in S\})$, and maps the column at $(j,y)\in T$, that
is, with $y\in T_j$, to $L_jQ_y$. Hence $\cfg{P\otimes Q}(\Blk S,T)$ is the dimension of the span of
$\bigcup_{j\in D}L_j\bigl(\{e_y:y\in S\}\cup\{Q_y:y\in T_j\}\bigr)$, which is
$\sum_{j\in D}\cfg Q(S,T_j)$.

(b) $P\otimes Q$ is a unit with inverse $P^{-1}\otimes Q^{-1}$. By the exchange identity of
\cref{prop:cfg-rank}(1)(f), then (a) for $P^{-1}$ and $Q^{-1}$, and the exchange identity for $Q$,
\[
\cfg{P\otimes Q}(S,\Blk T)=\cfg{P^{-1}\otimes Q^{-1}}(\Blk T,S)
=\sum_{i\in D}\cfg{Q^{-1}}(T,S_i)=\sum_{i\in D}\cfg Q(S_i,T).
\]

(c) By \cref{def:cfg} and (a), $\er{P\otimes Q}(\Blk S)$ is the average at $t$ over
$T\subseteq D\times E$ of $\sum_{i\in D}\cfg Q(S,T_i)$, which is $\card D\,\er Q(S)$ by
\cref{lem:bern-split}(3)(g).

(d) Put $n_1=\card D>0$. For $0\le t\le1$ the function $F=\er{P\otimes Q}$ is submodular by
\cref{prop:cfg-rank}(2)(a). For the mean $M$ of \cref{def:interp} for $F$ at $s$,
\cref{lem:interp}(1) and (3) give $\bern sE[S'\mapsto F(\Blk{S'})]=M(\varnothing)\le M(E)=\Bern sF$,
and by (c) the left side is $n_1\Bern s\er Q$. If $E$ is empty both profiles are $0$; otherwise
divide by $n_1\card E>0$.

(e) By (d) with the unit $Q$ on the nonempty set $E$ as the first factor,
$\ner P(s,t)\le\ner{Q\otimes P}(s,t)=\ner{P\otimes Q}(s,t)$ (\cref{sec:reindex}).

(f) By \cref{sec:reindex}, $\ner{\Pf{S'}}=\ner{\Pf S\otimes\Pf{S'\setminus S}}$, and
$\Pf{S'\setminus S}$ is a unit on a nonempty set of words; apply (e).
\end{proof}

The next lemma measures how much the rank grows when only part $Y\times\{x\}$ of a further block is
added. For a row $j$ let $Z_j$ be the span of the coordinate vectors on $S$ and the columns of $Q$ on
$T_j$; the rows $j$ in the set $G$ below are those for which $e_x$ is not zero in the quotient
$K^E/Z_j$. After $P^{-1}\otimes1$ is applied, the added vector $e_{(i,x)}$ has the row
$(P^{-1})_{ji}e_x$ at $j$, so modulo the old span it is the vector $\bigl((P^{-1})_{ji}\bigr)_{j\in G}$
in the sum of the lines spanned by the images of $e_x$ in these quotients, and the gain is at least
the rank of these vectors for $i\in Y$.

\begin{lemma}\label{lem:partial-block}
Let $D$ and $E$ be finite sets, $P$ a unit matrix on $D$ and $Q$ a matrix on $E$. Let $x\in E$,
$S\subseteq E$, $T\subseteq D\times E$, $Y\subseteq D$, and
\[
G=\{j\in D:\cfg Q(S+x,T_j)=\cfg Q(S,T_j)+1\}.
\]
Then
\[
\rk P^{-1}[G,Y]+\cfg{P\otimes Q}(\Blk S,T)\le\cfg{P\otimes Q}\bigl(\Blk S\cup(Y\times\{x\}),T\bigr).
\]
\end{lemma}

\begin{proof}
For $j\in G$, $e_x\notin Z_j$ by \cref{prop:cfg-rank}(1)(c), so there is a linear functional
$\phi_j$ on $K^E$ with $\phi_j(e_x)=1$ and $\phi_j(Z_j)=0$. Let $\pi\colon K^{D\times E}\to K^G$,
$\pi(v)_j=\phi_j\bigl(v(j,\cdot)\bigr)$, where $v(j,\cdot)$ is the row $y\mapsto v(j,y)$. Let $W$ be
the span of the configuration family of $P\otimes Q$ for $(\Blk S,T)$ and
$U=\spn\{e_{(i,x)}:i\in Y\}$; the span for $(\Blk S\cup(Y\times\{x\}),T)$ is $W+U$. Let
$\Phi=P^{-1}\otimes1$.

First, $\Phi(W)\subseteq\ker\pi$: by the proof of \cref{prop:slices}(a), $\Phi(W)$ is spanned by the
vectors $L_{j'}w$ with $w\in\{e_y:y\in S\}\cup\{Q_z:z\in T_{j'}\}$, whose row at $j\in G$ is $w\in Z_j$
if $j=j'$ and $0$ otherwise. Second, the row of $\Phi e_{(i,x)}$ at $j$ is $(P^{-1})_{ji}e_x$, so
$\pi(\Phi e_{(i,x)})$ is the column of $P^{-1}[G,Y]$ at $i\in Y$, and
$\dim\pi(\Phi(U))=\rk P^{-1}[G,Y]$. The map $\Phi$ is injective, and for a linear map $L$ and
subspaces $U_0\subseteq\ker L$ and $U'$ we have $\dim U_0+\dim L(U')\le\dim(U_0+U')$, by the
dimension formula and rank and nullity of $L$ on $U'$. With $U_0=\Phi(W)$, $U'=\Phi(U)$ and $L=\pi$,
\[
\rk P^{-1}[G,Y]+\dim W\le\dim\bigl(\Phi(W)+\Phi(U)\bigr)=\dim(W+U).\qedhere
\]
\end{proof}

\subsection{The first variance term}\label{sec:variance-first}

Here $A$ is a unit $d\times d$ matrix that is not monomial and $Q$ is an arbitrary matrix on a
finite set $E$. When a block $\Blk{\{x\}}=\nset d\times\{x\}$ is added to $\Blk S$ only in a random
part $Y\times\{x\}$, \cref{lem:partial-block} bounds the gain below by the rank of a random set of
columns of rows of $A^{-1}$. Since some column of $A^{-1}$ has two nonzero entries, the average of
this rank exceeds the linear interpolation by a multiple of $\mg Q(x,S)(1-\mg Q(x,S))$
(\cref{prop:strict-gain}(3)); through \cref{prop:block-sum} this yields \cref{prop:first-var}.

\begin{proposition}\label{prop:strict-gain}
\begin{enumerate}
\item Let $G$ be a finite set, $d\in\N$, $M$ a matrix over $K$ with rows indexed by $G$ and columns
indexed by $\nset d$, and suppose that $\rk M=\card G$. Let $c$ be the number of $i\in\nset d$ for
which the column of $M$ at $i$ is nonzero. Then for $0\le s\le1$,
\[
s\card G+s(1-s)\,\ind{\card G<c}\le\bern s{\nset d}\bigl[Y\mapsto\rk M[G,Y]\bigr].
\]
\item \begin{enumerate}
\item Let $n\in\N$ and let $P$ be a monomial $n\times n$ matrix over $K$. Then $P^{-1}$ is
monomial.
\item Let $d\in\N$ and let $A$ be a $d\times d$ matrix over $K$ that is not monomial. Then
$d>0$.
\item If moreover $A$ is a unit, then every column of $A^{-1}$ is nonzero, and some column of
$A^{-1}$ has two nonzero entries: there are $i,j,j'\in\nset d$ with $j\ne j'$,
$(A^{-1})_{ji}\ne0$ and $(A^{-1})_{j'i}\ne0$.
\item If $A$ is a $d\times d$ unit over $K$, then there is a permutation $\sigma$ of $\nset d$ with
$(A^{-1})_{\sigma(i),i}\ne0$ for every $i\in\nset d$.
\end{enumerate}
\item Let $d\in\N$, let $A$ be a unit $d\times d$ matrix over $K$ that is not monomial, and let $Q$
be a matrix on a finite set $E$. Let $x\in E$ and $S\subseteq E$ with $x\notin S$, and let
$0\le s\le1$ and $0\le t\le1$. Let $F=\er{A\otimes Q}$ at $t$, a function on the subsets of
$\nset d\times E$, and let $\dfc x$ be the excess of \cref{def:jump-defect} for $F$ at $s$. With
$z=\mg Q(x,S)$ at $t$,
\[
s(1-s)\,z(1-z)\le\dfc x(\Blk S).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The function $\phi(Y)=\rk M[G,Y]$ on the subsets of $\nset d$ is the dimension of the span of the
columns on $Y$, so it is increasing and, by the dimension formula, submodular, with
$\phi(\varnothing)=0$ and $\phi(\nset d)=\card G$. If $c\le\card G$, the claim is
\cref{lem:one-block}(3)(a). Otherwise choose $\card G$ linearly independent columns; they are nonzero,
so some nonzero column $i_0$ lies outside them, and $\phi(\nset d-i_0)=\card G$. By
\cref{lem:bern-split}(1)(g) with $D=\nset d-i_0$ and $x=i_0$,
$\bern s{\nset d}\phi=s\,\bern sD[Y\mapsto\phi(Y+i_0)]+(1-s)\,\bern sD\phi$. By
\cref{lem:one-block}(3)(a), $\bern sD\phi\ge s\card G$, and, for the submodular function
$Y\mapsto\phi(Y+i_0)-\phi(\{i_0\})$ with $\phi(\{i_0\})=1$, $\bern sD[Y\mapsto\phi(Y+i_0)]\ge1+s(\card G-1)$.
Hence $\bern s{\nset d}\phi\ge s\bigl(s\card G+1-s\bigr)+(1-s)s\card G=s\card G+s(1-s)$.

(2) (a) Row $i$ of $P$ has its nonzero entry $w_i$ in a column $\sigma(i)$, and $\sigma$ is injective
since every column has one nonzero entry, hence a permutation. The matrix with the entry
$w_k^{-1}$ at $(\sigma(k),k)$ and $0$ elsewhere is a right inverse of $P$, so it is $P^{-1}$, and it
is monomial. (b) For $d=0$ the conditions of \cref{def:monomial} hold vacuously. (c) A zero column
$i$ of $A^{-1}$ would give $(AA^{-1})_{ii}=0$, and a zero row would contradict $A^{-1}A=1$. If no
column had two nonzero entries, let $\tau(i)$ be the row of the nonzero entry of column $i$; every
row $j$ has a nonzero entry, in a column $i$ with $\tau(i)=j$, so $\tau$ is surjective, hence a
bijection; then row $j$ has its only nonzero entry in the column $\tau^{-1}(j)$, $A^{-1}$ would be
monomial, and by (a) so would $A=(A^{-1})^{-1}$. (d) The determinant of $A^{-1}$ is nonzero, so some
term $\pm\prod_i(A^{-1})_{\sigma(i),i}$ of its expansion over permutations is nonzero.

(3) Write $R=\cfg{A\otimes Q}$ and $\chi(T')=\cfg Q(S+x,T')-\cfg Q(S,T')$ for $T'\subseteq E$. As
$x\notin S$, $\bern tE\chi=\mg Q(x,S)=z$ by \cref{prop:cfg-rank}(2)(c). For $T\subseteq\nset d\times E$
let $G(T)=\{j:\chi(T_j)=1\}$; as $\chi$ takes the values $0$ and $1$ (\cref{prop:cfg-rank}(1)(c)),
$\card{G(T)}=\sum_j\chi(T_j)$, and \cref{prop:slices}(a) with $\Blk S\cup\Blk{\{x\}}=\Blk{(S+x)}$
gives $R(\Blk S\cup\Blk{\{x\}},T)-R(\Blk S,T)=\card{G(T)}$.

Step 1, fixed $T$. Let $M=A^{-1}[G(T),\nset d]$; its rows are rows of a unit, so
$\rk M=\card{G(T)}$, and let $c(T)$ be the number of its nonzero columns. By
\cref{lem:partial-block} for $P=A$ and by (1),
\[
s(1-s)\ind{\card{G(T)}<c(T)}
\le\bern s{\nset d}\bigl[Y\mapsto R(\Blk S\cup(Y\times\{x\}),T)-R(\Blk S,T)\bigr]
-s\bigl(R(\Blk S\cup\Blk{\{x\}},T)-R(\Blk S,T)\bigr).
\]

Step 2, averaging over $T$. Since $F(X)=\bern t{\nset d\times E}[T\mapsto R(X,T)]$, exchanging the
averages (\cref{lem:bern-split}(1)(e)) shows that $\dfc x(\Blk S)$ is the average over $T$ at $t$ of
the right side of Step 1. Take $\sigma$ of (2)(d) and, by (2)(c), $i_0$ and $j'\ne\sigma(i_0)$ with
$(A^{-1})_{j'i_0}\ne0$. The columns $\sigma^{-1}(j)$, $j\in G(T)$, of $M$ are nonzero, so
$c(T)\ge\card{G(T)}$, and if $j'\in G(T)$ and $\sigma(i_0)\notin G(T)$, the column $i_0$ is a further
nonzero column. The rows $T_{j'}$ and $T_{\sigma(i_0)}$ are independent with the averages of
$\chi$ equal to $z$ (\cref{lem:bern-split}(3)(g)), so this event has average $z(1-z)$, and by
\cref{lem:bern-split}(1)(f) the claim follows.
\end{proof}

\begin{proposition}\label{prop:first-var}
Let $d\in\N$, let $A$ be a unit $d\times d$ matrix over $K$ that is not monomial, and let $Q$ be a
matrix on a finite set $E$.
\begin{enumerate}[label=(\alph*)]
\item For $0\le s\le1$, $0\le t\le1$ and $0\le\delta\le1$,
\[
\frac\delta d\,s(1-s)^{d-1}\bvar Q\bigl((1-\delta)s,t\bigr)
-\delta\Bigl(\mgain Q\bigl((1-\delta)s,t\bigr)-\mgain Q\bigl((1-\delta)s+\delta,t\bigr)\Bigr)
\le\ner{A\otimes Q}(s,t)-\ner Q(s,t).
\]
\item For $0\le t\le1$, $0<\eta\le1/2$ and $0<\delta\le\eta/2$,
\[
\int_0^1\bvar Q(u,t)\,du\le\frac\eta2+\frac{d\,2^{d-1}}{\eta^d}
\Biggl(\frac1\delta\int_0^1\bigl(\ner{A\otimes Q}(s,t)-\ner Q(s,t)\bigr)\,ds+\delta\Biggr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \cref{prop:strict-gain}(2)(c), some column of $A^{-1}$ has two nonzero entries, so $d\ge2$
and $s(1-s)^{d-1}\le s(1-s)$. If $E$ is empty, then $\bvar Q$, $\mgain Q$, $\ner Q$ and
$\ner{A\otimes Q}$ vanish by the convention on division by zero, and both sides are $0$. Let $E$ be
nonempty, put $n=\card E$, $u=(1-\delta)s\in[0,1]$, $F=\er{A\otimes Q}$ at $t$, and let $\jmp x$ and
$\dfc x$ be the jump and the excess of \cref{def:jump-defect} for $F$ at $s$, all gains being taken
at $t$. For $x\in E$ and $S''\subseteq E$ with $x\notin S''$, \cref{prop:slices}(c) gives
\[
\jmp x(\Blk{S''})=F(\Blk{(S''+x)})-F(\Blk{S''})=d\bigl(\er Q(S''+x)-\er Q(S'')\bigr)=d\,\mg Q(x,S''),
\]
and with \cref{prop:strict-gain}(3) and $\mg Q(x,S'')\in[0,1]$ (\cref{prop:cfg-rank}(2)(c)),
$(\dfc x-\jmp x)(\Blk{S''})\ge s(1-s)^{d-1}\mg Q(x,S'')(1-\mg Q(x,S''))-d\,\mg Q(x,S'')$.
Average over $S''$ on $E-x$, at $u$ for this inequality and at $u+\delta$ for the identity. The
function $S\mapsto\mg Q(x,S)$ is unchanged when $x$ is erased from $S$, because a discrete
derivative at $x$ does not depend on the membership of $x$ (\cref{lem:bern-split}(5)(a)); by \cref{lem:bern-split}(2)(d) its averages
on $E-x$ and on $E$ coincide. Hence
\begin{multline*}
s(1-s)^{d-1}\bern uE\bigl[\mg Q(x,\cdot)(1-\mg Q(x,\cdot))\bigr]-d\,\bern uE\mg Q(x,\cdot)
+d\,\bern{u+\delta}E\mg Q(x,\cdot)\\
\le\bern u{E-x}\bigl[S''\mapsto(\dfc x-\jmp x)(\Blk{S''})\bigr]
+\bern{u+\delta}{E-x}\bigl[S''\mapsto\jmp x(\Blk{S''})\bigr].
\end{multline*}
Summing over $x\in E$ and using \cref{def:gains}, the left sides add up to
$n\bigl(s(1-s)^{d-1}\bvar Q(u,t)-d\,\mgain Q(u,t)+d\,\mgain Q(u+\delta,t)\bigr)$. The function $F$
is submodular by \cref{prop:cfg-rank}(2)(a), so by \cref{prop:block-sum} $\delta$ times the sum of the right
sides is at most $\Bern sF-\bern sE[S'\mapsto F(\Blk{S'})]$. By \cref{def:cfg},
$\Bern sF=dn\,\ner{A\otimes Q}(s,t)$, and by \cref{prop:slices}(c),
$\bern sE[S'\mapsto F(\Blk{S'})]=d\,\Bern s\er Q=dn\,\ner Q(s,t)$. Therefore
\[
\delta n\Bigl(s(1-s)^{d-1}\bvar Q(u,t)-d\,\mgain Q(u,t)+d\,\mgain Q(u+\delta,t)\Bigr)
\le dn\bigl(\ner{A\otimes Q}(s,t)-\ner Q(s,t)\bigr),
\]
and dividing by $dn>0$ gives (a).

(b) Again $d>0$, and $\delta\le\eta/2\le1/4$, so $0<\delta<1$. All functions of $s$ below are
continuous by \cref{prop:cfg-rank}(2)(h), hence integrable on bounded intervals. Put
\[
\varepsilon=\int_0^1\bigl(\ner{A\otimes Q}(s,t)-\ner Q(s,t)\bigr)\,ds,\qquad
J=\int_0^1s(1-s)^{d-1}\bvar Q\bigl((1-\delta)s,t\bigr)\,ds,
\]
and $I_1=\int_0^{1-\delta}\mgain Q(u,t)\,du$, $I_2=\int_\delta^1\mgain Q(u,t)\,du$. Integrating (a)
over $s\in[0,1]$ and substituting $u=(1-\delta)s$ and $u=(1-\delta)s+\delta$ in the two integrals of
$\mgain Q$ gives
\[
\frac\delta dJ-\frac{\delta}{1-\delta}\,(I_1-I_2)\le\varepsilon .
\]
Since $0\le\mgain Q\le1$ on $[0,1]$ (\cref{prop:cfg-rank}(2)(f)),
$I_1-I_2=\int_0^\delta\mgain Q-\int_{1-\delta}^1\mgain Q\le\delta$. By \cref{prop:slices}(d),
$\varepsilon\ge0$. Multiplying by $1-\delta$ we get
$\frac\delta d(1-\delta)J\le(1-\delta)\varepsilon+\delta(I_1-I_2)\le\varepsilon+\delta^2$, that is,
\[
(1-\delta)J\le d\Bigl(\frac\varepsilon\delta+\delta\Bigr).
\]
Let $a=\eta/(1-\delta)$ and $a'=(1-\eta)/(1-\delta)$. Then $\eta\le a\le a'\le1$, and
$a'\le1-\eta/2$, because $1-\eta\le(1-\delta)(1-\eta/2)$ is equivalent to $\delta(1-\eta/2)\le\eta/2$,
which holds as $\delta\le\eta/2$. The substitution $u=(1-\delta)s$ gives
\[
\int_\eta^{1-\eta}\bvar Q(u,t)\,du=(1-\delta)\int_a^{a'}\bvar Q\bigl((1-\delta)s,t\bigr)\,ds .
\]
For $s\in[a,a']$ we have $s\ge\eta$ and $1-s\ge\eta/2$, so $s(1-s)^{d-1}\ge\eta(\eta/2)^{d-1}$, and
$\bvar Q((1-\delta)s,t)\ge0$ by \cref{prop:cfg-rank}(2)(f) since $(1-\delta)s\in[0,1]$. The integrand of
$J$ is nonnegative on $[0,1]$, so its integral over $[a,a']$ is at most $J$. Hence
\[
\eta\Bigl(\frac\eta2\Bigr)^{d-1}\int_\eta^{1-\eta}\bvar Q(u,t)\,du
\le(1-\delta)\int_a^{a'}s(1-s)^{d-1}\bvar Q\bigl((1-\delta)s,t\bigr)\,ds\le(1-\delta)J
\le d\Bigl(\frac\varepsilon\delta+\delta\Bigr).
\]
As $d\ge1$, $\eta(\eta/2)^{d-1}=\eta^d/2^{d-1}$, so
$\int_\eta^{1-\eta}\bvar Q(u,t)\,du\le\frac{d\,2^{d-1}}{\eta^d}(\varepsilon/\delta+\delta)$. Finally
$\bvar Q\le1/4$ on $[0,1]$ by \cref{prop:cfg-rank}(2)(f), so each of the integrals over $[0,\eta]$ and
$[1-\eta,1]$ is at most $\eta/4$. Adding the three integrals gives (b).
\end{proof}

\subsection{The tensor square and the second variance term}\label{sec:variance-square}

For units $P$ on $D$ and $Q$ on $E$ we compare $f=\er{P\otimes Q}$ on the subsets of $D\times E$
with the sum $g$ of the values of $\er Q$ on the rows. The derivatives of $g$ are gains of $Q$ on
rows, and after exchange of the two factors those of $f$ are compared in the same way with gains of
$P$ on columns. A gain on a row and a gain on a column at the same point depend on disjoint
parts of the random set, and the resulting independence produces $\gvar Q$. For $P=Q$ the two
comparisons coincide, which gives the sharper bound of \cref{prop:second-var}(2). For
$S\subseteq D\times E$ we write $S^\top=\{(y,i):(i,y)\in S\}\subseteq E\times D$.

\begin{proposition}\label{prop:second-var}
\begin{enumerate}
\item Let $D$ and $E$ be finite sets.
\begin{enumerate}
\item For every real function $\varphi$ on the subsets of $E$, all $i\in D$, $y\in E$ and
$S\subseteq D\times E$,
$\gr{(i,y)}\bigl[S'\mapsto\sum_{j\in D}\varphi(S'_j)\bigr](S)=\gr y\varphi(S_i)$.
\item For all $S\subseteq D\times E$, $i\in D$ and $y\in E$,
$\bigl(S\cap(\{i\}\times(E-y))\bigr)_i=S_i-y$, $\bigl(S\cap((D-i)\times\{y\})\bigr)^y=S^y-i$ and
$(S^\top)_y=S^y$.
\item Let $D'$ and $E'$ be sets, $F$ a real function on the finite subsets of $D'\times E'$ and
$G$ a real function on those of $E'\times D'$ with $G(S^\top)=F(S)$ for every finite
$S\subseteq D'\times E'$. Then $\gr{(y,i)}G(S^\top)=\gr{(i,y)}F(S)$ for all $i\in D'$, $y\in E'$
and every finite $S\subseteq D'\times E'$.
\item If $P$ is a unit matrix on $D$, $Q$ a unit matrix on $E$ and $0\le t\le1$, then for every
$S\subseteq D\times E$, with all functions at $t$, $\sum_{i\in D}\er Q(S_i)\le\er{P\otimes Q}(S)$.
\item Let $D$ and $E$ be nonempty, $P$ a unit matrix on $D$, $Q$ a unit matrix on $E$,
$0\le t\le1$, $0<\eta<1$ and $0<\delta\le1-\eta$. Then, with all functions at $t$ and the averages
$\Bern s$ over the subsets of $D\times E$,
\begin{multline*}
\int_0^1\frac1{\card D\card E}\sum_{(i,y)\in D\times E}\Bern s\Bigl[S\mapsto
\bigl\lvert\gr{(i,y)}\er{P\otimes Q}(S)-\mg Q(y,S_i)\bigr\rvert\Bigr]\,ds\\
\le2\eta+2\delta+\frac2{\delta\eta}\int_0^1\bigl(\ner{P\otimes Q}(s,t)-\ner Q(s,t)\bigr)\,ds .
\end{multline*}
\item For every matrix $P$ on $D$, every matrix $Q$ on $E$ and all $s,t\in\R$, with all
functions at $t$,
\begin{multline*}
\sum_{i\in D}\sum_{y\in E}\bern s{D\times E}\Bigl[S\mapsto
\bigl\lvert\gr{(i,y)}\er{P\otimes Q}(S)-\mg P(i,S^y)\bigr\rvert\Bigr]\\
=\sum_{(y,i)\in E\times D}\bern s{E\times D}\Bigl[S'\mapsto
\bigl\lvert\gr{(y,i)}\er{Q\otimes P}(S')-\mg P(i,S'_y)\bigr\rvert\Bigr].
\end{multline*}
\end{enumerate}
\item Let $Q$ be a unit matrix on a finite set $E$, let $0\le t\le1$, $0<\eta<1$ and
$0<\delta\le1-\eta$. Then
\[
\int_0^1\gvar Q(u,t)\,du\le2\eta+2\delta+\frac2{\delta\eta}\int_0^1
\bigl(\ner{Q\otimes Q}(s,t)-\ner Q(s,t)\bigr)\,ds .
\]
\item Let $D$ and $E$ be nonempty finite sets, $n_1=\card D$, $n_2=\card E$, $P$ a matrix on $D$ and
$Q$ a matrix on $E$.
\begin{enumerate}
\item For $s,t\in\R$, with the gains at $t$,
\begin{multline*}
\frac1{n_1n_2}\sum_{i\in D}\sum_{y\in E}\bern s{D\times E}\Bigl[S\mapsto
\bigl(\mg Q(y,S_i)-\mg P(i,S^y)\bigr)^2\Bigr]\\
=\gvar Q(s,t)+\gvar P(s,t)+\bigl(\mgain Q(s,t)-\mgain P(s,t)\bigr)^2 .
\end{multline*}
\item Let $P$ and $Q$ be units, $0\le t\le1$, $0<\eta<1$ and $0<\delta\le1-\eta$, and put
\[
L_Q=\int_0^1\bigl(\ner{P\otimes Q}(s,t)-\ner Q(s,t)\bigr)\,ds,\qquad
L_P=\int_0^1\bigl(\ner{P\otimes Q}(s,t)-\ner P(s,t)\bigr)\,ds .
\]
Then $\int_0^1\gvar Q(u,t)\,du\le4\eta+4\delta+2(L_Q+L_P)/(\delta\eta)$.
\item Let $P$ and $Q$ be units, $0\le t\le1$, $\Delta\ge0$, and let $L_Q\le\Delta$ and
$L_P\le\Delta$ for $L_Q$ and $L_P$ as in (b). Then $\int_0^1\gvar Q(u,t)\,du\le12\,\Delta^{1/3}$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1)(a) Inserting or erasing $(i,y)$ changes only the row at $i$, by inserting or erasing $y$; in the
difference only the term $j=i$ remains. (b) Each identity compares memberships. (c) Transposition
commutes with insertion and erasure: $(S\pm(i,y))^\top=S^\top\pm(y,i)$.
(d) For fixed $S$ the function $T\mapsto\cfg{P\otimes Q}(S,T)$ is submodular
(\cref{prop:cfg-rank}(1)(b)). For its mean $M$ of \cref{def:interp}, with first factor $D$ and
parameter $t$, \cref{lem:interp}(1) and (3) give $M(\varnothing)\le M(E)=\er{P\otimes Q}(S)$, and by
\cref{prop:slices}(b), $M(\varnothing)=\bern tE\bigl[T'\mapsto\sum_{i\in D}\cfg Q(S_i,T')\bigr]
=\sum_{i\in D}\er Q(S_i)$.
(e) Put $f=\er{P\otimes Q}$ and $g(S)=\sum_{i\in D}\er Q(S_i)$ on the subsets of $\Omega=D\times E$,
at $t$, and $n_1=\card D$, $n_2=\card E$. We apply \cref{prop:int-compare}. By
\cref{prop:cfg-rank}(2)(a), $f$ is submodular and increasing; $g$ is submodular by
\cref{lem:submod-diff}(4) and (5); $g\le f$ by (d); and by (a) and \cref{prop:cfg-rank}(2)(c),
$\gr{(i,y)}g(S)=\mg Q(y,S_i)\in[0,1]$. The endpoint term vanishes: by \cref{prop:cfg-rank}(2)(d),
$f(\Omega)=g(\Omega)=n_1n_2$ and $f(\varnothing)=g(\varnothing)=tn_1n_2$. By
\cref{lem:bern-split}(3)(g), $\Bern sg=n_1\bern sE\er Q$, so
$\Bern s(f-g)/(n_1n_2)=\ner{P\otimes Q}(s,t)-\ner Q(s,t)$, and \cref{prop:int-compare} gives the
claim.
(f) $P\otimes Q$ is $Q\otimes P$ reindexed along $S\mapsto S^\top$ (\cref{sec:reindex}), so
$\er{Q\otimes P}(S^\top)=\er{P\otimes Q}(S)$ by \cref{prop:cfg-rank}(2)(j). By (c) and (b),
$\gr{(i,y)}\er{P\otimes Q}(S)=\gr{(y,i)}\er{Q\otimes P}(S^\top)$ and $\mg P(i,S^y)=\mg P(i,(S^\top)_y)$,
and \cref{lem:bern-split}(2)(f) for the transposition moves each average to $E\times D$.

Independence of a row gain and a column gain. Let $P$ and $Q$ be matrices on finite sets $D$ and
$E$, $s,t\in\R$, $i\in D$ and $y\in E$. A gain at $y$ ignores the membership of $y$
(\cref{lem:bern-split}(5)(a)), so by (1)(b), $\mg Q(y,S_i)$ depends only on $S\cap(\{i\}\times(E-y))$
and $\mg P(i,S^y)$ only on $S\cap((D-i)\times\{y\})$, two disjoint sets. By
\cref{lem:bern-split}(2)(c), (3)(f) and (3)(i), the average of the product of the two gains is
$\bern sE\mg Q(y,\cdot)\cdot\bern sD\mg P(i,\cdot)$. With
$\alpha^C_x=\bern s{D_C}[\mg C(x,\cdot)^2]$ and $\beta^C_x=\bern s{D_C}\mg C(x,\cdot)$ for a matrix
$C$ on a finite set $D_C$, expanding the square gives
\begin{equation}\label{eq:slice-square}
\bern s{D\times E}\Bigl[S\mapsto\bigl(\mg Q(y,S_i)-\mg P(i,S^y)\bigr)^2\Bigr]
=\alpha^Q_y+\alpha^P_i-2\beta^Q_y\beta^P_i .
\end{equation}

(2) If $E$ is empty, $\gvar Q$, $\ner Q$ and $\ner{Q\otimes Q}$ vanish and the claim is
$0\le2\eta+2\delta$. Let $n=\card E>0$, take all functions at $t$, let $\Bern s$ average over the
subsets of $E\times E$, and put $Z_{iy}=\gr{(i,y)}\er{Q\otimes Q}$ and
$\Theta(s)=n^{-2}\sum_{i,y}\Bern s\bigl[S\mapsto\abs{Z_{iy}(S)-\mg Q(y,S_i)}\bigr]$. By (1)(e) for
$P=Q$, $\int_0^1\Theta$ is at most the right side, and $\gvar Q(\cdot,t)$ and $\Theta$ are continuous
(\cref{prop:cfg-rank}(2)(h), \cref{lem:bern-split}(5)(c)); it suffices to show
$\gvar Q(s,t)\le\Theta(s)$ for $0\le s\le1$. By (1)(f) for $P=Q$, exchanging the names of the
indices, $\sum_{i,y}\Bern s\bigl[\abs{Z_{iy}-\mg Q(i,S^y)}\bigr]=n^2\Theta(s)$. For $X,Y\in[0,1]$ and
real $Z$, $(X-Y)^2\le\abs{X-Y}\le\abs{Z-X}+\abs{Z-Y}$; with $X=\mg Q(y,S_i)$ and $Y=\mg Q(i,S^y)$, in
$[0,1]$ by \cref{prop:cfg-rank}(2)(c), and $Z=Z_{iy}(S)$, averaging and summing gives
$\sum_{i,y}\Bern s\bigl[(\mg Q(y,S_i)-\mg Q(i,S^y))^2\bigr]\le2n^2\Theta(s)$. By
\eqref{eq:slice-square} with $P=Q$ and \cref{def:gains}, the left side is
$2n\sum_x\alpha_x-2(\sum_x\beta_x)^2=2n^2\gvar Q(s,t)$, where $\alpha_x=\alpha^Q_x$ and
$\beta_x=\beta^Q_x$.

(3)(a) With $a_Q=\sum_y\alpha^Q_y$, $b_Q=\sum_y\beta^Q_y$, $a_P=\sum_i\alpha^P_i$ and
$b_P=\sum_i\beta^P_i$, \eqref{eq:slice-square} makes the left side
$a_Q/n_2+a_P/n_1-2(b_Q/n_2)(b_P/n_1)$, and by \cref{def:gains} $\mgain Q(s,t)=b_Q/n_2$,
$\gvar Q(s,t)=a_Q/n_2-(b_Q/n_2)^2$ and likewise for $P$; expanding the square gives the identity.
(b) For $0\le s\le1$, $\gvar P(s,t)=\avg{(\mg P-\mgain P(s,t))^2}s\ge0$ by \cref{lem:bern-split}(1)(c),
(f) and (h), so (a) gives $n_1n_2\gvar Q(s,t)\le\sum_{i,y}\bern s{D\times E}[(\mg Q(y,S_i)-\mg P(i,S^y))^2]$.
As in (2), with $X=\mg Q(y,S_i)$, $Y=\mg P(i,S^y)$ and $Z=\gr{(i,y)}\er{P\otimes Q}(S)$, this and
(1)(f) give $\gvar Q(s,t)\le\Theta_1(s)+\Theta_2(s)$, where $\Theta_1$ and $\Theta_2$ are the
integrands of (1)(e) for the pair $(P,Q)$ on $(D,E)$ and for $(Q,P)$ on $(E,D)$. Integrating and
applying (1)(e) twice gives the bound with $L_Q$ and $\int_0^1(\ner{Q\otimes P}-\ner P)$, which is
$L_P$ as $\ner{Q\otimes P}=\ner{P\otimes Q}$ (\cref{sec:reindex}).
(c) Put $q=\int_0^1\gvar Q(u,t)\,du$; by (b), $q\le4\eta+4\delta+4\Delta/(\delta\eta)$. If $\Delta=0$
and $q>0$, the choice $\eta=\delta=\min(1/2,q/16)$ gives $q\le q/2$, which is impossible. If
$0<\Delta\le1/8$, the choice $\eta=\delta=\Delta^{1/3}\le1/2$ gives $q\le12\Delta^{1/3}$. If
$\Delta>1/8$, then by \cref{prop:cfg-rank}(2)(i), (f), $\gvar Q\le b(1-b)\le1/4$ on $[0,1]$ with
$b=\mgain Q$, so $q\le1/4<12\Delta^{1/3}$.
\end{proof}

\subsection{Powers and the integrated profile}\label{sec:variance-powers}

For $Q=\Wk k$ the reindexings $\consE$ and $\appE$ of \cref{def:words} identify $\Wk{k+1}$ with
$A\otimes\Wk k$ and $\Wk{k+k}$ with $\Wk k\otimes\Wk k$, so the gains in
\cref{prop:first-var,prop:second-var} are increments of $\Ik k(t)$.

\begin{lemma}\label{lem:succ-double}
Let $d,k\in\N$ and let $A$ be a $d\times d$ matrix over $K$.
\begin{enumerate}[label=(\alph*)]
\item For $a,b\in\nset d$ and words $x,y$ of length $k$,
$(\Wk{k+1})_{\consE(a,x),\consE(b,y)}=(A\otimes\Wk k)_{(a,x),(b,y)}$, and for words $x,y,x',y'$ of
length $k$, $(\Wk{k+k})_{\appE(x,x'),\appE(y,y')}=(\Wk k\otimes\Wk k)_{(x,x'),(y,y')}$.
\item For all $s,t\in\R$,
$\ner{k+1}(s,t)=\ner{A\otimes\Wk k}(s,t)$, $\ner{k+k}(s,t)=\ner{\Wk k\otimes\Wk k}(s,t)$ and
$\ner k(s,t)=\ner{\Bk k}(s,t)$.
\item If $A$ is a unit, then $\Wk k$ and $\Bk k$ are units.
\item For $0\le t\le1$, $\Ik k(t)\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{def:kronpow} the entries are products over the positions of the words. For the first
identity separate the factor $A_{ab}$ at position $0$ from the product over the other $k$
positions, which is $(\Wk k)_{x,y}$; for the second split $\nset{k+k}$ into $\nset k$ and $k+\nset k$.

(b) By (a), $\Wk{k+1}$ reindexed along $\consE$ is $A\otimes\Wk k$ and $\Wk{k+k}$ reindexed along
$\appE$ is $\Wk k\otimes\Wk k$, and $\Bk k$ is $\Wk k$ reindexed along $x'\mapsto\wrd(x')$; such a
reindexing does not change $\ner C$ (\cref{prop:cfg-rank}(2)(j)), and $\ner k=\ner{\Wk k}$ by
\cref{def:words}.

(c) By induction on $k$: $\Wk0$ is the $1\times1$ matrix $(1)$, and if $\Wk k$ is a unit, so is
$A\otimes\Wk k$, hence by (a) its reindexing $\Wk{k+1}$. The matrix $\Bk k$ is a reindexing of
$\Wk k$.

(d) By \cref{prop:cfg-rank}(2)(f), (h), $\ner k(s,t)\le1$ for $s\in[0,1]$ and $\ner k$ is continuous
in $s$; integrate over $[0,1]$.
\end{proof}

\subsection{Two sampling schemes}\label{sec:rank-sampling}\label{sec:rank}

This subsection collects the facts on the two sampling schemes that the statements on ranks share.
\Cref{prop:ordinary-rank} writes the Bernoulli average of $\sr B$ through the configuration rank and
the deficit $\min(a,b)-\Eab ab\sr B/n$ through the profile $\ner B$, and \cref{prop:abs-err} turns a
bound on the deficit into bounds on the mean absolute error under both schemes. In an average over
pairs of subsets of $\nset n$ we write an expression in $I$ and $J$ in the place of the function;
thus $\Eab ab\sr B$ is $\Eab ab$ of $(I,J)\mapsto\sr B(I,J)$. For a statement $\Phi(S)$ about a
subset $S$, $\bern sD\ind{\Phi}$ is the subset average of $S\mapsto\ind{\Phi(S)}$.

\begin{lemma}\label{lem:by-size}
Let $n\in\N$ and let $f,g$ be real functions on pairs of subsets of $\nset n$.
\begin{enumerate}
\item For a finite set $D$, a real function $\varphi$ on the subsets of $D$ and $s\in\R$,
\[
\bern sD\varphi=\sum_{r=0}^{\card D}s^r(1-s)^{\card D-r}\sum_{S\subseteq D,\ \card S=r}\varphi(S).
\]
\item For all $a,b\in\R$, $\Eab abf=\bern a{\nset n}\bigl[I\mapsto\bern b{\nset n}[J\mapsto f(I,J)]\bigr]$.
\item For $p,q\le n$, $\binom np\binom nq\,\Uab pqf=\sum_{\card I=p}\sum_{\card J=q}f(I,J)$.
\item For all $a,b\in\R$,
\[
\Eab abf=\sum_{p=0}^n\sum_{q=0}^n\binom np a^p(1-a)^{n-p}\binom nq b^q(1-b)^{n-q}\,\Uab pqf .
\]
\item If $0\le a\le1$, $0\le b\le1$ and $f(I,J)\le g(I,J)$ for all $I,J$, then
$\Eab abf\le\Eab abg$.
\item For $p,q\in\N$, if $f(I,J)\le g(I,J)$ whenever $\card I=p$ and $\card J=q$, then
$\Uab pqf\le\Uab pqg$.
\item For $p,q\le n$ and $c_1,c_2\in\R$, $\Uab pq(c_1+c_2f)=c_1+c_2\Uab pqf$; in particular the
uniform average of the constant $c$ is $c$.
\item For $p,q\in\N$, $\Uab pqf=\Uab qp\tilde f$ with $\tilde f(J,I)=f(I,J)$.
\item If $f(I,J)\le f(I',J')$ whenever $I\subseteq I'$ and $J\subseteq J'$, and
$p\le p'\le n$, $q\le q'\le n$, then $\Uab pqf\le\Uab{p'}{q'}f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Group the subsets of $D$ by their size $r$; on the layer of size $r$ the weight
$s^{\card S}(1-s)^{\card D-\card S}$ is $s^r(1-s)^{\card D-r}$.

(2) Both sides are the double sum over $I$ and $J$ of
$a^{\card I}(1-a)^{n-\card I}b^{\card J}(1-b)^{n-\card J}f(I,J)$: on the right the outer weight
$a^{\card I}(1-a)^{n-\card I}$, which is constant in $J$, is moved into the inner sum.

(3) For $p,q\le n$ the denominator $\binom np\binom nq$ of $\Uab pq$ is positive.

(4) Apply (2), then (1) to the outer and to every inner average, exchange the sum over the size $q$
of $J$ with the sum over $I$ of size $p$, and use (3).

(5) By (2), apply the monotonicity of subset averages, \cref{lem:bern-split}(1)(f), in $J$ for every
$I$ and then in $I$.

(6) If either layer is empty, both corresponding uniform averages are zero by definition. Otherwise
sum the inequality over the two layers and divide by the positive product of the two layer sizes.

(7) Multiply by $\binom np\binom nq\ne0$ and use (3), the layers having $\binom np$ and $\binom nq$
elements.

(8) Exchange the two sums in the numerator and the two factors of the denominator.

(9) All layers here are nonempty. Let $\psi$ be a function on the subsets of $\nset n$ that is
increasing under inclusion, and $p<n$. The map $(I,x)\mapsto(I+x,x)$ is a bijection from the pairs
with $\card I=p$, $x\notin I$ onto the pairs with $\card{I'}=p+1$, $x\in I'$; summing
$\psi(I)\le\psi(I+x)$ over it gives
$(n\tm p)\sum_{\card I=p}\psi(I)\le(p+1)\sum_{\card{I'}=p+1}\psi(I')$, and since
$\binom n{p+1}(p+1)=\binom np(n-p)$, the mean of $\psi$ on the layer $p$ is at most its mean on the
layer $p+1$. With $\psi(I)=\sum_{\card J=q}f(I,J)$ this gives $\Uab pqf\le\Uab{p+1}qf$, and by (8)
also $\Uab pqf\le\Uab p{q+1}f$ for $q<n$. Induction on $p'-p$ and on $q'-q$ gives the claim.
\end{proof}

\begin{lemma}\label{lem:size-err}
For a finite set $D$, $0\le s\le1$ and every real $c>0$,
$\bern sD\ind{c\le\abs{\card S-s\card D}}\le s(1-s)\card D/c^2$.
\end{lemma}

\begin{proof}
Pointwise $\ind{c\le\abs{\card S-s\card D}}\le(\card S-s\card D)^2/c^2$, and the average of the
right side is $s(1-s)\card D/c^2$ by the variance identity of \cref{lem:bern-split}(3)(d) and the
monotonicity and linearity of \cref{lem:bern-split}(1).
\end{proof}

The next proposition links the rank on $I$ and $J$ with the configuration rank of
\cref{def:cfg}, and through it with the profile of \cref{def:words}.

\begin{proposition}\label{prop:ordinary-rank}
Let $K$ be a field.
\begin{enumerate}
\item If $A$ is a $d\times d$ matrix over $K$ that is a unit and is not monomial, then $d\ge2$.
\item Let $B$ be an $n\times n$ matrix over $K$ and $I,J\subseteq\nset n$. Then
$\sr B(I,J)\le\card I$, $\sr B(I,J)\le\card J$ and $\sr B(I,J)\le n$; if $I\subseteq I'$ and
$J\subseteq J'$, then $\sr B(I,J)\le\sr B(I',J')$; and
\[
\sr B(I,J)+\card{\cmp I}=\cfg B(\cmp I,J).
\]
\item For an $n\times n$ matrix $B$ over $K$ and all $a,b\in\R$,
\[
\Eab ab\sr B=\Bern{1-a}\er B-(1-a)n,
\]
where $\er B$ is taken at $t=b$ and the subset average is over the subsets of $\nset n$.
\item If $d>0$ and $A$ is a $d\times d$ matrix over $K$, then for all $k\in\N$ and $a,b\in\R$,
\[
\frac{\Eab ab\sr{\Bk k}}{d^k}=\ner k(1-a,b)-(1-a).
\]
\item If $n\in\N$ with $n>0$ and $B$ is an $n\times n$ matrix over $K$, then for all $a,b\in\R$,
\[
\min(a,b)-\frac{\Eab ab\sr B}{n}=\min\bigl((1-a)+b,1\bigr)-\ner B(1-a,b).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By \cref{prop:strict-gain}(2)(c) some column of $A^{-1}$ has two nonzero entries, at distinct
rows, so $d\ge2$.

(2) The rank of a matrix is at most its numbers of rows and of columns, and passing to a submatrix
does not increase it. By \cref{prop:cfg-rank}(1)(d), $\cfg B(S,J)=\card S+\rk B[\cmp S,J]$; take
$S=\cmp I$.

(3) By (2), $\sr B(I,J)=\cfg B(\cmp I,J)-\card{\cmp I}$; averaging over $J$ at $b$ gives
$\er B(\cmp I)-\card{\cmp I}$. By \cref{lem:by-size}(2) the left side of the claim is the average of
this function of $I$ at $a$, and by the complement rule \cref{lem:bern-split}(2)(g) and
\cref{lem:bern-split}(3)(b) the two terms average to $\Bern{1-a}\er B$ and $(1-a)n$.

(4) By \cref{lem:succ-double}(b), $\ner k=\ner{\Bk k}$; divide (3) for $B=\Bk k$ by $d^k>0$.

(5) For real $a,b$, $\min(a,b)=\min((1-a)+b,1)-(1-a)$, as both sides are $a$ if $a\le b$ and $b$
otherwise. By \cref{def:cfg}, $\ner B(1-a,b)=\Bern{1-a}\er B/n$, so (3) divided by $n$ gives
$\Eab ab\sr B/n=\ner B(1-a,b)-(1-a)$; subtract.
\end{proof}

The last proposition turns a bound on the mean rank into bounds on the mean absolute error, under
both sampling schemes, and compares the two schemes. Write $z=\min(a,b)$.

\begin{proposition}\label{prop:abs-err}
Let $K$ be a field, $n\in\N$ with $n>0$, and $B$ an $n\times n$ matrix over $K$.
\begin{enumerate}
\item For real $a,b$ with $0\le a\le1$ and $0\le b\le1$,
\[
\Eab ab\Bigl|\frac{\sr B}n-z\Bigr|\le\Bigl(z-\frac{\Eab ab\sr B}n\Bigr)+\sqrt{\frac{z(1-z)}n}
\le\Bigl(z-\frac{\Eab ab\sr B}n\Bigr)+\frac1{2\sqrt n}.
\]
\item For $p,q\in\N$ with $p\le n$ and $q\le n$, $\Eab{p/n}{q/n}\sr B\le\Uab pq\sr B$.
\item Let $u\in\R$ satisfy $\min(a,b)-\Eab ab\sr B/n\le u$ for all real $a,b$ with $0\le a\le1$ and
$0\le b\le1$. Then for all real $a,b$ with $0\le a\le1$ and $0\le b\le1$,
\[
\Uab{\flp{an}}{\flp{bn}}\Bigl|\frac{\sr B}n-\min(a,b)\Bigr|\le u+\frac1n .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By symmetry of the argument let $a\le b$, so $z=a$. Fix $I,J$, write $r=\sr B(I,J)$, $w=r/n-a$ and
$X=\card I/n-a$; then $w\le X$ by \cref{prop:ordinary-rank}(2), and $\abs w\le-w+X+\abs X$, since
for $w\ge0$ the right side is at least $2X-w\ge w$ and for $w<0$ it is at least $-w$. Average with
\cref{lem:by-size}(2), (5) and the linearity of \cref{lem:bern-split}(1): the mean of $-w$ is
$z-\Eab ab\sr B/n$, the mean of $X$ is $0$ by \cref{lem:bern-split}(3)(b), and the mean of $\abs X$ is
at most the square root of the mean of $X^2$, which is $a(1-a)/n$ by \cref{lem:bern-split}(3)(d). The
second inequality is $z(1-z)\le1/4$. For $b<a$ exchange the roles of $I$ and $J$.

(2) For fixed $J$, $\sr B(I,J)=\cfg B(\cmp I,J)-\card{\cmp I}$ by \cref{prop:ordinary-rank}(2); as
$\cmp{(I\cap I')}=\cmp I\cup\cmp{I'}$, $\cmp{(I\cup I')}=\cmp I\cap\cmp{I'}$ and the cardinality is
modular, \cref{prop:cfg-rank}(1)(b) shows that $I\mapsto\sr B(I,J)$ is submodular, and so is
$J\mapsto\sr B(I,J)$ for fixed $I$. By \cref{lem:by-size}(2) and \cref{lem:bern-split}(1)(e), (f),
with \cref{lem:submod-diff}(6)(b) in $I$ for every $J$, $\Eab{p/n}{q/n}\sr B$ is at most the average at $q/n$ of
the mean of $\sr B(I,J)$ over the sets $I$ with $p$ elements. This mean is a submodular function of
$J$ by \cref{lem:submod-diff}(4), and \cref{lem:submod-diff}(6)(b) in $J$ with \cref{lem:by-size}(3)
gives the claim.

(3) Put $p=\flp{an}$, $q=\flp{bn}$ and $z'=\min(p,q)/n$; then $p,q\le n$ and $z-1/n\le z'\le z$. On
the layers, $\sr B\le\min(p,q)$ by \cref{prop:ordinary-rank}(2), so $\abs{\sr B/n-z}=z-\sr B/n$, and
\cref{lem:by-size}(6), (7), (2) above and the hypothesis at $(p/n,q/n)$ give
\[
\Uab pq\Bigl|\frac{\sr B}n-z\Bigr|=z-\frac{\Uab pq\sr B}n\le z-\frac{\Eab{p/n}{q/n}\sr B}n
\le z-z'+u\le u+\frac1n . \qedhere
\]
\end{proof}

\section{Mixed products and rates}\label{sec:mixed}

This section proves \cref{thm:mixed-rank} and collects its consequences. By
\cref{prop:ordinary-rank}(5) the deficit $\min(a,b)-\Eab ab\sr B/N$ is a deficit
$\min(s+t,1)-\ner B(s,t)$ of the profile, and by the monotonicity of profiles under subproducts it is
bounded by the deficit of the subproduct $\Pf\Mset$ of the nonmonomial factors. Integrated ranks of
subproducts and their minima over subsets of a given size (\cref{sec:mixed-integrated}) lead to one
subproduct whose two variance terms are both small, and a recursion over the scales $3^i$ gives the
rate (\cref{sec:mixed-subproduct,sec:proof-mixed-rank}).

Throughout, $K$ is a field, $k\in\N$, $d\colon\nset k\to\N$, and $A_i$ is a $d_i\times d_i$ matrix
over $K$ for $i\in\nset k$. For $S\subseteq\nset k$, $\Pf S$ is the matrix of \cref{def:mixed} for the
family $(A_i)_{i\in S}$, $B=A_{k-1}\otimes\cdots\otimes A_0$, $N=\prod_{i\in\nset k}d_i$, and $\Mset$
and $\nm=\card\Mset$ are as in \cref{def:mixed}. Profiles, gains and the two variance terms are those
of \cref{def:cfg,def:gains}. All integrals in $s$ and in $u$ are over $[0,1]$ unless limits are
written.

\subsection{Integrated ranks of subproducts}\label{sec:mixed-integrated}

For $t\in\R$ and $S\subseteq\nset k$ we put
\[
\Phi(S)=\int_0^1\ner{\Pf S}(s,t)\,ds,\qquad\Imin(t)=\int_0^1\min(s+t,1)\,ds ;
\]
the parameter $t$ of $\Phi$ is fixed in each statement and suppressed. The integrands are continuous
in $s$ (\cref{prop:cfg-rank}(2)(h)), so these integrals are defined, linear and monotone. We use four
facts. First, for a matrix $C$ over $K$ on a finite set and $s,t'\in[0,1]$,
$0\le\ner C(s,t')\le\min(s+t',1)$, by the nonnegativity of configuration ranks with
\cref{lem:bern-split}(1)(f) and by \cref{prop:cfg-rank}(2)(f); hence $0\le\Phi(S)\le\Imin(t)$ for
$0\le t\le1$, and $\Imin(t)\le1$ for every $t$. Second, if every $A_i$ is a unit, every $d_i\ge1$ and $0\le t\le1$, then $\Phi$ is
increasing under inclusion, by \cref{prop:slices}(f). Third, reindexing on both sides does not change
the profile (\cref{sec:reindex}), so $\ner{\Pf{T+i}}=\ner{A_i\otimes\Pf T}$ for $i\notin T$ and
$\ner{\Pf{P_0\cup T}}=\ner{\Pf{P_0}\otimes\Pf T}$ for disjoint $P_0,T$, and a difference of two values
of $\Phi$ is the integral of the difference of these profiles. Fourth, for a unit $C$ over $K$ on a
nonempty finite set and $s,t'\in[0,1]$,
\[
\min(s+t',1)-\ner C(s,t')\le\int_0^1\bigl(\bvar C(u,t')+\gvar C(u,t')\bigr)\,du .
\]
Indeed, by \cref{prop:cfg-rank}(2)(e) to (i) the function $b(u)=\mgain C(u,t')$ is continuous,
decreasing on $[0,1]$ with values in $[0,1]$ there, $\ner C(s,t')=t'+\int_0^sb$, $\int_0^1b=1-t'$ and
$b(1-b)=\bvar C+\gvar C$; since $\min(s+t',1)=t'+\min(s,1-t')$, \cref{lem:rounding} gives the bound.

For $M'\subseteq\nset k$ and $j\in\N$ let $\Phimin j$ be the minimum of $\Phi$ over the subsets of
$M'$ with $j$ elements if $j\le\card{M'}$, and $0$ otherwise. For $j\le\card{M'}$ the minimum is
attained, and $\Phimin j\le\Phi(S)$ for every $S\subseteq M'$ with $\card S=j$; when $\Phi$ is
increasing, also for every $S\subseteq M'$ with $\card S\ge j$ (pass to a subset with $j$
elements), so that $\Phimin j\le\Phimin{j'}$ for $j\le j'\le\card{M'}$. Finally, a set function
$\varphi$ has small increments along a chain: if $U\subseteq W$ and $W\setminus U=\{i_0,\dots,i_n\}$
with $i_0,\dots,i_n$ distinct, put $T_l=U\cup\{i_0,\dots,i_{l-1}\}$; then $\varphi(W)-\varphi(U)$ is the sum of the $n+1$ increments
$\varphi(T_l+i_l)-\varphi(T_l)$, so one of them is at most $(\varphi(W)-\varphi(U))/(n+1)$, and
$U\subseteq T_l$, $i_l\notin T_l$, $T_l+i_l\subseteq W$.

\subsection{A common subproduct and the recursion}\label{sec:mixed-subproduct}

For $D\in\N$ and real $n>0$ and $\Delta\ge0$ we put $q=2D+2$,
\[
\aD D=\frac12+D\,2^D,\qquad
\GD D(n,\Delta)=\aD D\,n^{-1/q}+12\,\Delta^{1/3},\qquad
\Crate D=\frac{17}2(D+1)^2\,2^D ,
\]
where $x^y=\exp(y\log x)$ for $x>0$ and $0^{1/3}=0$. For $0\le t\le1$ and $M'\subseteq\nset k$,
$\Phimin j$ is the minimum of \cref{sec:mixed-integrated} for $\Phi$ at $t$ and this $M'$.

The fourth fact of \cref{sec:mixed-integrated} bounds the deficit of one unit $\Pf T$ by its two
integrated variance terms, so both must be small for the same subproduct $T$. The first is small when
adding one nonmonomial factor $A_i$ to $T$ barely changes $\Phi$ (\cref{prop:first-var}), the second
when $\Phi(P_0\cup T)$ is close to both $\Phi(T)$ and $\Phi(P_0)$ for a disjoint subproduct $P_0$
(\cref{prop:second-var}(3)). Inside a minimiser $S$ of $\Phi$ among the subsets of size $3n$ we choose
$U\subseteq W\subseteq S$ with $\card U=n$ and $\card W=2n$; the chain argument along $W\setminus U$
gives $T$ and $i$ with $U\subseteq T\subseteq T+i\subseteq W\subseteq S$, and $P_0=S\setminus W$ has
$n$ elements and is disjoint from $T$. As $S$ is a minimiser and $U$, $T$ and $P_0$ have at least $n$
elements, all three increments are bounded by $\Delta=\Phimin{3n}-\Phimin n$.

\begin{proposition}\label{prop:common-subproduct}
Let $D\in\N$ with $D\ge1$, let every $A_i$ be a unit with $1\le d_i\le D$, let $M'\subseteq\nset k$
be such that $A_i$ is not monomial for every $i\in M'$, and let $0\le t\le1$. Let $n\in\N$ with
$n\ge1$, $3n\le\card{M'}$ and $2^{2D+2}\le n$, and let $S\subseteq M'$ with $\card S=3n$ and
$\Phi(S)=\Phimin{3n}$. Put $\Delta=\Phimin{3n}-\Phimin n$.
\begin{enumerate}
\item There is $T\subseteq S$ with
\[
\int_0^1\bigl(\bvar{\Pf T}(u,t)+\gvar{\Pf T}(u,t)\bigr)\,du\le\GD D(n,\Delta).
\]
\item For every $S'$ with $S\subseteq S'\subseteq\nset k$ and every $s\in[0,1]$,
$\min(s+t,1)-\ner{\Pf{S'}}(s,t)\le\GD D(n,\Delta)$; moreover
$\Imin(t)-\Phimin{3n}\le\GD D(n,\Delta)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Choose $U$, $W$, $T$, $i$ and $P_0$ as above, with
$\varepsilon:=\Phi(T+i)-\Phi(T)\le(\Phi(W)-\Phi(U))/n$. Then $i\in M'$, so $A_i$ is a unit that is
not monomial. By the first two facts of \cref{sec:mixed-integrated}, $\Phi$ is increasing with values
in $[0,1]$, so $0\le\Delta\le1$; and $\Phi(W)\le\Phi(S)=\Phimin{3n}$, $\Phi(U)\ge\Phimin n$, whence
$\varepsilon\le\Delta/n\le1/n$.

The first variance term. Put $\eta=n^{-1/q}$ and $\delta=\eta^{D+1}$. As $n\ge2^q$, $0<\eta\le1/2$ and
$\eta^q=1/n$, and as $D\ge1$, $0<\delta\le\eta/2$. The matrix $\Pf T$ is a unit, as a Kronecker
product of units (\cref{sec:reindex}), and \cref{prop:first-var}(b) with $A=A_i$, $d=d_i$ and
$Q=\Pf T$, with the third fact of \cref{sec:mixed-integrated}, gives
\[
\int_0^1\bvar{\Pf T}(u,t)\,du\le\frac\eta2+\frac{d_i2^{d_i-1}}{\eta^{d_i}}
\Bigl(\frac\varepsilon\delta+\delta\Bigr).
\]
Here $\varepsilon\le\eta^{2D+2}=\delta^2$, so $\varepsilon/\delta+\delta\le2\delta$, and for $1\le d\le D$,
$d\,2^{d-1}\eta^{-d}\le D\,2^{D-1}\eta^{-D}$, since the quotient is $(D/d)(2/\eta)^{D-d}\ge1$. The
right side is therefore at most $\eta/2+D\,2^{D-1}\eta^{-D}\cdot2\eta^{D+1}=\aD D\,\eta$.

The second variance term. As Kronecker products of units on nonempty sets of words
(\cref{sec:reindex}), $\Pf{P_0}$ and $\Pf T$ are units on nonempty sets. By the third fact of
\cref{sec:mixed-integrated}, the integrals of $\ner{\Pf{P_0}\otimes\Pf T}-\ner{\Pf T}$ and of
$\ner{\Pf{P_0}\otimes\Pf T}-\ner{\Pf{P_0}}$ are $\Phi(P_0\cup T)-\Phi(T)$ and
$\Phi(P_0\cup T)-\Phi(P_0)$. Since $P_0\cup T\subseteq S$, $\card T\ge n$ and $\card{P_0}=n$, both
are at most $\Phimin{3n}-\Phimin n=\Delta$, and \cref{prop:second-var}(3)(c) with $P=\Pf{P_0}$ and
$Q=\Pf T$ gives $\int_0^1\gvar{\Pf T}(u,t)\,du\le12\,\Delta^{1/3}$. Adding the two bounds gives
(1), with $T\subseteq W\subseteq S$.

(2) Let $T$ be as in (1). For $s\in[0,1]$, \cref{prop:slices}(f) and the fourth fact of
\cref{sec:mixed-integrated} give
$\min(s+t,1)-\ner{\Pf{S'}}(s,t)\le\min(s+t,1)-\ner{\Pf T}(s,t)\le\GD D(n,\Delta)$. For $S'=S$,
integration over $s$ gives $\Imin(t)-\Phimin{3n}=\Imin(t)-\Phi(S)\le\GD D(n,\Delta)$.
\end{proof}

The next lemma turns the bound of \cref{prop:common-subproduct} into a rate along the scales
$n=3^i$. It concerns real numbers only.

\begin{lemma}\label{lem:recursion}
Let $D\in\N$.
\begin{enumerate}
\item
\begin{enumerate}
\item $4D+4\le\Crate D$ and $\Crate D>0$; if $D\ge2$, then $32\cdot12^3\le\Crate D^2$.
\item Let $D\ge2$, let $h,L,i\in\N$ with $2D+2\le h$, $2h\le L\le2h+1$ and $h\le i$, and let
$\xi,\Delta\in\R$ with $\xi\le2\Crate D/\sqrt L$ and $0\le\Delta\le2\xi/L$. Then
$\GD D(3^i,\Delta)\le\Crate D/\sqrt L$.
\item Let $D\ge2$, let $L_{\max},L\in\N$ with $L\le L_{\max}$ and $4D+4\le L$, and let
$(\gamma_j)_{j\in\N}$ be real numbers with $\gamma_j\ge0$ for $j\le L_{\max}$ and
$\gamma_j\le\gamma_{j'}$ whenever $j'\le j\le L_{\max}$. If
$\gamma_{\fl{L/2}}\le\Crate D/\sqrt{\fl{L/2}}$, there is $i\in\N$ with $\fl{L/2}\le i$, $i+1\le L$,
$2^{2D+2}\le3^i$ and $\GD D(3^i,\gamma_i-\gamma_{i+1})\le\Crate D/\sqrt L$.
\end{enumerate}
\item Let $D\ge2$, let $L_{\max}\in\N$ and let $(\gamma_j)_{j\in\N}$ be real numbers with
$0\le\gamma_j\le1$ for $j\le L_{\max}$, $\gamma_j\le\gamma_{j'}$ whenever $j'\le j\le L_{\max}$, and
\[
\gamma_{i+1}\le\GD D(3^i,\gamma_i-\gamma_{i+1})
\qquad\text{for every }i\in\N\text{ with }i+1\le L_{\max}\text{ and }2^{2D+2}\le3^i .
\]
\begin{enumerate}
\item For every $L\in\N$ with $1\le L\le L_{\max}$, $\gamma_L\le\Crate D/\sqrt L$.
\item Let $L_{\max}\ge1$ and let $Y\in\R$ satisfy $Y\le1$ and $Y\le\GD D(3^i,\gamma_i-\gamma_{i+1})$
for every $i\in\N$ with $i+1\le L_{\max}$ and $2^{2D+2}\le3^i$. Then
$Y\le\Crate D/\sqrt{L_{\max}}$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)(a) $D+1\le(D+1)^2$ and $2^D\ge1$. If $D\ge2$, then $(D+1)^2\ge9$ and $2^D\ge4$, so
$\Crate D\ge306$ and $\Crate D^2\ge93\,636\ge32\cdot12^3=55\,296$.

(1)(b) Put $q=2D+2$. Since $\log3\ge1$, $3^{i/q}\ge1+i/q$, so $(3^i)^{-1/q}\le q/(q+i)\le q/h$. From
$L\le2h+1\le4h^2$, $\sqrt L\le2h$, and $\aD D\le(D+1)2^D$. Hence the first term of $\GD D(3^i,\Delta)$
is at most $(D+1)2^D(2D+2)/h\le4(D+1)^2\,2^D/\sqrt L\le\Crate D/(2\sqrt L)$. For the second,
$\Delta\le2\xi/L\le4\Crate D/(L\sqrt L)$, and comparing cubes, $12\,\Delta^{1/3}\le\Crate D/(2\sqrt L)$
follows from $4\cdot12^3\,\Crate D\le\Crate D^3/8$, that is $32\cdot12^3\le\Crate D^2$, which is
(1)(a).

(1)(c) Let $h=\fl{L/2}$, so $2h\le L\le2h+1$, $h\ge2D+2$ and $h<L$. The sum of the $L-h$ differences
$\gamma_j-\gamma_{j+1}$, $h\le j<L$, is $\gamma_h-\gamma_L\le\gamma_h$, so one of them, at $j=i$, is at
most $\gamma_h/(L-h)\le2\gamma_h/L$; it is nonnegative since $i+1\le L\le L_{\max}$. Since
$L\le4h$, $\gamma_h\le\Crate D/\sqrt h\le2\Crate D/\sqrt L$, and (1)(b) with $\xi=\gamma_h$ gives the
bound. Finally $2^{2D+2}\le3^{2D+2}\le3^i$.

(2) If $1\le L<4D+4$, then $\sqrt L\le L\le4D+4\le\Crate D$ by (1)(a), so every number at most $1$ is
at most $\Crate D/\sqrt L$. (a) By strong induction on $L$: for $L\ge4D+4$, $h=\fl{L/2}$ satisfies
$1\le h<L$, the induction hypothesis gives $\gamma_h\le\Crate D/\sqrt h$, and (1)(c) gives $i$ with
$i+1\le L$, at which the hypothesis applies; as the sequence decreases between $i+1$ and $L$,
$\gamma_L\le\gamma_{i+1}\le\GD D(3^i,\gamma_i-\gamma_{i+1})\le\Crate D/\sqrt L$. (b) For
$L_{\max}\ge4D+4$, (a) at $\fl{L_{\max}/2}$ and (1)(c) with $L=L_{\max}$ give $i$ with
$Y\le\GD D(3^i,\gamma_i-\gamma_{i+1})\le\Crate D/\sqrt{L_{\max}}$.
\end{proof}

\subsection{Proof of the mixed rank theorem}\label{sec:proof-mixed-rank}

\begin{proof}[Proof of \cref{thm:mixed-rank}(1)]
Let $0\le a,b\le1$, write $r=\sr B$ and put $s=1-a$. As every $d_i\ge1$, $N>0$, and
\cref{prop:ordinary-rank}(5) gives $\min(a,b)-\Eab abr/N=\min(s+b,1)-\ner B(s,b)$, which is
nonnegative by \cref{prop:cfg-rank}(2)(f). Let $M=\Mset$. Since reindexing does not change the profile
(\cref{sec:reindex}), $\ner B=\ner{\Pf{\nset k}}$, and by \cref{prop:slices}(f) the deficit is at most
$Y=\min(s+b,1)-\ner{\Pf M}(s,b)\le1$ (first fact of \cref{sec:mixed-integrated}). We show
$Y\le13(D+1)^2\,2^D/\sqrt{\log(2+\nm)}$.

If $\nm<3$, then $\log(2+\nm)\le\log4\le4$, so $\sqrt{\log(2+\nm)}\le2$ and
$13(D+1)^2\,2^D/2\ge1\ge Y$.
Let $\nm\ge3$. Some $A_i$ is a unit that is not monomial, so $D\ge d_i\ge2$ by
\cref{prop:ordinary-rank}(1). Let $L\ge1$ be the largest number with $3^L\le\nm$. Take $t=b$, $M'=M$
and $\gamma_j=\Imin(b)-\Phimin{3^j}$. By \cref{sec:mixed-integrated}, $0\le\gamma_j\le1$ and
$\gamma_j\le\gamma_{j'}$ for $j'\le j\le L$. For $i$ with $i+1\le L$ and $2^{2D+2}\le3^i$ put
$n=3^i$; then $3n\le\nm$, a minimiser $S\subseteq M$ of size $3n$ exists, and
\cref{prop:common-subproduct}(2) with $S'=M$ and the point $s=1-a$ gives
$Y\le\GD D(3^i,\Delta)$ and $\gamma_{i+1}\le\GD D(3^i,\Delta)$ with
$\Delta=\Phimin{3n}-\Phimin n=\gamma_i-\gamma_{i+1}$. \Cref{lem:recursion}(2)(b) with $L_{\max}=L$
gives $Y\le\Crate D/\sqrt L$. Finally $\nm<3^{L+1}$ and $3^{L+1}+1\le10^L$ for $L\ge1$, so
$\log(2+\nm)\le L\log10$, and $\log10\le2.3105$ since $10^3\le2^{10}$ and $\log2<0.69315$. Hence
$\Crate D^2\log(2+\nm)\le(17/2)^2\cdot2.3105\,(D+1)^4\,4^DL\le13^2(D+1)^4\,4^DL$, that is,
$\Crate D/\sqrt L\le13(D+1)^2\,2^D/\sqrt{\log(2+\nm)}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:mixed-rank}(2)]
This is \cref{cor:mixed-abs}(6)(a) at $a=b=1/2$, where
$\min(a,b)(1-\max(a,b))^{D^{m_0}}=(1/2)^{1+D^{m_0}}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:mixed-rank}(3)]
Let $\varepsilon>0$, $C=13(D+1)^2\,2^D$ and $m_*=\clp{\exp((C/\varepsilon)^2)}$, which
depends on $D$ and $\varepsilon$ only. If $\nm\ge m_*$, then $(C/\varepsilon)^2\le\log(2+\nm)$, so
$C/\sqrt{\log(2+\nm)}\le\varepsilon$. By (1),
\[
\Bigl|\frac{\Eab abr}N-\min(a,b)\Bigr|=\min(a,b)-\frac{\Eab abr}N\le\frac C{\sqrt{\log(2+\nm)}}
\le\varepsilon. \qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:mixed-rank}(4)]
(c) If $\nm_j\not\to\infty$, there is $m_0$ with $\nm_j<m_0$ for infinitely many $j$. With
$D'=\max(D,1)$, (2) gives $\frac12-f_j(1/2,1/2)\ge(1/2)^{1+D'^{m_0}}>0$ for these $j$, so
$f_j(1/2,1/2)\not\to1/2$.

(a) and (b). Let every $A_{j,i}$ be a unit. If $\nm_j\to\infty$, (3) gives the uniform convergence of
(a); uniform convergence gives convergence at every pair, and convergence at every pair gives
convergence at $(1/2,1/2)$, where $\min(1/2,1/2)=1/2$, hence $\nm_j\to\infty$ by (c).
\end{proof}

\subsection{Consequences for mixed products and powers}\label{sec:rank-mixed-errors}\label{sec:mixed-converse}

The bound of \cref{thm:mixed-rank}(1) holds for all density pairs at once, which is the hypothesis of
\cref{prop:abs-err}(3). The next corollary collects the consequences: for powers, the probabilities
of large errors and the deficiency, the detection of monomial matrices and the mean gain (parts (1) to
(3)); for mixed products, the absolute errors (4) and the exact cases (5). In (6) the lower bound in
\cref{thm:mixed-rank}(2) extends to all density pairs and is strictly positive at every interior pair;
(7) gives the uniform vanishing of the mean absolute errors and characterises $\nm_j\to\infty$ by it, and
(8) bounds the mean gain on both sides of the line $s+t=1$.

\begin{corollary}\label{cor:mixed-abs}
Let $K$ be a field. In (1) to (3), $A$ is a $d\times d$ matrix over $K$, $\Bk k=A^{\otimes k}$,
$N=d^k$, $r=\sr{\Bk k}$ and $p_a=\flp{aN}$. In (4) to (8), $B$, $N$, $\nm$ and $r=\sr B$ are formed
from $k\in\N$, $d\colon\nset k\to\N$ and $d_i\times d_i$ matrices $A_i$ over $K$ as in
\cref{thm:mixed-rank}, and $\UD D\nm=13(D+1)^2\,2^D/\sqrt{\log(2+\nm)}$.
\begin{enumerate}
\item Let $A$ be a unit that is not monomial.
\begin{enumerate}
\item For all $\tau>0$ and $\varepsilon>0$ there is $k_0\in\N$ such that for all $k\ge k_0$ and all
$a,b\in[0,1]$,
\[
\Eab ab\,\ind{\tau\le\abs{r/N-\min(a,b)}}\le\varepsilon,\qquad
\Uab{p_a}{p_b}\ind{\tau\le\abs{r/N-\min(a,b)}}\le\varepsilon .
\]
\item For every $\varepsilon>0$ there is $k_0\in\N$ such that for all $k\ge k_0$ and all
$a,b\in[0,1]$,
\[
\Eab ab\frac{\min(\card I,\card J)-r}N\le\varepsilon,\qquad
\Uab{p_a}{p_b}\frac{\min(\card I,\card J)-r}N\le\varepsilon,\qquad
\Bigl|\Uab{p_a}{p_b}\frac rN-\min(a,b)\Bigr|\le\varepsilon .
\]
\end{enumerate}
\item Let $d>0$ and let $A$ be a unit. Then $A$ is not monomial if and only if
$\Eab{1/2}{1/2}r/N\to1/2$ as $k\to\infty$, and $A$ is not monomial if and only if
$\log_2\mc(\Bk k)/N\to2$ as $k\to\infty$.
\item Let $A$ be a unit that is not monomial, and $c,v>0$. There is $k_0\in\N$ such that for all
$k\ge k_0$ and all $s,t\in[0,1]$: if $s+t\le1-c$, then $1-v\le\mgain{\Wk k}(s,t)$, and if
$1+c\le s+t$, then $\mgain{\Wk k}(s,t)\le v$.
\item Let $D\in\N$, $1\le d_i\le D$ and $A_i$ a unit for every $i\in\nset k$, and $U=\UD D\nm$.
\begin{enumerate}
\item For all $s,t\in\R$ with $0\le s\le1$ and $0\le t\le1$, $0\le\min(s+t,1)-\ner B(s,t)\le U$.
\item For all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$ and every real $c>0$,
\[
\Eab ab\Bigl|\frac rN-\min(a,b)\Bigr|\le U+c+\frac1{4Nc} .
\]
\item For all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$ and every real $e>0$,
\[
\Uab{\flp{aN}}{\flp{bN}}\Bigl|\frac rN-\min(a,b)\Bigr|\le e+U+\frac1{2e^2N}+\frac1N,\qquad
\Bigl|\Uab{\flp{aN}}{\flp{bN}}\frac rN-\min(a,b)\Bigr|\le e+U+\frac1{2e^2N}+\frac1N .
\]
\item For all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$ and all real $c,e,\tau>0$, with
$\chi(I,J)=\ind{\tau\le\abs{r(I,J)/N-\min(a,b)}}$,
\[
\Eab ab\chi\le\frac1\tau\Bigl(U+c+\frac1{4Nc}\Bigr),\qquad
\Uab{\flp{aN}}{\flp{bN}}\chi\le\frac1\tau\Bigl(e+U+\frac1{2e^2N}+\frac1N\Bigr).
\]
\item For all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$,
$0\le\Eab ab\bigl[(\min(\card I,\card J)-r)/N\bigr]\le U$.
\end{enumerate}
\item
\begin{enumerate}
\item If $\nm=0$, then $\Eab abr=abN$ for all $a,b\in\R$.
\item If $d_i\ge1$ and $A_i$ is a unit for every $i$, then $2^{\nm}\le N$, and for all $a,b\in\R$,
\[
\frac{\Eab0br}N=\frac{\Eab a0r}N=0,\qquad\frac{\Eab1br}N=b,\qquad\frac{\Eab a1r}N=a .
\]
\item If $k\ge1$ and $A_i$ is the zero $2\times2$ matrix for every $i$, then $\nm=k$ and
$\Eab abr=0$ for all $a,b\in\R$.
\end{enumerate}
\item Let $D\in\N$.
\begin{enumerate}
\item Let $D\ge1$, $m_0\in\N$, $1\le d_i\le D$ for every $i$ and $\nm\le m_0$. For all $a,b\in\R$
with $0\le a\le1$ and $0\le b\le1$,
\[
\min(a,b)\bigl(1-\max(a,b)\bigr)^{D^{m_0}}\le\min(a,b)-\frac{\Eab abr}N .
\]
\item For every $j\in\N$ let $K_j$ be a field, $k_j\in\N$, $d_{j,i}\in\N$ with $1\le d_{j,i}\le D$
and $A_{j,i}$ a $d_{j,i}\times d_{j,i}$ matrix over $K_j$ $(i<k_j)$, and let $N_j$, $\nm_j$ and $r_j$
be as in \cref{thm:mixed-rank}(4). Each of the following implies $\nm_j\to\infty$ as $j\to\infty$:
\begin{enumerate}[label=(\roman*)]
\item $\Eab ab r_j/N_j\to\min(a,b)$ for one pair $a,b\in\R$ with $0<a<1$ and $0<b<1$;
\item $\Uab{\flp{aN_j}}{\flp{bN_j}}(r_j/N_j)\to\min(a,b)$ for all $a,b\in[0,1]$;
\item $\Uab{\flp{aN_j}}{\flp{bN_j}}\abs{r_j/N_j-\min(a,b)}\to0$ for all $a,b\in[0,1]$.
\end{enumerate}
\end{enumerate}
\item Let $D\in\N$.
\begin{enumerate}
\item For every $\varepsilon>0$ there is $m_0\in\N$ such that for every field $K$, every $k\in\N$,
every $d\colon\nset k\to\N$ with $1\le d_i\le D$, all $d_i\times d_i$ matrices $A_i$ over $K$ that
are units and satisfy $m_0\le\nm$, and all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$,
\[
\Eab ab\Bigl|\frac rN-\min(a,b)\Bigr|\le\varepsilon,\qquad
\Uab{\flp{aN}}{\flp{bN}}\Bigl|\frac rN-\min(a,b)\Bigr|\le\varepsilon .
\]
\item In the setting of (6)(b), let every $A_{j,i}$ be a unit. Each of the following is equivalent to
$\nm_j\to\infty$ as $j\to\infty$:
\begin{enumerate}[label=(\roman*)]
\item for every $\varepsilon>0$ there is $j_0\in\N$ such that
$\Eab ab\abs{r_j/N_j-\min(a,b)}\le\varepsilon$ for all $j\ge j_0$ and all $a,b\in[0,1]$;
\item $\Eab ab\abs{r_j/N_j-\min(a,b)}\to0$ for all $a,b\in[0,1]$;
\item $\Uab{\flp{aN_j}}{\flp{bN_j}}\abs{r_j/N_j-\min(a,b)}\to0$ for all $a,b\in[0,1]$.
\end{enumerate}
\end{enumerate}
\item Let $c>0$.
\begin{enumerate}
\item Let $C$ be a matrix over $K$ on a finite set and $U\in\R$ with $\min(s+t,1)-\ner C(s,t)\le U$
for all $s,t\in[0,1]$. Then for all $s,t\in[0,1]$: if $s+t\le1-c$, then
$1-U/c\le\mgain C(s,t)$, and if $1+c\le s+t$, then $\mgain C(s,t)\le U/c$.
\item In the setting of (4), the conclusion of (a) holds for $C=B$ and $U=\UD D\nm$.
\item If $A$ is a $d\times d$ matrix over $K$ that is a unit and is not monomial and $k\in\N$, the
conclusion of (a) holds for $C=\Wk k$ and $U=13(d+1)^2\,2^d/\sqrt{\log(2+k)}$.
\end{enumerate}
\end{enumerate}
\end{corollary}

\begin{proof}
We use three facts. For $p,q\le n$, a real function $f$ on pairs of subsets of $\nset n$ and real
$z$, $\abs{\Uab pqf-z}\le\Uab pq\abs{f-z}$, by \cref{lem:by-size}(6) and (7) applied to
$f-z\le\abs{f-z}$ and $z-f\le\abs{f-z}$. For real $x$ and $\tau>0$, $\ind{\tau\le\abs x}\le\abs x/\tau$.
By \cref{lem:by-size}(2) and \cref{lem:bern-split}(1)(h), the Bernoulli average of a function of $I$
alone (of $J$ alone) is its subset average at $a$ (at $b$); thus $\Eab ab\card I=an$,
$\Eab ab\card J=bn$ and $\Eab ab\ind{x\in I}=a$ by \cref{lem:bern-split}(3)(a), (b), and $\Eab ab$ is
linear and commutes with finite sums by \cref{lem:bern-split}(1)(c), (d).

(1) By \cref{prop:ordinary-rank}(1), $d\ge2$, so $N>0$, and $p_a\le N$ for $a\in[0,1]$. (a) Take
$k_0$ of \cref{thm:rank}(1) for the tolerance $\tau\varepsilon$; by the second fact and
\cref{lem:by-size}(5) to (7), each average of the indicator is at most $\tau^{-1}$ times a mean
absolute error, which is at most $\tau\varepsilon$ by \cref{thm:rank}(1). (b) Take $k_0$ of \cref{thm:rank}(1) for $\varepsilon$. Since
$\min(\card I,\card J)$ is at most $\card I$ and $\card J$, the third fact and monotonicity give
$\Eab ab[(\min(\card I,\card J)-r)/N]\le\min(a,b)-\Eab abr/N\le\varepsilon$. If $\card I=p_a\le aN$
and $\card J=p_b\le bN$, then $(\min(\card I,\card J)-r)/N\le\abs{r/N-\min(a,b)}$, and
\cref{lem:by-size}(6) with the third bound of \cref{thm:rank}(1) gives the second inequality; the
first fact gives the third.

(2) If $A$ is not monomial, the limits are \cref{thm:rank}(1) at $a=b=1/2$ and \cref{thm:minors}(1).
If $A$ is monomial, then $\Eab{1/2}{1/2}r/N=1/4$ and $\log_2\mc(\Bk k)/N=1$ for every $k$, by
\cref{thm:rank}(2) and \cref{thm:minors}(2), and limits are unique.

(3) By \cref{prop:uniform-profile}(2)(b) with the tolerance $cv$ there is $k_0$ with
$\min(s+t,1)-\ner k(s,t)\le cv$ for $k\ge k_0$ and $s,t\in[0,1]$. As $\ner k=\ner{\Wk k}$
(\cref{def:words}), (8)(a) with $C=\Wk k$ and $U=cv$ gives the claim.

(4) Here $N>0$. (a) With $a=1-s$ and $b=t$, \cref{prop:ordinary-rank}(5) gives
$\min(a,b)-\Eab abr/N=\min(s+t,1)-\ner B(s,t)$, and \cref{thm:mixed-rank}(1) bounds it between $0$
and $U$. (b) By \cref{prop:abs-err}(1) and \cref{thm:mixed-rank}(1) the mean is at most
$U+1/(2\sqrt N)$, and $1/(2\sqrt N)\le1/\sqrt N\le c+1/(4Nc)$. (c) By \cref{thm:mixed-rank}(1) the
hypothesis of \cref{prop:abs-err}(3) holds with $u=U$, which gives the first bound, as
$e+1/(2e^2N)>0$; the first fact, with $\flp{aN},\flp{bN}\le N$, gives the second. (d) follows from (b),
(c), the second fact and \cref{lem:by-size}(5) to (7). (e) By \cref{prop:ordinary-rank}(2) the
integrand is nonnegative, and it is at most $(\card I-r)/N$ and $(\card J-r)/N$, whose means are
$a-\Eab abr/N$ and $b-\Eab abr/N$ by the third fact; so the mean lies between $0$ and
$\min(a,b)-\Eab abr/N\le U$.

(5) (a) Every factor is monomial. As in \cref{lem:weighted-perm}(2), with the word bijection of
\cref{def:mixed} in place of $\wrd$, $B_{xy}=c(x)$ if $y=\pi(x)$ and $B_{xy}=0$ otherwise, for a
permutation $\pi$ and $c(x)\ne0$, and \cref{prop:ordinary-rank}(3) with \cref{lem:weighted-perm}(1)
gives $\Eab abr=((1-a)+b-(1-a)b)N-(1-a)N=abN$. (b) A unit of order $d_i\ge1$ that is not monomial
has $d_i\ge2$ (\cref{prop:ordinary-rank}(1)), so $N\ge2^{\nm}>0$. At density $0$ only the empty set
has positive weight and $\sr B(\varnothing,J)=\sr B(I,\varnothing)=0$; at density $1$ only the full
set has, and $B$ is a unit, as a Kronecker product of units (\cref{sec:reindex}), so
$\sr B(\nset N,J)=\card J$ and $\sr B(I,\nset N)=\card I$, since the rows and the columns of a unit
indexed by $Z$ have rank $\card Z$; the third fact gives the means $bN$ and $aN$. (c) The zero matrix
is not monomial, and as $k\ge1$ every entry of $B$ has a zero factor, so $B=0$ and $r=0$.

(6)(a) For an $n\times n$ matrix $C$ and $x\in\nset n$ let $\sigma_x(C)=\{y:C_{xy}\ne0\}$. The rows of
the submatrix on $I$ and $J$ at the $x\in I$ with $J\cap\sigma_x(C)=\varnothing$ vanish, and the rank
of a matrix is at most the number of its other rows, so
$\sr C(I,J)\le\sum_x\ind{x\in I}\bigl(1-\ind{J\cap\sigma_x(C)=\varnothing}\bigr)$. By
\cref{lem:bern-split}(2)(b) the average of $\ind{J\cap\Gamma=\varnothing}$ at $b$ is that of
$\ind{U=\varnothing}$ over the subsets $U$ of $\Gamma$, which is $(1-b)^{\card\Gamma}$; with the third
fact and \cref{lem:by-size}(5), $\Eab ab\sr C\le\sum_xa\bigl(1-(1-b)^{\card{\sigma_x(C)}}\bigr)$.
For $C=B$, an entry $B_{xy}=\prod_i(A_i)_{\nu^{-1}(x)_i,\nu^{-1}(y)_i}$ (\cref{def:mixed}) is nonzero if
and only if every factor is, so $\nu^{-1}$ maps $\sigma_x(B)$ onto the product of the supports of the
rows of the $A_i$ at the letters of $\nu^{-1}(x)$; these have at most one element for monomial $A_i$ and at most
$d_i\le D$ for the $\nm$ others, so $\card{\sigma_x(B)}\le D^{\nm}\le D^{m_0}$. Let $a\le b$. As
$0\le1-b\le1$, $\Eab abr\le aN-aN(1-b)^{D^{m_0}}$; divide by $N>0$. If $b<a$, apply this to the
factors $A_i^{\mathsf T}$: a matrix is monomial if and only if its transpose is, their product is
$B^{\mathsf T}$ (\cref{def:mixed}), and $\sr{B^{\mathsf T}}(J,I)=\sr B(I,J)$, so
$\Eab ba\sr{B^{\mathsf T}}=\Eab abr$ (\cref{def:pairavg}).

(6)(b) Suppose $\nm_j\not\to\infty$: there is $m_0$ with $\nm_j\le m_0$ for infinitely many $j$, the
chosen indices; put $D'=\max(D,1)$. (i) By (a) with $D'$, the deficit at the interior pair is at least
$\min(a,b)(1-\max(a,b))^{D'^{m_0}}>0$ at every chosen index. (ii) Put
$\delta=(1/2)^{1+D'^{m_0}}$ and $\theta=\delta/4$; by (a) at $(1/2,1/2)$,
$\Eab{1/2}{1/2}r_j/N_j\le1/2-\delta$ at every chosen index. First $N_j\to\infty$: if $N_j\le M$, then
at $a_0=1/(2(M+1))$ the fixed size is $0$ and the mean is $0$, at distance $a_0$ from $\min(a_0,a_0)$,
so convergence at $(a_0,a_0)$ gives $N_j>M$ for all large $j$. Let $q_j=\flp{(1/2-\theta)N_j}$. In the mixture of \cref{lem:by-size}(4) for $\Eab{1/2}{1/2}r_j$, the
layers with both sizes at least $q_j$ have uniform averages at least $\Uab{q_j}{q_j}r_j$
(\cref{lem:by-size}(9), \cref{prop:ordinary-rank}(2)), and $\Uab{q_j}{q_j}r_j\le N_j$; hence, by
\cref{lem:size-err} with $c=\theta N_j$,
\[
\Eab{1/2}{1/2}r_j\ge\Uab{q_j}{q_j}r_j-2N_j\bern{1/2}{\nset{N_j}}\ind{\card I<q_j}
\ge\Uab{q_j}{q_j}r_j-\frac1{2\theta^2}.
\]
By (ii) at $(1/2-\theta,1/2-\theta)$, $\Uab{q_j}{q_j}r_j>(1/2-2\theta)N_j$ for all large $j$, so at a chosen
index with $1/(2\theta^2N_j)<2\theta$, $\Eab{1/2}{1/2}r_j/N_j>1/2-\delta$, a contradiction. (iii) implies
(ii) by the first fact.

(7)(a) $\UD D\nm$ decreases in $\nm$ and tends to $0$. Choose $m_0$ with $\UD D{m_0}\le\varepsilon/4$,
$2^{m_0}\varepsilon^3\ge32$, $2^{m_0}\varepsilon^2\ge2$ and $2^{m_0}\varepsilon\ge4$. If $\nm\ge m_0$,
then $N\ge2^{m_0}$ by (5)(b), and (4)(b) with $c=\varepsilon/4$ and (4)(c) with $e=\varepsilon/4$ give
the two bounds, since $1/(N\varepsilon)\le\varepsilon/2$, $8/(\varepsilon^2N)\le\varepsilon/4$ and
$1/N\le\varepsilon/4$. (b) By \cref{lem:by-size}(5),
$\abs{\Eab abf-z}\le\Eab ab\abs{f-z}$, so (ii), and hence (i), gives $\Eab abr_j/N_j\to\min(a,b)$ at
every pair and $\nm_j\to\infty$ by \cref{thm:mixed-rank}(4)(b). If $\nm_j\to\infty$, (a) gives (i), (ii)
and (iii). Finally (iii) implies $\nm_j\to\infty$ by (6)(b)(iii).

(8)(a) Let $s+t\le1-c$. Then $s+c\le1$, $\ner C(s+c,t)\ge s+c+t-U$ and $\ner C(s,t)\le s+t$
(\cref{prop:cfg-rank}(2)(f)). By \cref{prop:cfg-rank}(2)(h) and the mean value theorem some
$\xi\in(s,s+c)$ has $\mgain C(\xi,t)=(\ner C(s+c,t)-\ner C(s,t))/c\ge1-U/c$, and
$\mgain C(s,t)\ge\mgain C(\xi,t)$ by \cref{prop:cfg-rank}(2)(g). If $1+c\le s+t$, the same argument on
$(s-c,s)$, with $\ner C(s-c,t)\ge1-U$ and $\ner C(s,t)\le1$, gives $\mgain C(s,t)\le U/c$. (b) and
(c) are (a) with (4)(a) and with \cref{prop:uniform-profile}(1)(b), since $\ner{\Wk k}=\ner k$.
\end{proof}

\section{Triangular matrices and minors}\label{sec:rank-consequences}

This section proves \cref{thm:rank} and \cref{prop:triangular-deficit}, and counts nonzero minors
(\cref{sec:minors}). Throughout, $K$ is a field, $A$ is a $d\times d$ matrix over $K$,
$\Bk k=A^{\otimes k}$, $N=d^k$, $\ner k$ is the profile of \cref{def:words} and $r=\sr{\Bk k}$.

\subsection{Powers and the proof of the rank corollary}\label{sec:rank-powers}\label{sec:rank-proof}

A power is the mixed product of a constant family, and for a unit that is not monomial every factor
counts in $\nm$; this turns \cref{thm:mixed-rank}(1) into a rate in $k$.

\begin{proposition}\label{prop:uniform-profile}
Let $d\in\N$ and let $A$ be a $d\times d$ matrix over $K$ that is a unit.
\begin{enumerate}
\item If $A$ is not monomial, then for every $k\in\N$:
\begin{enumerate}
\item for all $a,b\in\R$ with $0\le a\le1$ and $0\le b\le1$,
\[
0\le\min(a,b)-\frac{\Eab ab\sr{\Bk k}}{d^k}\le\frac{13(d+1)^2\,2^d}{\sqrt{\log(2+k)}};
\]
\item for all $s,t\in\R$ with $0\le s\le1$ and $0\le t\le1$,
\[
0\le\min(s+t,1)-\ner k(s,t)\le\frac{13(d+1)^2\,2^d}{\sqrt{\log(2+k)}}.
\]
\end{enumerate}
\item
\begin{enumerate}
\item If $d>0$, then for every $k\in\N$, $0\le s\le1$ and $0\le t\le1$,
\[
\abs{\ner k(s,t)-\min(s+t,1)}\le4\Jk k(t).
\]
\item If $A$ is not monomial, then for every $\varepsilon>0$ there is $k_0\in\N$ such that
$\abs{\ner k(s,t)-\min(s+t,1)}\le\varepsilon$ for all $k\ge k_0$ and all $s,t\in[0,1]$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By \cref{prop:ordinary-rank}(1), $d\ge2$. The constant family $d_i=d$, $A_i=A$ on $\nset k$ has
order $N=d^k>0$ and $\nm=k$. Its product $B$ and $\Bk k$ are both $\Wk k$ reindexed on both sides
(\cref{def:mixed,def:kronpow}), so by \cref{prop:cfg-rank}(2)(j) and \cref{lem:succ-double}(b),
$\ner B=\ner{\Bk k}=\ner k$. (a) By \cref{thm:mixed-rank}(1) with $D=d$ the bound holds for $\sr B$,
and by \cref{prop:ordinary-rank}(5) both deficits equal $\min(1-a+b,1)-\ner k(1-a,b)$. (b) Apply (a)
at $a=1-s$, $b=t$ with \cref{prop:ordinary-rank}(5).

(2)(a) The matrix $\Wk k$ is a unit by \cref{lem:succ-double}(c), on $d^k>0$ words. With
$b(u)=\mgain{\Wk k}(u,t)$, \cref{prop:cfg-rank}(2)(e) to (h) give $\ner k(s,t)=t+\int_0^sb$,
$\int_0^1b=1-t$, and $b$ is continuous, decreasing on $[0,1]$ with values in $[0,1]$ there. By
\cref{lem:rounding}, \cref{def:words} and $\Jk k(t)\ge0$, $\abs{\int_0^sb-\min(s,1-t)}\le\Jk k(t)\le4\Jk k(t)$, and
$\min(s+t,1)=t+\min(s,1-t)$.

(2)(b) Put $C=13(d+1)^2\,2^d$ and $k_0=\lceil\exp((C/\varepsilon)^2)\rceil$. For $k\ge k_0$,
$\sqrt{\log(2+k)}\ge C/\varepsilon$, and (1)(b) gives the claim.
\end{proof}

For monomial matrices the mean rank is computed exactly; this is the second clause of \cref{thm:rank}.

\begin{lemma}\label{lem:weighted-perm}
Let $K$ be a field.
\begin{enumerate}
\item Let $\iota$ be a finite set, $\pi$ a permutation of $\iota$, $c\colon\iota\to K$ with
$c(x)\ne0$ for every $x$, and $C$ the matrix on $\iota$ with $C_{xy}=c(x)$ if $y=\pi(x)$ and
$C_{xy}=0$ otherwise. Then for all $S,T\subseteq\iota$ and $s,t\in\R$,
\[
\cfg C(S,T)=\card{S\cup\pi^{-1}(T)},\qquad \Bern s\er C=(s+t-st)\card\iota,
\]
where $\er C$ is taken at $t$.
\item If $A$ is a monomial $d\times d$ matrix over $K$ and $k\in\N$, there are a permutation $\pi$
of $\nset N$ and $c\colon\nset N\to K$ with $c(x)\ne0$ for every $x$ such that
$(\Bk k)_{xy}=c(x)$ if $y=\pi(x)$ and $(\Bk k)_{xy}=0$ otherwise.
\item If $A$ is a monomial $d\times d$ matrix over $K$, then for all $k\in\N$ and $a,b\in\R$,
$\Eab ab\sr{\Bk k}=abN$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The column of $C$ at $y$ is $c(\pi^{-1}y)\,e_{\pi^{-1}y}$, so the vectors $e_x$, $x\in S$, and
$C_y$, $y\in T$, span the coordinate space of $S\cup\pi^{-1}(T)$, and $\cfg C(S,T)=\card{S\cup\pi^{-1}(T)}$
by \cref{prop:cfg-rank}(1)(e). Reindexing the average over $T$ by $T\mapsto\pi^{-1}(T)$
(\cref{lem:bern-split}(2)(f)) gives $\er C(S)=\Bern t[U\mapsto\card{S\cup U}]$, and
\cref{lem:bern-split}(4)(a), (3)(b) give $\Bern s\er C=\Bern{s+t-st}[U\mapsto\card U]=(s+t-st)\card\iota$.

(2) Every row and every column of $A$ has exactly one nonzero entry, so $A_{ij}=w(i)\ne0$ if
$j=\sigma(i)$ and $0$ otherwise, for a permutation $\sigma$ of $\nset d$. Let
$\wrd(\pi(x))_l=\sigma(\wrd(x)_l)$ and $c(x)=\prod_lw(\wrd(x)_l)$. The entry
$(\Bk k)_{xy}=\prod_lA_{\wrd(x)_l,\wrd(y)_l}$ is $c(x)$ if $y=\pi(x)$, and otherwise some letter has
$\wrd(y)_l\ne\sigma(\wrd(x)_l)$ and the entry vanishes.

(3) By \cref{prop:ordinary-rank}(3) and (1), (2) with $s=1-a$ and $t=b$,
$\Eab ab\sr{\Bk k}=((1-a)+b-(1-a)b)N-(1-a)N=abN$.
\end{proof}

For the matrix $\Tri$ the rank is bounded by a layer of binary supports chosen before the sets are
sampled; at the top layer this is a single missing pivot, which bounds the probability of full rank
(the third clause of \cref{thm:rank}). For $x\in\nset{2^k}$ let $\omega(x)$ be the set of positions
$l\in\nset k$ with $\wrd(x)_l=1$ and $w_x=\card{\omega(x)}$; as $x\mapsto\omega(x)$ is a bijection
onto the subsets of $\nset k$, exactly $\binom kj$ elements $x$ have $w_x=j$. Write
$i_x=\ind{x\in I}$ and $j_x=\ind{x\in J}$.

\begin{proposition}\label{prop:missing-pivot}
Let $K$ be a field, $A=\Tri$ over $K$, and $k\in\N$, so that $N=2^k$.
\begin{enumerate}
\item For every $\mu\in\N$ and all $I,J\subseteq\nset N$,
\[
r(I,J)\le\sum_{x\in\nset N}\Bigl(i_x\bigl(1-\ind{w_x>\mu}-\ind{w_x=\mu}\bigr)
+\ind{w_x=\mu}\,i_xj_x+\ind{w_x>\mu}\,j_x\Bigr).
\]
\item For all real $a,b$ with $0<a<b<1$,
\[
\Eab ab\ind{\sr{\Bk k}(I,J)=\min(\card I,\card J)}\le1-a(1-b)+\frac1{(b-a)^2\,2^{k+1}}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $A_{uv}=0$ exactly for $u=1$, $v=0$, the entry $(\Bk k)_{xy}=\prod_lA_{\wrd(x)_l,\wrd(y)_l}$
is nonzero only if $\omega(x)\subseteq\omega(y)$, and then $w_x\le w_y$ with equality only for $x=y$.
If $C$ is a matrix on $\nset n$ and $C_{xy}=0$ for $x\in U$, $y\notin U$, then
$\sr C(I,J)\le\card{I\setminus U}+\card{J\cap U}$: the rows of $C[I,J]$ in $I\setminus U$ have rank at
most their number, and those in $I\cap U$ vanish outside the columns $J\cap U$. Let $U$ consist of
the $x$ with $w_x>\mu$ and of the $x\in I\setminus J$ with $w_x=\mu$. If $x\in U$ and
$(\Bk k)_{xy}\ne0$, then $y=x$ or $w_y>w_x\ge\mu$, so $y\in U$. Counting position by position, $x$
contributes $i_x$ to $\card{I\setminus U}+\card{J\cap U}$ if $w_x<\mu$, $j_x$ if $w_x>\mu$, and
$i_xj_x$ if $w_x=\mu$, since then $x\in I\setminus U$ exactly when $x\in I\cap J$ and $x\notin J\cap U$.

(2) Let $x$ be the element whose letters are all $1$; the row of $\Bk k$ at $x$ vanishes outside
the column $x$, as the factor $A_{1,0}$ occurs. Put $c=(b-a)N>0$ and
$\Delta(I,J)=(\card I-aN)-(\card J-bN)$. For all $I,J$,
\[
\ind{r=\min(\card I,\card J)}\le1-i_x(1-j_x)+\Delta(I,J)^2/c^2 .
\]
The first two terms of the right side together are $1-\ind{x\in I,\ x\notin J}$, which is
nonnegative, and the last term is nonnegative. So the inequality holds unless
$r=\min(\card I,\card J)$, $x\in I$ and $x\notin J$; then the row at $x$ of $\Bk k[I,J]$ is zero, so
$r\le\card I-1$, hence $\card J+1\le\card I$ and $\Delta(I,J)\ge1+(b-a)N>c$. Average with
\cref{lem:by-size}(5): by \cref{lem:by-size}(2) and \cref{lem:bern-split}(1)(h), (3)(a),
$\Eab abi_x=a$ and $\Eab abi_xj_x=ab$, so the first part contributes $1-a(1-b)$. By
\cref{lem:bern-split}(3)(b), (d) and the independence of $I$ and $J$,
$\Eab ab\Delta^2=(a(1-a)+b(1-b))N\le N/2$, so the last term contributes at most
$N/(2c^2)=1/((b-a)^2\,2^{k+1})$.
\end{proof}

\subsubsection{Proof of the rank corollary}\label{sec:proof-rank}

\begin{proof}[Proof of \cref{thm:rank}]
First clause. Let $A$ be a unit that is not monomial and $\varepsilon>0$; then $d\ge2$
(\cref{prop:ordinary-rank}(1)). Put $C=13(d+1)^2\,2^d$, $k_1=\lceil\exp((4C/\varepsilon)^2)\rceil$,
take $k_2\in\N$ with $k_2>2/\varepsilon^2+4/\varepsilon$ and let $k\ge\max(k_1,k_2)$. Then
$C/\sqrt{\log(2+k)}\le\varepsilon/4$, and as $N=d^k>k$, $N\varepsilon^2\ge2$ and $N\varepsilon\ge4$.
By \cref{prop:uniform-profile}(1)(a), $0\le\min(a,b)-\Eab ab\sr{\Bk k}/N\le\varepsilon/4$ for all
$a,b\in[0,1]$, which gives the first bound and the hypothesis of \cref{prop:abs-err}(3) with
$u=\varepsilon/4$. \Cref{prop:abs-err}(1) and (3) give
\[
\Eab ab\Bigl|\frac{\sr{\Bk k}}N-\min(a,b)\Bigr|\le\frac\varepsilon4+\frac1{2\sqrt N}\le\varepsilon,
\qquad
\Uab{\flp{aN}}{\flp{bN}}\Bigl|\frac{\sr{\Bk k}}N-\min(a,b)\Bigr|\le\frac\varepsilon4+\frac1N\le\varepsilon .
\]
The threshold depends only on $d$ and $\varepsilon$.

Second clause. This is \cref{lem:weighted-perm}(3).

Third clause. This is \cref{prop:missing-pivot}(2).
\end{proof}

\subsection{The triangular example}\label{sec:proof-triangular}

The deficit of \cref{prop:triangular-deficit} comes from the layer $w_x=\fl{k/2}$ of
\cref{prop:missing-pivot}(1), whose size is a middle binomial coefficient.

\begin{lemma}\label{lem:central-binom}
Let $k\in\N$.
\begin{enumerate}
\item If $k\ge1$ and $h=\fl{(k+1)/2}$, then $2^k\le2\sqrt h\binom k{\fl{k/2}}$.
\item $2^k/\sqrt{2k+2}\le\binom k{\fl{k/2}}$.
\item $\sqrt{2/\pi}\,k/(k+1)\le\sqrt k\binom k{\fl{k/2}}/2^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $c_n=\binom{2n}n$, so that $(n+1)c_{n+1}=2(2n+1)c_n$. For $n\ge1$, $16^n\le4nc_n^2$, by induction:
both sides are $16$ at $n=1$, and
$n(n+1)16^{n+1}\le4(2n+1)^2\cdot4nc_n^2=n(n+1)\cdot4(n+1)c_{n+1}^2$, since
$16n(n+1)\le4(2n+1)^2$. Let $k\ge1$. If $k=2n$, then $h=n$ and this is $4^k\le4h\binom k{\fl{k/2}}^2$.
If $k=2n+1$, then $h=n+1$ and $c_{n+1}=2\binom{2n+1}n$ by Pascal's rule and symmetry, and the bound at
$n+1$ divided by $4$ is again $4^k\le4h\binom k{\fl{k/2}}^2$. Taking square roots gives (1). For (2),
at $k=0$ the claim is $1/\sqrt2\le1$; for $k\ge1$, $4h\le2k+2$, so
$4^k\le(2k+2)\binom k{\fl{k/2}}^2$, and we take square roots. For (3), the Wallis product
$\prod_{i=1}^n\frac{(2i)^2}{(2i-1)(2i+1)}=\frac{16^n}{(2n+1)c_n^2}$ increases to $\pi/2$, so
$2\cdot16^n\le\pi(2n+1)c_n^2$. If $k=2n$, multiplying by $2n$ and using $2n\le2n+1$ gives
$2k\,4^k\le\pi(k+1)^2\binom k{\fl{k/2}}^2$. If $k=2n+1$, then $c_{n+1}=2\binom kn$, and the bound at
$n+1$ multiplied by $(2n+1)/4$, with $(2n+1)(2n+3)\le(2n+2)^2$, gives the same inequality. Taking square roots
and multiplying by $\sqrt k/2^k$ gives (3).
\end{proof}

\begin{proof}[Proof of \cref{prop:triangular-deficit}]
Here $A=\Tri$, $N=2^k$ and $r=\sr{\Bk k}$.

(1) Let $\mu=\fl{k/2}$. Average \cref{prop:missing-pivot}(1) with \cref{lem:by-size}(5), using
$0\le a\le1$. By \cref{lem:by-size}(2), \cref{lem:bern-split}(1)(c), (h) and (3)(a),
$\Eab aai_x=\Eab aaj_x=a$ and $\Eab aai_xj_x=a^2$, so every position contributes $a$, except the
$\binom k\mu$ positions with $w_x=\mu$, which contribute $a^2$. Hence
$\Eab aar\le a2^k-a(1-a)\binom k{\fl{k/2}}$. For $k\ge1$ and $h=\fl{(k+1)/2}=\lceil k/2\rceil$,
\cref{lem:central-binom}(1) and $a(1-a)\ge0$ give
\[
\frac{a(1-a)}{2\sqrt h}\le\frac{a(1-a)}{2^k}\binom k{\fl{k/2}}\le a-\frac{\Eab aar}{2^k}.
\]

(2)(a) Multiply \cref{lem:central-binom}(2) by $a(1-a)/2^k\ge0$ and use the first inequality of (1)
divided by $2^k$.

(2)(b) Put $\delta=a-\Eab aar/2^k$. As $1\le\lceil k/2\rceil\le k$, (1) gives
$a(1-a)/2\le\sqrt{\lceil k/2\rceil}\,\delta\le\sqrt k\,\delta$, using $\delta\ge0$. Pointwise
$a-r/2^k\le\abs{r/2^k-a}$, so by \cref{lem:by-size}(5) and linearity
$\delta\le\Eab aa\abs{r/2^k-a}$, and multiplying by $\sqrt k$ gives the second inequality.

(2)(c) For $0<a<1$ and $\delta_k=a-\Eab aar/2^k$, by (2)(b) the sequence $\sqrt k\,\delta_k$ is at least $a(1-a)/2>0$ for every
$k\ge1$, so it does not tend to $0$; and if $\abs{\Eab aar/2^k-a}\le\varepsilon(k)$ for all $k$, then
$\delta_k\le\varepsilon(k)$ and $\sqrt k\,\varepsilon(k)\ge a(1-a)/2$ for $k\ge1$.

(2)(d) Multiply \cref{lem:central-binom}(3) by $a(1-a)\ge0$ and use the first inequality of (1)
multiplied by $\sqrt k/2^k$. Given $c<\sqrt{2/\pi}\,a(1-a)$, take $k_0$ with
$c\le\sqrt{2/\pi}\,a(1-a)\,k/(k+1)$ for $k\ge k_0$, which exists as $k/(k+1)\to1$ and
$a(1-a)\ge0$.
\end{proof}

The same layer bounds the mean rank under uniform sampling of two sets of one fixed size.

\begin{corollary}\label{cor:triangular-fixed}
Let $A=\Tri$ over $K$ and $r=\sr{\Bk k}$ for $k\in\N$.
\begin{enumerate}
\item For all $k,q\in\N$ with $q\le2^k$ and $u=q/2^k$,
\[
u(1-u)\binom k{\fl{k/2}}\le q-\Uab qqr,\qquad
\sqrt{\frac2\pi}\,u(1-u)\,\frac k{k+1}\le\sqrt k\,\frac{q-\Uab qqr}{2^k}.
\]
\item Let $a\in\R$ and $q=\flp{a2^k}$.
\begin{enumerate}
\item If $0<a<1$, then for every $c<1$ there is $k_0\in\N$ such that for all $k\ge k_0$,
\[
c\,a(1-a)\binom k{\fl{k/2}}\le q-\Uab qqr .
\]
\item If $0\le a\le1$, then for every $c<\sqrt{2/\pi}\,a(1-a)$ there is $k_0\in\N$ such that
$c\le\sqrt k\,(q-\Uab qqr)/2^k$ for all $k\ge k_0$.
\end{enumerate}
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Let $N=2^k$ and $\mu=\fl{k/2}$. By \cref{prop:missing-pivot}(1) and \cref{lem:by-size}(6),
$\Uab qqr$ is at most the uniform average of the right side, and the uniform average, a finite
average with denominator $\binom Nq^2>0$, is linear. By symmetry the number of $q$-subsets containing
$x$ is independent of $x$. Summing this number over $x$ counts the $q\binom Nq$ incidences. Since
$N>0$, the number for each $x$ is $q\binom Nq/N$, including when $q=0$. Hence
$\Uab qqi_x=\Uab qqj_x=u$ and, $I$ and $J$ being chosen independently, $\Uab qqi_xj_x=u^2$. As in the
proof of \cref{prop:triangular-deficit}(1), $\Uab qqr\le uN-u(1-u)\binom k\mu=q-u(1-u)\binom k\mu$.
Multiplying by $\sqrt k/2^k$ and using \cref{lem:central-binom}(3) gives the second inequality.

(2) For $a\ge0$, $q\le a2^k<q+1$, so $u=q/2^k\to a$ and $u(1-u)\to a(1-a)$; for $a\le1$ also
$q\le2^k$. (a) As $a(1-a)>0$ and $c<1$, $u(1-u)\ge c\,a(1-a)$ for all large $k$, and the first
inequality of (1) gives the claim. (b) As $u(1-u)\,k/(k+1)\to a(1-a)$, the second inequality of (1)
gives the claim.
\end{proof}

\subsection{Binomial estimates and elementary counts}\label{sec:minor-counts}\label{sec:minors}

This part proves the minor count \cref{thm:minors} and the layer-count \cref{cor:c3}. For $n>0$ and
$0\le L\le n$, the bound $\mcs L(B)\le\binom nL^2$ gives $\log_2\mcs L(B)/n\le2h_2(L/n)$. For the
lower bound, a pair $(I,J)$ of order $L$ whose rank deficiency $L-\sr B(I,J)$ is small is repaired
into a pair $(I',J)$ with a nonzero minor by changing few rows (\cref{prop:repair}); the fixed-size
estimate of \cref{thm:rank}(1) shows that most pairs have small deficiency, and each repaired pair
arises from few pairs. Throughout, $h$ and $h_2$ are the binary entropies of \cref{sec:conventions}.

We use the following standard estimates. Let $n\in\N$. For $n>0$ and $L\le n$,
\[
\frac{\exp(nh(L/n))}{n+1}\le\binom nL\le\exp(nh(L/n)).
\]
Indeed the terms $T_j=\binom njL^j(n-L)^{n-j}$ sum to $n^n$, and
$T_{j+1}(j+1)(n-L)=T_j(n-j)L$ shows that $T_L$ is the largest (for $L=n$ every $T_j$ with $j<n$
vanishes), so $n^n/(n+1)\le T_L\le n^n$; and
$T_L/n^n=\binom nL(L/n)^L(1-L/n)^{n-L}=\binom nL\exp(-nh(L/n))$. For $0<c\le1/2$ and $j\le cn$,
$c^j(1-c)^{n-j}\ge\exp(-nh(c))$, since the difference of the logarithms is
$(cn-j)(\log(1-c)-\log c)\ge0$; summing $\binom njc^j(1-c)^{n-j}$ over $j\le\flp{cn}$ gives
$\sum_{j\le\flp{cn}}\binom nj\le\exp(nh(c))$. For $I_0\subseteq\nset n$ and $r\in\N$, the sets $I$ with
$\card{I\sd I_0}\le r$ number at most $\sum_{j\le r}\binom nj$, since $I\mapsto I\sd I_0$ is injective.

For an $n\times n$ matrix $B$ over a field and $I,J\subseteq\nset n$, $\mnr B(I,J)\ne0$ if and only if
$\card I=\card J$ and $\sr B(I,J)=\card I$, as a square matrix has nonzero determinant exactly when
its rank equals its size; the empty minor is $1$, so $\mc(B)\ge1$. Taking a basis among the rows of
$B[I,J]$ and then among the columns of the selected rows gives $R\subseteq I$ and $S\subseteq J$ with
$\card R=\card S=\sr B(I,J)$ and $\mnr B(R,S)\ne0$. The rows of a unit indexed by $Z$ have rank
$\card Z$. Moreover $\mcs p(B)\le\binom np^2$ and $\mcs p(B)\le\mc(B)\le4^n$. If $C_{xy}=c(x)$ for
$y=\pi(x)$ and $C_{xy}=0$ otherwise, with $\pi$ a permutation and $c(x)\ne0$, then
$\mnr C(I,J)\ne0$ if and only if $J=\pi(I)$: by \cref{prop:ordinary-rank}(2) and
\cref{lem:weighted-perm}(1), $\sr C(I,J)=\card{\cmp I\cup\pi^{-1}(J)}-\card{\cmp I}$, which equals
$\card I$ for $\card I=\card J$ exactly when $I\subseteq\pi^{-1}(J)$, that is $\pi(I)=J$. By \cref{lem:weighted-perm}(2) this applies to $\Bk k$ for a
monomial $A$, so $\mc(\Bk k)=2^{d^k}$.

\subsection{Repair}\label{sec:minors-entropy}

The repair step keeps the column set and exchanges few rows.

\begin{proposition}\label{prop:repair}
Let $K$ be a field, $n\in\N$, $B$ an $n\times n$ matrix over $K$ that is a unit, and
$I,J\subseteq\nset n$ with $\card I=\card J$. There is $I'\subseteq\nset n$ with $\card{I'}=\card I$,
\[
\card{I\sd I'}\le2\bigl(\card I-\sr B(I,J)\bigr)\qquad\text{and}\qquad\mnr B(I',J)\ne0 .
\]
\end{proposition}

\begin{proof}
Let $r=\sr B(I,J)$ and take $R\subseteq I$, $S\subseteq J$ with $\card R=\card S=r$ and
$\mnr B(R,S)\ne0$ (\cref{sec:minor-counts}). Then $\rk B[R,S]=\card R$, so the rows of $B[\nset n,J]$
indexed by $R$ are linearly independent; extend them to a basis of the row space of $B[\nset n,J]$,
indexed by $I'\supseteq R$. The columns of $B$ indexed by $J$ are rows of its transpose, which is a unit, so they have rank
$\card J$, so
$\card{I'}=\rk B[\nset n,J]=\card J=\card I$, $\sr B(I',J)=\card{I'}$ and $\mnr B(I',J)\ne0$. As
$R\subseteq I\cap I'$,
\[
\card{I\sd I'}\le\card{I\setminus R}+\card{I'\setminus R}=2(\card I-r). \qedhere
\]
\end{proof}

\subsection{Counting the repaired pairs}\label{sec:minors-count}

The limit of \cref{thm:minors} holds uniformly in the order, including the orders $0$ and $N$, and the
nonsingular pairs of every layer form a fraction of it that decays more slowly than every exponential
in $N$. The argument uses only the fixed-size rank estimate, so it applies to every sequence of units
over varying fields that satisfies this estimate; for weighted permutation matrices, which include the
powers of monomial matrices, the counts are exact.

\begin{theorem}\label{cor:c3}
Let $K$ be a field and $A$ a $d\times d$ matrix over $K$, and write $\Bk k=A^{\otimes k}$, $N=d^k$
and $r=\sr{\Bk k}$.
\begin{enumerate}
\item Let $A$ be a unit that is not monomial.
\begin{enumerate}
\item For every $v>0$ there is $k_0\in\N$ such that for all $k\ge k_0$ and all $L\in\N$ with $L\le N$,
\[
\Bigl|\frac{\log_2\mcs L(\Bk k)}N-\frac{2h(L/N)}{\log2}\Bigr|\le v .
\]
\item If $L_k\in\N$ with $L_k\le N$ for every $k$ and $L_k/N\to a$, then
$\log_2\mcs{L_k}(\Bk k)/N\to2h(a)/\log2$.
\end{enumerate}
\item Let $A$ be a unit that is not monomial. For every $v>0$ there is $k_0\in\N$ such that for all
$k\ge k_0$ and all $L\in\N$ with $L\le N$,
\[
2^{-vN}\le\frac{\mcs L(\Bk k)}{\binom NL^2}\le1 .
\]
\item Let $A$ be monomial.
\begin{enumerate}
\item $\mcs L(\Bk k)=\binom NL$ for all $k,L\in\N$.
\item If $d\ge2$, $L_k\in\N$ with $L_k\le N$ for every $k$ and $L_k/N\to a$, then
$\log_2\mcs{L_k}(\Bk k)/N\to h(a)/\log2$.
\end{enumerate}
\item
\begin{enumerate}
\item Let $k\in\N$ with $N>0$, $a,\varepsilon\in\R$ with $0\le a\le1$, and $p=\flp{aN}$. If
$\Uab pp\abs{r/N-\min(a,a)}\le\varepsilon$, then $\Uab pp(p-r)\le\varepsilon N$.
\item If $A$ is a unit that is not monomial, then for every real $a$ with $0<a<1$,
\[
\lim_{k\to\infty}\frac{\log_2\mcs{\flp{aN}}(\Bk k)}N=\frac{2h(a)}{\log2}.
\]
\item For every $a\in\R$, $2\bigl(-a\log_2a-(1-a)\log_2(1-a)\bigr)=2h(a)/\log2$.
\end{enumerate}
\item
\begin{enumerate}
\item Let $n\in\N$, $\pi$ a permutation of $\nset n$, $c\colon\nset n\to K$ with $c(x)\ne0$ for every
$x$, and $C$ the matrix with $C_{xy}=c(x)$ if $y=\pi(x)$ and $C_{xy}=0$ otherwise. Then
$\mcs L(C)=\binom nL$ for every $L\in\N$, and $\mc(C)=2^n$.
\item For every $j\in\N$ let $K_j$ be a field, $n_j\in\N$ and $B_j$ an $n_j\times n_j$ matrix over
$K_j$ that is a unit, with $n_j\to\infty$, and assume: for every $\varepsilon>0$ there is
$j_0\in\N$ such that for all $j\ge j_0$ and all $a\in\R$ with $0\le a\le1$, with
$q=\flp{an_j}$,
\[
\Uab qq\Bigl|\frac{\sr{B_j}}{n_j}-\min(a,a)\Bigr|\le\varepsilon .
\]
Then:
\begin{enumerate}[label=(\roman*)]
\item for every $v>0$ there is $j_0\in\N$ such that
$\abs{\log_2\mcs L(B_j)/n_j-2h(L/n_j)/\log2}\le v$ for all $j\ge j_0$ and all $L\in\N$ with
$L\le n_j$;
\item if $L_j\in\N$ with $L_j\le n_j$ for every $j$ and $L_j/n_j\to a$, then
$\log_2\mcs{L_j}(B_j)/n_j\to2h(a)/\log2$;
\item for every $v>0$ there is $j_0\in\N$ such that
$2^{-vn_j}\le\mcs L(B_j)/\binom{n_j}L^2\le1$ for all $j\ge j_0$ and all $L\in\N$ with $L\le n_j$;
\item $\log_2\mc(B_j)/n_j\to2$.
\end{enumerate}
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Two steps come first. Let $n>0$, let $B$ be an $n\times n$ matrix over a field and $L\le n$.

Step 1. If $B$ is a unit, $0<\varepsilon\le1/4$, $\gamma\le\varepsilon/2$ and
$\Uab LL(L-\sr B)\le\gamma n$, then $\binom nL^2/(2\exp(nh(2\varepsilon)))\le\mcs L(B)$. Indeed, on the
set $P$ of the $\binom nL^2$ pairs with $\card I=\card J=L$ the deficiency $L-\sr B(I,J)$ is
nonnegative (\cref{prop:ordinary-rank}(2)) and, by \cref{lem:by-size}(3), its sum is at most
$\binom nL^2\gamma n$; so at most half of the pairs have deficiency above $\varepsilon n$, and the set
$G$ of the others has at least $\binom nL^2/2$ elements. For $(I,J)\in G$, \cref{prop:repair} gives
$g(I,J)$ with $\card{g(I,J)}=L$, $\mnr B(g(I,J),J)\ne0$ and $\card{I\sd g(I,J)}\le\flp{2\varepsilon n}$.
The map $(I,J)\mapsto(g(I,J),J)$ sends $G$ into the pairs counted by $\mcs L(B)$; on a fibre it is
determined by $I$, and $\card{I\sd g(I,J)}\le\flp{2\varepsilon n}$, so each fibre has at most
$\sum_{j\le\flp{2\varepsilon n}}\binom nj\le\exp(nh(2\varepsilon))$ elements (\cref{sec:minor-counts},
with $c=2\varepsilon\le1/2$). Counting $G$ by fibres gives
$\binom nL^2/2\le\card G\le\exp(nh(2\varepsilon))\,\mcs L(B)$.

Step 2. $\log_2\mcs L(B)/n\le2h(L/n)/\log2$: if $\mcs L(B)=0$ the left side is $0\le2h(L/n)/\log2$,
and otherwise $\mcs L(B)\le\binom nL^2\le\exp(2nh(L/n))$. If moreover $B$ is a unit,
$0<\varepsilon\le1/4$ and $\Uab LL(L-\sr B)\le(\varepsilon/2)n$, Step 1 and the lower binomial bound give
\[
\frac{\log_2\mcs L(B)}n\ge\frac{2h(L/n)}{\log2}-\frac{h(2\varepsilon)}{\log2}
-\frac{2\log(n+1)/n+(\log2)/n}{\log2}.
\]

(4)(a) Since $p\le aN$, pointwise $p-r\le N\abs{r/N-a}$, and \cref{lem:by-size}(6), (7) give the claim.

(1)(a) By \cref{prop:ordinary-rank}(1), $d\ge2$, so $N\to\infty$, and $\Bk k$ is a unit by
\cref{lem:succ-double}(c). As $h$ is continuous with $h(0)=0$, choose $0<\varepsilon\le1/4$ with
$h(2\varepsilon)/\log2<v/2$, and $k_0$ of \cref{thm:rank}(1) for the tolerance $\varepsilon/2$. For
$L\le N$ and $a=L/N$, $\flp{aN}=L$, and (4)(a) gives $\Uab LL(L-r)\le(\varepsilon/2)N$ for $k\ge k_0$.
Step 2 gives the upper bound and the lower bound up to $h(2\varepsilon)/\log2<v/2$ and a term that
tends to $0$, since $\log(N+1)/N\to0$. (1)(b) follows from (1)(a) with $v/2$ and the continuity of $h$.

(2) Take $\varepsilon$ and $k_0$ as in (1)(a) with $h(2\varepsilon)\le(v/2)\log2$, and enlarge $k_0$ so
that $Nv\ge2$. Step 1 with $\gamma=\varepsilon/2$ and
$2^{-vN}\le\exp(-\log2-Nh(2\varepsilon))$ give the lower bound; the upper bound is
$\mcs L(\Bk k)\le\binom NL^2$.

(3)(a) is (5)(a) for $\Bk k$, by \cref{lem:weighted-perm}(2). (3)(b) By (3)(a) and the binomial
bounds, $h(L_k/N)-\log(N+1)/N\le\log\mcs{L_k}(\Bk k)/N\le h(L_k/N)$, and $\log(N+1)/N\to0$ as $d\ge2$; divide by $\log2$, and both bounds tend to $h(a)/\log2$ by the continuity of $h$.

(4)(b) Here $d\ge2$ and $p_k=\flp{aN}$ satisfies $a-1/N\le p_k/N\le a$, so (1)(b) applies.
(4)(c) holds as $h(a)=-a\log a-(1-a)\log(1-a)$ and $\log_2x=\log x/\log2$.

(5)(a) By \cref{sec:minor-counts}, $I\mapsto(I,\pi(I))$ is a bijection from the subsets of size $L$
(from all subsets) onto the pairs counted by $\mcs L(C)$ (by $\mc(C)$).

(5)(b) Discard finitely many indices so that $n_j>0$. The argument of (4)(a) turns the hypothesis into
$\Uab qq(q-\sr{B_j})\le\varepsilon n_j$, and for $L\le n_j$ and $a=L/n_j$, $\flp{an_j}=L$. With this,
(i) and (iii) are proved as (1)(a) and (2), with $B_j$, $n_j$ and $j\to\infty$ in place of $\Bk k$, $N$
and $k\to\infty$, using $n_j\to\infty$; (ii) follows from (i) as (1)(b) from (1)(a). For (iv), apply
(ii) to $L_j=\flp{n_j/2}$, with $2h(1/2)/\log2=2$, and bound $\mc(B_j)$ between $\mcs{L_j}(B_j)$ and
$4^{n_j}$ as in the proof of \cref{thm:minors}.
\end{proof}

\subsubsection{Proof of the minor count}\label{sec:proof-minors}

\begin{proof}[Proof of \cref{thm:minors}]
(1) Let $A$ be a unit that is not monomial; then $d\ge2$ and $N>0$. The limit at order $\flp{aN}$ is
\cref{cor:c3}(4)(b), rewritten with (4)(c). With $a=1/2$, $h(1/2)=\log2$ gives
$\log_2\mcs{\flp{N/2}}(\Bk k)/N\to2$. By \cref{sec:minor-counts}, $1\le\mc(\Bk k)\le4^N$ and
$\mcs{\flp{N/2}}(\Bk k)\le\mc(\Bk k)$, so $\log_2\mc(\Bk k)/N$ lies between a sequence tending to $2$
(the logarithm of a zero count being $0$) and the constant $2$.

(2) If $A$ is monomial, $\mc(\Bk k)=2^{d^k}$ by \cref{sec:minor-counts}.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item Does the conclusion of \cref{thm:outputs} hold for every invertible $d\times d$ matrix $A$
over $\Fp$ that is not monomial, without the hypothesis that $A$ becomes upper triangular under
permutations of its rows and columns?
\item Determine the optimal uniform rates for the entropy and rank profiles, that is, the order in
$k$ of $\sup_{0\le s\le1}\abs{\Mk k(s)-\min(s,H)}$ in \cref{thm:outputs} and the order in $\nm$ of
$\sup_{a,b}(\min(a,b)-\Eab abr/N)$ in \cref{thm:mixed-rank}. In particular, for $A=\Tri$ over a
field and $0<a<1$, does the deficit $a-\Eab aa\sr{\Bk k}/2^k$ have order $k^{-1/2}$? A lower bound of
this order is \cref{prop:triangular-deficit}(2)(b).
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

The declarations for each statement are given in the corresponding row. Paths beginning with
\texttt{B0061}, \texttt{B0139} and \texttt{B0157} refer to the three pinned batches of
\cite{clarelab2026math}, at the commits
\href{https://github.com/clareLab/math/tree/\rev/batches/B0061}{\texttt{\StrLeft{\rev}{8}}},
\href{https://github.com/clareLab/math/tree/\revB/batches/B0139}{\texttt{\StrLeft{\revB}{8}}} and
\href{https://github.com/clareLab/math/tree/\revC/batches/B0157}{\texttt{\StrLeft{\revC}{8}}} of
their tags, and paths beginning with \texttt{B0034} to the unchanged copies of files of batch
\texttt{B0034} that these batches contain. Paths beginning with \texttt{P0024}, \texttt{P0024Polar}
and \texttt{P0024Mixed} refer to the paper's three projects, in the directories
\path{papers/P0024/lean}, \path{papers/P0024/lean-polar} and \path{papers/P0024/lean-mixed} of
\cite{li2026math}. Some rows combine declarations from more than one development. Names are
relative to the namespace of the file that contains them, and a declaration marked private is cited
by its name in the source file.

\input{leanmap}

\section{An explicit entropy gain}\label{app:gain}

This appendix proves the explicit gain used in \cref{prop:cond-gain}. It works with real functions on
a finite abelian group $G$, written additively; laws are as in \cref{def:entropy} and
$\Lnat(m)=\sum_{a\in G}\nml(m(a))$ is the entropy of \cref{def:condlaw}. The case used is $G=\Fp$.

\begin{definition}\label{def:shift-conv}
For real functions $m$, $q$ and $w$ on $G$ and $t\in G$ put
\[
m_t(x)=m(x-t),\qquad (m*w)(x)=\sum_{t\in G}w(t)\,m(x-t),\qquad D(m,q)=\sum_{x\in G}\bigl(m(x)-q(x)\bigr)^2 .
\]
\end{definition}

Thus $m*w=\sum_tw(t)m_t$ is the mixture of the translates of $m$ with the weights $w$. The lemma
below shows that $m*w$ is the law of a sum of independent observations and that mixing translates
raises the entropy by at least the mean squared distance of the translates from the mixture.

\begin{lemma}\label{lem:mix-translates}
\begin{enumerate}
\item If $m$ and $w$ are laws on $G$, then $m*w$ is a law. For real functions $P_1$ and $P_2$ on
finite sets $\Omega_1$ and $\Omega_2$ and maps $f\colon\Omega_1\to G$ and $g\colon\Omega_2\to G$, the law of
$(\omega_1,\omega_2)\mapsto f(\omega_1)+g(\omega_2)$ under $(\omega_1,\omega_2)\mapsto P_1(\omega_1)P_2(\omega_2)$
is $\lw{(P_1)}f*\lw{(P_2)}g$.
\item For real numbers $q$ and $M$ with $0\le q\le1$, $0\le M\le1$, and $q=0$ if $M=0$,
\[
\frac{(q-M)^2}{2}\le q\log q-q\log M-q+M .
\]
\item If $m$ and $w$ are laws on $G$, then
\[
\sum_{t\in G}w(t)\,D(m_t,m*w)\le\Lnat(m*w)-\Lnat(m).
\]
\item If $w$ is a law on $G$, then for all real functions $m$ and $q$ on $G$
\[
\sum_{t\in G}\sum_{t'\in G}w(t)w(t')\,D(m_t,m_{t'})\le2\sum_{t\in G}w(t)\,D(m_t,q).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The values $(m*w)(x)=\sum_tw(t)m(x-t)$ are nonnegative and at most $\sum_tw(t)=1$, and summing
over $x$ first gives $\sum_tw(t)\sum_xm(x-t)=1$, since $x\mapsto x-t$ is a bijection of $G$. For the
second assertion, the fibre of the pair $(f(\omega_1),g(\omega_2))$ over $(a,b)$ is the product of the
fibres of $f$ and $g$, so the pair has the law $(a,b)\mapsto\lw{(P_1)}f(a)\lw{(P_2)}g(b)$; by
\cref{prop:source-polymatroid}(1)(c) for $\varphi(a,b)=a+b$, the law of the sum at $z$ is
$\sum_{b\in G}\lw{(P_2)}g(b)\lw{(P_1)}f(z-b)$.

(2) If $q=0$ the claim is $M^2/2\le M$, true for $0\le M\le1$. Otherwise $M>0$ by hypothesis. For
fixed $M$ put $\phi(x)=x\log x-x\log M-x+M-(x-M)^2/2$ for $0<x\le1$. Then $\phi(M)=0$,
$\phi'(x)=\log x-\log M-(x-M)$ vanishes at $M$, and $\phi''(x)=1/x-1\ge0$, so $\phi$ is convex with
minimum $0$ at $M$, and $\phi(q)\ge0$.

(3) We first show: for laws $q$ and $M$ on a finite set with $q(x)=0$ whenever $M(x)=0$,
\[
\sum_x\bigl(q(x)-M(x)\bigr)^2\le\sum_{q(x)>0}q(x)\bigl(\log q(x)-\log M(x)\bigr).
\]
Let $P$ be the set where $q>M$, $\alpha=q(P)$ and $\beta=M(P)$. On $P$ and on its complement the
differences have constant sign and sums $\alpha-\beta$ and $-(\alpha-\beta)$, and a sum of squares of
numbers of one sign is at most the square of their sum, so the left side is at most $2(\alpha-\beta)^2$.
By the log-sum inequality on $P$ and on its complement, the right side is at least
$\alpha\log(\alpha/\beta)+(1-\alpha)\log((1-\alpha)/(1-\beta))$ when $0<\beta<1$, and this is at least
$2(\alpha-\beta)^2$ by the binary Pinsker inequality: as a function of $\beta\in(0,1)$ the difference
vanishes at $\beta=\alpha$ and has derivative $(\beta-\alpha)\bigl(1/(\beta(1-\beta))-4\bigr)$, of the
sign of $\beta-\alpha$. If $\beta=0$, then $\alpha=0$, and if $\beta=1$, then $\alpha=1$, since $q$
vanishes where $M$ does; in both cases the left side is at most $2(\alpha-\beta)^2=0$.

Fix $t$ with $w(t)>0$; then $(m*w)(x)\ge w(t)m(x-t)$, so $m_t$ vanishes where $m*w$ does, and both are
laws by (1). The claim for $q=m_t$ and $M=m*w$, multiplied by $w(t)$ and summed over $t$ (terms with
$w(t)=0$ vanish), bounds the left side of (3) by $\sum_tw(t)\sum_xm_t(x)(\log m_t(x)-\log(m*w)(x))$.
Here $\sum_xm_t(x)\log m_t(x)=-\Lnat(m)$ for every $t$ by the change of variables $x\mapsto x-t$, and
since $\sum_tw(t)m_t(x)=(m*w)(x)$, the terms with $\log(m*w)(x)$ contribute
$-\sum_x(m*w)(x)\log(m*w)(x)=\Lnat(m*w)$, with $0\log0=0$. The sum is therefore
$\Lnat(m*w)-\Lnat(m)$.

(4) For $x\in G$, $(m_t(x)-m_{t'}(x))^2=u_t^2+u_{t'}^2-2u_tu_{t'}$ with $u_t=m_t(x)-q(x)$. Multiply by $w(t)w(t')$ and
sum over $t$, $t'$ and $x$. As $\sum_{t'}w(t')=1$, the first two terms contribute
$2\sum_tw(t)D(m_t,q)$, and the third contributes $-2\sum_x\bigl(\sum_tw(t)u_t\bigr)^2\le0$.
\end{proof}

Over a prime field every nonzero translation generates the group, and this turns the bound of
\cref{lem:mix-translates} into a gain proportional to the entropy deficit $\log p-\Lnat(m)$.

\begin{proposition}\label{prop:prime-gain}
Let $p$ be a prime and $m$ a law on $\Fp$.
\begin{enumerate}
\item Let $w$ be a law on $\Fp$ and $M\in\R$ with $w(t)\le M$ for every $t\in\Fp$ and $M\le1$. Then
\[
\frac{(1-M)\bigl(\log p-\Lnat(m)\bigr)}{16p^3}\le\Lnat(m*w)-\Lnat(m).
\]
\item For every $a\in\Fp$, $\Lnat(m)\le2p\sqrt{1-m(a)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first record five estimates on a finite abelian group $G$, with $u$ the constant function
$1/\card G$.

(a) For every real function $m$ and $t,t'\in G$, $D(m_t,m_{t'})=D(m,m_{t'-t})$, by the change of
variables $x\mapsto x+t$.

(b) For every real function $m$, $s\in G$ and $n\in\N$, $D(m,m_{ns})\le n^2D(m,m_s)$. Indeed
$m(x)-m(x-ns)=\sum_{i<n}\bigl(m(x-is)-m(x-is-s)\bigr)$ by telescoping, the Cauchy--Schwarz
inequality bounds the square of this sum by $n\sum_{i<n}(m(x-is)-m(x-is-s))^2$, and after summing
over $x$ each of the $n$ inner sums equals $D(m,m_s)$ by the change of variables $x\mapsto x-is$.

(c) If $G=\Fp$ and $s\ne0$, then $D(m,m_r)\le p^2D(m,m_s)$ for every real function $m$ and every
$r\in\Fp$. Since $s$ is invertible, $r=ns$ for the natural number $n<p$ representing $r/s$; apply
(b) and $n^2\le p^2$.

(d) If $m$ is a law and $C\in\R$ satisfies $D(m,m_r)\le C$ for every $r\in G$, then $D(m,u)\le C$.
Since $\sum_{r}m(x-r)=1$, we have $m(x)-1/\card G=\card G^{-1}\sum_r(m(x)-m(x-r))$, and the
Cauchy--Schwarz inequality gives $(m(x)-1/\card G)^2\le\card G^{-1}\sum_r(m(x)-m(x-r))^2$. Summing
over $x$ and interchanging the sums, $D(m,u)\le\card G^{-1}\sum_rD(m,m_r)\le C$.

(e) If $m$ is a law, then $\log\card G-\Lnat(m)\le\card G\,D(m,u)$: by $\sum_am(a)=1$ and
$\log z\le z-1$, $\log\card G-\Lnat(m)=\sum_{m(a)>0}m(a)\log(\card G\,m(a))\le\sum_am(a)(\card G\,m(a)-1)$,
and the last sum equals $\card G\,D(m,u)$ after expanding the square.

(1) Let $G=\Fp$, so $\card G=p$, and put $\Delta=D(m,u)$. By (c) and (d) with
$C=p^2D(m,m_s)$, $\Delta\le p^2D(m,m_s)$ for every $s\ne0$; by (e), $\log p-\Lnat(m)\le p\Delta$.
For $t\ne t'$, (a) and this bound give $D(m_t,m_{t'})=D(m,m_{t'-t})\ge\Delta/p^2$. Since
$\sum_tw(t)^2\le M\sum_tw(t)=M$, the pairs $t\ne t'$ have total weight
$\sum_{t\ne t'}w(t)w(t')=1-\sum_tw(t)^2\ge1-M$, and therefore
\[
\frac{(1-M)\Delta}{p^2}\le\sum_{t,t'}w(t)w(t')D(m_t,m_{t'})\le2\sum_tw(t)D(m_t,m*w)
\le2\bigl(\Lnat(m*w)-\Lnat(m)\bigr)
\]
by \cref{lem:mix-translates}(4) with $q=m*w$ and \cref{lem:mix-translates}(3). As $1-M\ge0$ and
$\Lnat(m*w)-\Lnat(m)\ge0$ by \cref{lem:mix-translates}(3),
$(1-M)(\log p-\Lnat(m))\le(1-M)p\Delta\le16p^3(\Lnat(m*w)-\Lnat(m))$.

(2) Put $\nu=1-m(a)\in[0,1]$, so that $\nu\le\sqrt\nu$. For $x\ge0$, $\nml(x)\le1-x$: for $x=0$,
$\nml(x)=0\le1-x$, and for $x>0$, multiply $\log(1/x)\le1/x-1$ by $x$. For $0\le x\le1$, this inequality applied to $\sqrt x$ gives
$\nml(x)=2\sqrt x\,\nml(\sqrt x)\le2\sqrt x$. Every $b\ne a$ has $m(b)\le1-m(a)=\nu$, since
$m(a)+m(b)\le1$. Hence $\nml(m(a))\le\nu\le\sqrt\nu$ and $\nml(m(b))\le2\sqrt{m(b)}\le2\sqrt\nu$ for
the $p-1$ elements $b\ne a$, and
$\Lnat(m)\le\sqrt\nu+2(p-1)\sqrt\nu\le2p\sqrt\nu$.
\end{proof}
The next proposition applies this gain to the outputs of a matrix $A$ on $d$ independent symbols.

\begin{proposition}\label{prop:indep-inputs}
Let $p$ be a prime, $d\in\N$, $m=(m_j)_{j\in\nset d}$ a family of laws on $\Fp$ and $A$ a $d\times d$
matrix over $\Fp$. Under $\bigotimes_{j\in\nset d}m_j$ on $\Fp^d$, with $\Xv$ the identity map, put
$R(B)=\Lnat\bigl((A\Xv)_B\bigr)$ for $B\subseteq\nset d$.
\begin{enumerate}
\item Let $l_0,j_0\in\nset d$ with $A_{l_0l_0}\ne0$, $j_0\ne l_0$ and $A_{l_0j_0}\ne0$, and let
$M\in\R$ with $m_{j_0}(u)\le M$ for every $u\in\Fp$ and $M\le1$. Then
\[
\frac{(1-M)\bigl(\log p-\Lnat(m_{l_0})\bigr)}{16p^3}\le\Lnat\bigl((A\Xv)_{l_0}\bigr)-\Lnat(m_{l_0}).
\]
\item Suppose that $A_{ij}=0$ for $i<j$ and $A_{ii}\ne0$ for every $i$. If $l\in\nset d$ and
$B\subseteq\nset d$ with $b<l$ for every $b\in B$, then $\Lnat(m_l)\le R(B+l)-R(B)$. For every
$B\subseteq\nset d$, $\sum_{l\in B}\Lnat(m_l)\le R(B)$.
\item If $A$ is a unit, then $R(\nset d)=\sum_{l\in\nset d}\Lnat(m_l)$. If $A$ is a unit with
$A_{ij}=0$ for $i<j$ and $A_{ii}\ne0$ for every $i$, then for every $l_0\in\nset d$ and
$0\le s\le1$, with the subset average on $\nset d$,
\[
s(1-s)\Bigl(\Lnat\bigl((A\Xv)_{l_0}\bigr)-\Lnat(m_{l_0})\Bigr)\le\Bern sR-s\,R(\nset d).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Write $(A\Xv)_{l_0}=A_{l_0l_0}X_{l_0}+\Sigma$ with $\Sigma=\sum_{j\ne l_0}A_{l_0j}X_j$, a function of
$(X_j)_{j\ne l_0}$. Splitting off the coordinate $l_0$ by the bijection of
\cref{prop:source-polymatroid}(2)(c), \cref{lem:mix-translates}(1) shows that $(A\Xv)_{l_0}$ has the law $m'*w$,
where $m'$ is the law of $u\mapsto A_{l_0l_0}u$ under $m_{l_0}$ and $w$ the law of $\Sigma$ under
$\bigotimes_{j\ne l_0}m_j$; both are laws. As $u\mapsto A_{l_0l_0}u$ is injective,
$\Lnat(m')=\Lnat(m_{l_0})$ by \cref{prop:source-polymatroid}(1)(b). Splitting $\Sigma$ in the same way at $j_0$,
$\Sigma=A_{l_0j_0}X_{j_0}+\Sigma'$ and $w=m''*w'$, where $m''$ is the law of $u\mapsto A_{l_0j_0}u$ under
$m_{j_0}$ and $w'$ a law. The map $u\mapsto A_{l_0j_0}u$ is injective, so every value of $m''$ is a
value of $m_{j_0}$ or $0$, and in both cases at most $M$ (note $M\ge m_{j_0}(0)\ge0$). Hence
$w(z)=\sum_tw'(t)m''(z-t)\le M\sum_tw'(t)=M$ for every $z$. Since the entropy of an observation is
the entropy of its law, $\Lnat((A\Xv)_{l_0})=\Lnat(m'*w)$, and \cref{prop:prime-gain}(1) for $m'$
and $w$ gives the claim.

(2) This is the argument of \eqref{eq:slice-step} with single symbols in place of rows. Let $W$ be
the observation of $(X_j)_{j<l}$. Given $W$, every $(A\Xv)_i$ with $i\in B$ is known, since
$A_{ij}\ne0$ implies $j\le i<l$, and $(A\Xv)_l=A_{ll}X_l+\sum_{j<l}A_{lj}X_j$ and $X_l$ determine each
other, as $A_{ll}\ne0$. Hence \cref{prop:source-polymatroid}(1)(f), applied as in \eqref{eq:slice-step}, and
\cref{prop:source-polymatroid}(2)(c), with \cref{prop:source-polymatroid}(1)(e) for the constant map under $m_l$, give
$R(B+l)-R(B)\ge\Lnat(X_l,W)-\Lnat(W)=\Lnat(m_l)$. The second assertion
follows by induction on $B$, adding at each step its largest element, from $R(\varnothing)=0$.

(3) If $A$ is a unit, $(A\Xv)_{\nset d}$ determines $\Xv=A^{-1}(A\Xv)$, so $R(\nset d)$ is the entropy
of $\Xv$, which is $\sum_l\Lnat(m_l)$ by \cref{prop:source-polymatroid}(2)(b). Under the further
hypotheses put $q(B)=R(B)-\sum_{l\in B}\Lnat(m_l)$. It is submodular by
\cref{prop:source-polymatroid}(1)(g), as the subtracted sum is modular; $q\ge0$ by (2),
$q(\varnothing)=0$, $q(\nset d)=0$ by the first assertion, and
$q(\{l_0\})=\Lnat((A\Xv)_{l_0})-\Lnat(m_{l_0})$. By \cref{lem:one-block}(3)(b),
$s(1-s)\,q(\{l_0\})\le\Bern sq$, and by \cref{lem:bern-split}(1)(c), (d) and (3)(a),
$\Bern sq=\Bern sR-s\sum_l\Lnat(m_l)=\Bern sR-s\,R(\nset d)$.
\end{proof}

\end{document}